\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=27mm,right=27mm,top=26mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}

\usepackage{amsmath,amssymb,amsthm}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{needspace,setspace,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,
 urlcolor=MidnightBlue,bookmarksnumbered=true,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Retract rationality and the stable birational monoid},
 pdfauthor={Nuno Filipe Cardoso},pdfsubject={Stable birational equivalence and specialization},
 pdfkeywords={Retract rationality, stable birational multiplicities, Picard weight, fields of definition, algebraic tori, motivic volume}}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
  {-3.25ex\@plus -1ex\@minus -.2ex}%
  {-\fontdimen2\font}%
  {\normalfont\normalsize\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}[subsection]
\renewcommand{\thetheorem}{\ifnum\value{subsection}>0 \thesubsection\else\thesection\fi.\arabic{theorem}}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\introprooftarget}{}
\newcommand{\linkintroto}[1]{\def\introprooftarget{proof:#1}}
\newtheoremstyle{introstatement}{\topsep}{\topsep}{\itshape}{}%
  {\bfseries}{.}{.5em}%
  {\thmname{#1}\thmnumber{ \hyperlink{\introprooftarget}{#2}}\thmnote{ \textnormal{(#3)}}}
\theoremstyle{introstatement}
\newtheorem{introtheorem}{Theorem}[section]

\newtheorem{introcorollary}[introtheorem]{Corollary}
\makeatletter
\newenvironment{mainproof}[2]
  {\begin{proof}[\normalfont\itshape\Hy@raisedlink{\hypertarget{proof:#2}{}}Proof of #1~\ref{#2}]}
  {\end{proof}}
\makeatother
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\theoremstyle{definition}
\newtheorem{defn}[theorem]{Definition}
\newtheorem{introquestion}[introtheorem]{Question}
\newcommand{\C}{\mathbf C}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\A}{\mathbf A}
\newcommand{\PP}{\mathbf P}
\newcommand{\N}{\mathbf N}
\newcommand{\LL}{\mathbb L}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\SB}{\mathrm{SB}}
\newcommand{\RE}{\mathrm{RE}}
\newcommand{\B}{\mathcal B}
\newcommand{\cL}{\mathcal L}
\newcommand{\I}{\mathcal I}
\newcommand{\kbar}{\overline{\Q}}
\newcommand{\ee}{\mathbf e}
\newcommand{\vb}{\mathbf b}
\newcommand{\va}{\mathbf a}
\newcommand{\sbir}{\sim_{\mathrm{sb}}}
\newcommand{\bir}{\sim_{\mathrm{bir}}}
\newcommand{\dto}{\dashrightarrow}
\newcommand{\vol}{\operatorname{Vol}_{\mathrm{sb}}}
\newcommand{\pui}[2]{#1\{\!\{#2\}\!\}}

\newcommand{\tr}{\operatorname{trdeg}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\gp}{\mathrm{gp}}
\newcommand{\la}{\lambda}
\newcommand{\Zp}{\Z_{(p)}}
\newcommand{\norm}{\mathcal N}

\newcommand{\tq}{\widehat H^0}
\newcommand{\td}{\widehat H^{-1}}
\newcommand{\eps}{\varepsilon}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\svars}{\mathbf s}
\newcommand{\hpol}{\mathsf H}
\numberwithin{equation}{subsection}
\renewcommand{\theequation}{\ifnum\value{subsection}>0 \thesubsection\else\thesection\fi.\arabic{equation}}
\title{\shortstack[c]{Retract rationality and the\\stable birational monoid\vphantom{y}}}
\author{Nuno Filipe Cardoso}
\date{}

\begin{document}
\maketitle
\vspace{-3.312pt}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
For every integer $n\ge6$ we construct smooth projective complex $n$-folds $X$
that are retract rational but not factor rational. Thus $X\times W$ is stably
irrational for every integral complex variety $W$. Among our examples are
$2^{\aleph_0}$ sixfolds whose classes freely generate a retract of the stable
birational monoid. We construct additive invariants that count how often
each sixfold occurs in a product. They allow us to cancel any common
factor when comparing two such products. For each such sixfold $X$,
the least dimension in the stable birational class of $X^m$ exceeds
$m$ by an amount tending to infinity with $m$.
Every algebraically closed subfield of $\C$ of
positive finite transcendence degree over $\Q$ occurs as the smallest
algebraically closed field of definition of the stable birational class
of a retract rational sixfold.
\end{abstract}

\pagestyle{plain}
\setcounter{tocdepth}{1}
\bookmarksetup{depth=2}
\begingroup
\setlength{\parskip}{0pt}
\hypersetup{linktoc=page}
\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.5em}}
\makeatother
\tableofcontents
\endgroup

\section{Introduction}\label{sec:intro}

Let $X$ be a geometrically integral variety over a field $k$
and take all products and rational maps over $k$.
We say that $X$ is \emph{stably rational} if there is a
birational map $f\colon X\times\PP^m\dto\PP^N$ for some
nonnegative integers $m$ and $N$. If $k$ is infinite, we can
restrict $f$ to a general slice $X\times\{a\}$ with
$a\in\PP^m(k)$ and compose $f^{-1}$ with projection to $X$.
The resulting rational maps satisfy
\[
            X\overset{i}{\dashrightarrow}\PP^N
             \overset{r}{\dashrightarrow}X,\qquad r\circ i=\id_X .
\]
Following Saltman \cite{Saltman82,Saltman84}, we call $X$
\emph{retract rational} if such maps $i,r$ exist, with the
composite defined at the generic point of $X$.

Does retract rationality imply stable rationality?
Auel and Bernardara \cite[Problem~3.1.4]{AB} discuss this question
over algebraically closed fields (see also \cite{LS,SchICM}).
In Lemma~\ref{lem:endo} we recall classical counterexamples
among algebraic tori over nonclosed fields. Let $T$ be the
norm-one torus of a field extension of prime degree $p$ in
characteristic zero.
Colliot-Th\'el\`ene and Sansuc \cite[Proposition~9.1 and Remark~9.3]{CTS87}
proved that $T\times T'$ is rational for a suitable torus $T'$.
In particular, $T$ is retract rational. Le Bruyn
\cite[Theorem~3.1]{LeB} proved that $T$ is nevertheless stably
irrational if $p\ge5$ and the Galois closure has group $S_p$.

These examples suggest allowing an arbitrary geometrically
integral $k$-variety $W$ in place of projective space in the
definition of stable rationality. We call $W$ a \emph{rational
partner} of $X$ if $X\times W$ is rational. We impose no
rationality condition on $W$ itself. Following Beauville
\cite{Beauville}, we say that $X$ is \emph{factor rational}
if it has a rational partner.

\begingroup
\setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}
If $k$ is infinite and $X\times W$ is rational, the $k$-points
of $X\times W$ are dense. Their images are dense in $W$, so
we may again restrict to a general slice $X\times\{w\}$ with
$w\in W(k)$. Thus
\[
 \text{stably rational}\quad\Longrightarrow\quad
 \text{factor rational}\quad\Longrightarrow\quad
 \text{retract rational}.
\]
\endgroup
Over any field $k$, $X$ is not factor rational if and only
if $X\times W$ is stably irrational for
every geometrically integral $k$-variety $W$. Indeed, if
$X\times W$ were stably rational, then $W\times\PP^a$ would
be a rational partner of $X$ for some nonnegative integer $a$.

Must every retract rational variety have a rational partner?
Our main theorem gives a negative answer even over $\C$.

\linkintroto{thm:A}
\begin{introtheorem}\label{thm:A}
For every integer $n\ge6$ there exists a smooth projective
complex $n$-fold $X$ that is retract rational but not factor rational.
\end{introtheorem}

We outline the construction here and give the proof in
Section~\ref{sec:parity}. Our examples arise from fibrations
over the plane whose generic fibres are birational to the
norm-one tori considered above. A rational partner for the generic
fibre over $\C(\PP^2)$ gives a retraction of the total space.
The difficulty is to show that the total space has no rational
partner over $\C$.

Fix a prime $p\ge5$. We start with the cover $w\mapsto u=w^p-w$
of the line and pull the associated norm equation back to the plane
by a quotient of two quartic forms depending on a parameter~$\la$.
For each nonzero $\la\in\C$, let $X_{p,\la}$ be a smooth projective
model of the total space. Every such variety is retract rational.
When $\la$ is transcendental over $\Q$, we can identify $X_{p,\la}$
birationally with the generic member of the family after extension
of scalars to $\C$. In Theorem~\ref{thm:family} we use this
observation to prove that $X_{p,\la}$ has no rational partner.

The torus has dimension $p-1$, so $\dim X_{p,\la}=p+1$.
For $p=5$ and $\la$ transcendental over $\Q$ we obtain a sixfold
without a rational partner. Its product
$X_{5,\la}\times\PP^{n-6}$ is again retract rational for
every integer $n\ge6$. A rational partner $W$ of this product
would make $\PP^{n-6}\times W$ a rational partner of $X_{5,\la}$.

How can one detect stable irrationality in the presence of a
retraction? Every smooth projective retract rational variety
admits an integral decomposition of the diagonal. An obstruction
to such a decomposition would therefore rule out the very
retraction we seek. Following a suggestion of Pavi\'c and
Schreieder \cite{PS} and Lange and Skauli \cite{LangeSkauli},
we use motivic specialization.

Let $\mathcal V$ denote the stable birational volume of the geometric
generic fibre of our pencil under specialization to $\la=0$. Stable
rationality of this fibre would give $\mathcal V=1$, the class of a
point. Hotchkiss and Stapleton \cite[Question~1.7]{HS} ask
whether this equality can fail for a smooth projective retract
rational variety. To exclude a rational partner we use the
multiplicativity of volume. The volume of any such partner
would be an inverse of $\mathcal V$.

At $\la=0$ the two quartics acquire a common cubic factor.
It cancels in the quotient, but the cubic survives in the
limit of the graphs. The norm equation over this elliptic
curve gives the obstruction. We construct a multiplicative
stable birational invariant $\eps$ with values in $\F_2$,
defined on all integral varieties over an algebraically
closed field of characteristic zero. Its linear extension
satisfies $\eps(1)=1$ and $\eps(\mathcal V)=0$. Thus
$\mathcal V$ is not a unit.

\Needspace{6\baselineskip}
Gong, Liang and Xu \cite[Theorem~1.1]{GLX} constructed a smooth
projective complex sixfold that is retract rational but not
stably rational. We obtained our basic sixfold independently.
Both constructions use fibrations in algebraic tori over rational
surfaces and stable birational volume. In their degeneration
the double locus fibres over a curve of genus greater than one,
whereas in our basic example it fibres over an elliptic curve.

The choice of quartics admits considerable freedom. In
Corollary~\ref{cor:quartics} we show that a very general
ordered pair of ternary quartic forms gives a retract rational
sixfold without a rational partner.
Proposition~\ref{prop:partners-family} concerns smooth projective
families with geometrically integral fibres. We show that the
locus of fibres admitting a rational partner is a countable
union of closed subsets, even if we prescribe an upper bound
on the dimension of the partner.

\Needspace{15\baselineskip}
\subsection*{Cancellation in products}
\addcontentsline{toc}{subsection}{Cancellation in products}

Two geometrically integral $k$-varieties $U,V$ are
\emph{stably birational}, written
$U\sbir V$, if $U\times\PP^a$ and $V\times\PP^b$ are
birational for some nonnegative integers $a$ and $b$.
Let $X$ be one of the varieties in Theorem~\ref{thm:A}.
Since $X$ has no rational partner, $X\times W\sbir W$ is
impossible when $W$ is stably rational. If $W$ is
stably irrational, could the factor $X$ go undetected?

Suppose that in the specialization used for Theorem~\ref{thm:A}
the volume of $W$ also maps to zero under $\eps$. Then $\eps$
cannot distinguish the volumes of $W$ and $X\times W$.
An additive invariant that takes a positive value on $X$
would distinguish the two classes for every $W$. We construct
a family of such invariants. For a suitable choice of examples,
they count how often each example occurs in a product.

\Needspace{11\baselineskip}
\begingroup
\setlength{\abovedisplayskip}{6pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 3pt}
\linkintroto{thm:B}
\begin{introtheorem}\label{thm:B}
Let $\B$ be a transcendence basis of $\C$ over $\kbar$.

\textup{(i)} There is a family $(X_i)_{i\in I}$ of $2^{\aleph_0}$
smooth projective complex varieties that are retract rational
but not factor rational. The family contains all $X_{p,\la}$
with $p\ge5$ prime and $\la\in\B$, with distinct pairs
$(p,\la)$ giving distinct indices in $I$.

\textup{(ii)} To each $X_i$ in this family we associate a stable
birational invariant $v_i$ of integral complex varieties with
values in the nonnegative integers. For all integral complex
varieties $U,V$ and all $i,j\in I$ we have
\[
 v_i(U\times V)=v_i(U)+v_i(V),\qquad
 v_i(X_j)=\begin{cases}1&\text{if }i=j,\\0&\text{if }i\ne j.\end{cases}
\]
For each $U$ only finitely many $v_i(U)$ are nonzero.
\end{introtheorem}

We call the $v_i$ \emph{stable birational multiplicities}.
For example, take distinct $\la,\eta\in\B$ and put $X=X_{5,\la}$,
$Y=X_{5,\eta}$. For every integral complex variety $W$,
\[
        X^2\times Y\times W\not\sbir X\times Y^2\times W .
\]
Indeed, for $X_i=X$ the two values of $v_i$ are $2+v_i(W)$
and $1+v_i(W)$, respectively. More generally, if $P,Q$ are
products of members of the family and $P\times W\sbir Q\times W$,
then each member occurs equally often in $P$ and $Q$.
In particular, the sixfolds $X_{5,\la}$ with $\la\in\B$
represent $2^{\aleph_0}$ distinct stable birational classes.
\endgroup

The construction of the multiplicities starts with the
\emph{Picard weight} $\beta$ (Section~\ref{sec:lattice}).
For the norm fibration over the cubic, $\beta$ recovers the
prime $p$ from the Galois action on the divisor classes of
the geometric generic fibre. We then specialize one parameter
at a time to distinguish members of the family with the same
$p$ (Section~\ref{sec:orders}). While $\eps$ and $\beta$ are
canonical, the $v_i$ depend on $\B$ and on the embeddings
used for specialization.

\Needspace{11\baselineskip}
For an integral complex variety $V$, write $[V]$ for its stable
birational class. These classes form the \emph{stable birational
monoid} over $\C$, denoted by $\SB_\C$. Thus $[U]=[V]$ in
$\SB_\C$ if and only if $U\sbir V$ over $\C$. Since taking products preserves
stable birational equivalence, the rule $[U][V]=[U\times V]$
makes $\SB_\C$ a commutative monoid with the class of a point
as identity.

The classes $[X_i]$ freely generate a submonoid of $\SB_\C$.
Indeed, in any finite product of these classes the multiplicity
$v_i$ recovers the exponent of $[X_i]$, so the exponents are
unique. By additivity and finite support, the map
\[
                 [V]\longmapsto\prod_{i\in I}[X_i]^{v_i(V)}
\]
is a retraction onto this submonoid.

In Section~\ref{sec:orders2} we extend the construction to any
algebraically closed field $L$ of positive transcendence degree
over $\Q$. Theorem~\ref{thm:A} holds over $L$. The family of
Theorem~\ref{thm:B}\textup{(i)} then has cardinality
$\max\{\aleph_0,\tr_\Q L\}$, which is also the rank of the free
retract.

\Needspace{6\baselineskip}
\subsection*{Fields of definition and minimum stable dimension}
\addcontentsline{toc}{subsection}{Fields of definition and minimum stable dimension}

Let us return to the sixfolds $X=X_{5,\la}$ and $Y=X_{5,\eta}$,
where $\la$ and $\eta$ are distinct elements of a transcendence
basis $\B$ of $\C$ over $\kbar$. Both parameters occur in the
equations of $X\times Y$. Could its stable birational class
be defined over an algebraically closed subfield of $\C$
that omits at least one of them?

Let $V$ be an integral complex variety. We say that the class
$[V]\in\SB_\C$ is \emph{defined over} a subfield $K\subseteq\C$
if $V$ is stably birational over $\C$ to the base change of a
geometrically integral $K$-variety. For $K$ algebraically closed
and $t\in\C$ transcendental over $\Q$, we have
\[
          [X_{5,t}]\text{ is defined over }K
                       \quad\Longleftrightarrow\quad t\in K .
\]
In Corollary~\ref{cor:fields-product} we prove that the class of
a product of such sixfolds is defined over $K$ if and only if
all its parameters lie in $K$, even when they are algebraically
dependent.

In particular, every algebraically closed field of definition
of $[X\times Y]$ must contain both $\la$ and~$\eta$. The
smallest such field is therefore the algebraic closure $K_0$
of $\Q(\la,\eta)$ in $\C$.

Now let $F\subseteq\C$ be an algebraically closed field of
finite positive transcendence degree $r$ over $\Q$. Choose a
transcendence basis $t_1,\ldots,t_r$ of $F$ over $\Q$ and put
\[
                   P_r=X_{5,t_1}\times\cdots\times X_{5,t_r}.
\]
By Corollary~\ref{cor:fields-product}, $F$ is the smallest
algebraically closed field of definition of $[P_r]$. This gives
a retract rational variety of dimension $6r$. Must the dimension
grow with $r$? Our next theorem shows that dimension six
suffices for every $r$.

\Needspace{6\baselineskip}
\linkintroto{thm:fields}
\begin{introtheorem}\label{thm:fields}
Let $F\subseteq\C$ be an algebraically closed field of positive
finite transcendence degree over $\Q$. There is a smooth projective
retract rational complex sixfold $Z$ with a model over $F$ such
that $F$ is the smallest algebraically closed field of definition
of $[Z]$.
\end{introtheorem}

In Section~\ref{sec:fields} we use one of the $t_i$ as the
parameter of the pencil. When $r>1$, the remaining parameters
vary the branch points of a cover of the line. The covering
curve takes the place of the plane cubic in our construction.

For $F=K_0$, Theorem~\ref{thm:fields} gives a sixfold $Z$ whose
class has the same smallest algebraically closed field of
definition as $[X\times Y]$. Can we choose $Z$ so that
\[
                   [Z]=[X\times Y]\qquad\text{in }\SB_\C\,?
\]

For an integral complex variety $V$, we call
\[
             \mu(V)=\min\{\dim W\mid [W]=[V]\text{ in }\SB_\C\}
\]
the \emph{minimum stable dimension} of $V$. Here $W$ ranges
over all integral complex varieties. To rule out such a sixfold
it suffices to show that $\mu(X\times Y)>6$.

The first bound comes from the multiplicities of
Theorem~\ref{thm:B}\textup{(ii)}. In Corollary~\ref{cor:low} we show that
each $v_i$ vanishes on varieties of dimension at most four,
hence on all products of such varieties. Since
$v_i(X_i\times W)=1+v_i(W)\ge1$, we obtain the following
consequence.

\Needspace{4\baselineskip}
\linkintroto{cor:small}
\begin{introcorollary}\label{cor:small}
For each $X_i$ in the family of Theorem~\ref{thm:B}\textup{(i)}
and every integral complex variety $W$, the product $X_i\times W$
is not stably birational to a product of varieties of dimension
at most four.
\end{introcorollary}

In particular, $\mu(X)\ge5$. Since every transcendental
$\la\in\C$ belongs to some transcendence basis and $X_{5,\la}$
is a sixfold, we obtain
\[
                       5\le\mu(X_{5,\la})\le6 .
\]
For products we specialize one parameter at a time. The
resulting bound counts both the factors and the distinct
parameters.

\Needspace{7\baselineskip}
\linkintroto{thm:C}
\begin{introcorollary}\label{thm:C}
Let $m$ be a positive integer and let $P$ be a product of $m$
varieties $X_{p,\la}$, allowing repetitions. Suppose the $\ell$ distinct parameters $\la$ are
algebraically independent over $\Q$. Then for every integral
complex variety $W$,
\[
                         \mu(P\times W)\ge m+\ell+3 .
\]
\end{introcorollary}

\Needspace{6\baselineskip}
For the two twelvefolds $X^2$ and $X\times Y$ this gives
\[
                \mu(X^2)\ge6,\qquad \mu(X\times Y)\ge7 .
\]
Both products have two factors, but only the second has two
independent parameters. Thus no sixfold represents the class
$[X\times Y]$ in $\SB_\C$.

\Needspace{7\baselineskip}
More generally, let $P_r$ be the product associated above to
the transcendence basis $t_1,\ldots,t_r$ of $F$ over $\Q$.
Taking $m=\ell=r$ and $W$ a point gives $\mu(P_r)\ge 2r+3$.
For any sixfold $Z$ supplied by Theorem~\ref{thm:fields} for
this same field $F$, we have $\mu(Z)\le6$. Hence
\[
                       \mu(P_r)-\mu(Z)\ge 2r-3 .
\]
The two classes have the same smallest algebraically closed
field of definition, yet their minimum stable dimensions can
be arbitrarily far apart.

\Needspace{11\baselineskip}
We can even keep the field fixed as the dimension grows.
Consider the powers of $X=X_{5,\la}$. By
Corollary~\ref{cor:fields-product} the smallest algebraically
closed field of definition of $[X^m]$ is the algebraic closure
of $\Q(\la)$ in $\C$ for every positive integer $m$.
Corollary~\ref{thm:C} gives $\mu(X^m)\ge m+4$. Does
$\mu(X^m)-m$ remain bounded as $m$ grows? What happens if we
keep a single factor and increase the prime $p$ instead?
In this case Corollary~\ref{thm:C} gives only
$\mu(X_{p,\la})\ge5$.

\Needspace{10\baselineskip}
Our next result shows that in both cases the minimum stable
dimension exceeds the lower bound of Corollary~\ref{thm:C}
by an amount tending to infinity.

\linkintroto{thm:D}
\begin{introcorollary}\label{thm:D}
As $p$ tends to infinity through the primes, $\mu(X_{p,\la})$
tends to infinity. For each fixed prime $p\ge5$ one also has
\[
                \mu(X_{p,\la}^m)-m\longrightarrow\infty
                          \qquad(m\to\infty).
\]
Both assertions hold uniformly in $\la$ transcendental over $\Q$.
\end{introcorollary}

In Section~\ref{sec:growth} we show that both limits persist
after multiplication by an arbitrary integral complex variety
$W$, uniformly in $W$.

A similar phenomenon occurs for relations between stable
birational classes. In $\Z[\SB_\C]$ consider the ideal of
relations that hold after passage to $R$-equivalence.
In Corollary~\ref{cor:kernel} we show that there is no integer
$d$ for which this ideal is generated by relations among
products of varieties of dimension at most $d$.

\Needspace{10\baselineskip}
\subsection*{Open questions}
\addcontentsline{toc}{subsection}{Open questions}

Theorem~\ref{thm:A} separates retract rationality from factor
rationality. What about the first implication in our diagram?
The units of $\SB_\C$ are precisely the classes of varieties with
a rational partner.

\begin{introquestion}\label{q:unit}
Is every factor rational complex variety stably rational?
Equivalently, is the class of a point the only unit of $\SB_\C$?
\end{introquestion}

The smallest examples in Theorem~\ref{thm:A} have dimension six.
Do such examples exist in lower dimensions?

\begin{introquestion}\label{q:five}
What is the least dimension of a smooth projective complex
variety that is retract rational but not stably rational?
Does this minimum change if we also require the variety to
have no rational partner?
\end{introquestion}

Both minima lie between three and six, since unirational
complex curves and surfaces are rational. The first is at most
the second. An affirmative answer to Question~\ref{q:unit}
would make them equal.

In Section~\ref{rem:five} we discuss two possible sources of
fivefolds. A fivefold stably birational to $X_{5,\la}$ for
$\la$ transcendental over $\Q$ would lower both upper bounds.
A second candidate comes from the quintic norm fibration over
the line, before the passage to the plane.

\Needspace{10\baselineskip}
In Section~\ref{sec:compactification} we construct a smooth
projective retract rational model of this fibration over
$\kbar$, starting from the extension $\kbar(w)/\kbar(u)$
given by $u=w^5-w$. Let $Y_5$ be the complex fivefold obtained
by base change. Since $[Y_5]$ is defined over $\kbar$,
Corollary~\ref{cor:fields-product} gives
\[
             [Y_5]\ne[X_{5,\la}]\qquad\text{in }\SB_\C
             \quad\text{for every }\la\in\C
                       \text{ transcendental over }\Q .
\]

\begin{introquestion}\label{q:line}
Is the total space $Y_5$ of the quintic norm fibration over
$\PP^1_\C$ stably rational?
\end{introquestion}

A negative answer would give a retract rational, stably
irrational fivefold even over $\kbar$. It would still leave open
whether $Y_5$ has a rational partner. Our proof that $X_{p,\la}$
has no rational partner uses the transcendence of $\la$.

\Needspace{22\baselineskip}
\section{Retract rational varieties without a rational partner}\label{sec:parity}

We use the same norm equation over two function fields.
Over the plane it gives a retraction. Over a plane cubic it
gives the obstruction to a rational partner. We relate the
two by degenerating the graph of a rational map from the
plane to the line.

We work in characteristic zero. A $k$-variety is an integral
separated scheme of finite type over $k$. In questions of
rationality we take varieties and their partners to be
geometrically integral, and all maps and products are over $k$.
We write $U\sbir V$ if $U\times\PP^a$ and $V\times\PP^b$ are
birational for some nonnegative integers $a$ and $b$.

\subsection{The norm equation over the plane}\label{sec:graph}\label{sec:arith}

\begin{lemma}[Norm-one tori of prime degree]\label{lem:endo}
Let $K$ be a field of characteristic zero, $E/K$ a separable
field extension of prime degree $p\ge5$, and $L/K$ its Galois
closure. Suppose that $\Gal(L/K)=S_p$ in its action on the
embeddings of $E$ into $L$. Let $T$ be the norm-one torus
\[
 T=\ker\bigl(N_{E/K}\colon\Res_{E/K}\Gm\longrightarrow\Gm\bigr).
\]
There exists a $K$-torus $T'$ such that $T\times_K T'$ is
rational over $K$. The torus $T$ is retract rational but
stably irrational over $K$.
\end{lemma}

The existence of $T'$ is due to Colliot-Th\'el\`ene and
Sansuc \cite[Proposition~9.1]{CTS87}. Retract rationality
follows by the slice argument of Section~\ref{sec:intro}.
Le Bruyn \cite[Theorem~3.1]{LeB} proved stable irrationality.
For the corresponding
classification in arbitrary degree with symmetric Galois group,
see Endo \cite[Theorem~4.1 and Remark~4.2]{Endo}.

We recall the construction of Colliot-Th\'el\`ene and Sansuc
because it gives both the partner and the retraction explicitly.
In Section~\ref{sec:normalizer} we give a proof of stable
irrationality that will also distinguish the primes.

\Needspace{5\baselineskip}
\begin{proof}[Construction of the rational partner]
Over $E$ the norm equation has a linear factor, since
$E\otimes_K E=E\times E'$ for an \'etale $E$-algebra $E'$.
Solving for that coordinate makes $T_E$ rational. For a
$p$-cycle $\sigma$ put $K_1=L^{\langle\sigma\rangle}$.
Then $[K_1:K]=(p-1)!$ and $E\otimes_K K_1=L$, since the
cycle permutes the embeddings transitively. The map
$\PP_{K_1}(L)\dto T_{K_1}$ sending a line $[z]$ to
$z/\sigma(z)$ is birational. In split coordinates the
successive ratios recover the coordinates up to a common scalar.

\Needspace{8\baselineskip}
Write $S=\Res_{E/K}T_E\times\Res_{K_1/K}T_{K_1}$ and let
$i\colon T\to S$ be the diagonal map. For a finite separable
extension $F/K$, the norm $N^T_{F/K}$ multiplies the conjugate
factors over a separable closure. On a diagonal point it is
therefore the $[F:K]$-th power map. Choose integers $a,b$ with
$ap+b(p-1)!=1$. Then
\[
 r\colon S\longrightarrow T,\qquad
 (x,y)\longmapsto N^T_{E/K}(x)^aN^T_{K_1/K}(y)^b
\]
satisfies $r\circ i=\id_T$. The map $T\times\ker r\to S$ given
by $(z,h)\mapsto i(z)h$ is an isomorphism with inverse
$s\mapsto(r(s),i(r(s))^{-1}s)$. In particular $\ker r$ is a
torus. Since Weil restriction of the rational charts above
makes $S$ rational, we may take $T'=\ker r$.
\end{proof}

To pass from the generic fibre to the total space, we apply
Schreieder's fibration lemma \cite[Lemma~2.5]{SchNorm} on the
domain of the rational map. We need only the case of a rational
base, although the lemma allows a retract rational base.

\begin{lemma}\label{lem:retract}
Let $X\dto B$ be a dominant rational map over $k$. If $B$ is
rational over $k$ and the generic fibre is retract rational over
$k(B)$, then $X$ is retract rational over $k$.
\end{lemma}

\subsubsection*{The two substitutions.}
Fix a prime $p\ge5$. Over an algebraically closed field $k$,
consider the cover $w\mapsto u=w^p-w$ of the line. We shall
substitute for $u$ first a rational function on $\PP^2$ and
then a function on the elliptic curve $D=(b=0)$, where
\begin{equation}\label{eq:example}
 b=x^3+y^3+z^3,\qquad
 u_\tau=[xb+2\tau y^4:yb-\tau x^4] .
\end{equation}
Here $[x:y:z]$ are homogeneous coordinates on the plane,
$\tau\in k^*$, and on $D$ we take $q=[x:y]$.

\begin{lemma}\label{lem:basicfield}
The polynomial $T^p-T-u$ has Galois group $S_p$ over $k(u)$,
over $k(\PP^2)$ via $u_\tau$, and over $k(D)$ via $q$.
\end{lemma}
\begin{proof}
Let $L$ be the splitting field of $T^p-T-u$ over $k(u)$. Since the map
$w\mapsto w^p-w$ has degree $p$ and connected source, the Galois
group acts transitively on the roots. Its finite critical
points satisfy $w^{p-1}=1/p$. They are simple, with distinct
images $c=-(p-1)w/p$, so the finite inertia groups are generated
by transpositions. The subgroup they generate is normal. Its fixed field gives a cover of
$\PP^1$ branched at most at infinity, hence trivial by
Riemann--Hurwitz. The group is therefore generated by
transpositions. Joining the letters interchanged by each
transposition gives a connected graph, whose edge
transpositions generate $S_p$.

For either substitution it suffices to check that the new
field meets $L$ only in $k(u)$. On $D$ the equation
$(z/y)^3=-(1+u^3)$ shows that the branch values of $q$ are
the cube roots of $-1$. The finite branch values $c$ above
satisfy $|c|<1$ in any complex embedding of the algebraic
constants. The intersection field is therefore unramified
at every finite point and the same argument applies.

On the plane the pencil has a section after a single blowup.
Indeed, its defining forms have linear parts $x,y$ at $[0:0:1]$
in the chart $z=1$, so the exceptional line maps isomorphically
to the parameter line. Its valuation is trivial on $k(u)$, hence
also on the intersection field, which is algebraic over $k(u)$.
Reduction embeds the intersection field into the residue field
$k(u)$ and fixes $k(u)$ pointwise. Thus the intersection is $k(u)$.
\end{proof}

\subsubsection*{The examples.}
Take any nonzero $\la\in\C$. Over $F=\C(\PP^2)$
let $E=F(w)$ with $w^p-w=u_\la$. Let $X_{p,\la}$ be a smooth
projective model of the total space over the plane of
\begin{equation}\label{eq:affine}
         N_{E/F}(z_0+z_1w+\cdots+z_{p-1}w^{p-1})=1 .
\end{equation}
The generic fibre has dimension $p-1$, so $\dim X_{p,\la}=p+1$.
By Lemma~\ref{lem:basicfield} the extension $E/F$ has degree
$p$ and its Galois closure has group $S_p$. Lemma~\ref{lem:endo}
gives a retraction of the generic fibre. Lemma~\ref{lem:retract}
then gives a retraction of $X_{p,\la}$.

The retraction works for every nonzero $\la$. To rule out a
rational partner we now assume that $\la$ is transcendental
over $\Q$. Why does the partner in Lemma~\ref{lem:endo} fail
to give one for the total space? Spreading out the torus and
its partner over an open of the plane gives a rational
\emph{fibre product}. Its two factors share the same point of
the plane. In a product over $\C$ the two points vary independently.

\subsection{Specialization to the cubic}\label{sec:basicmodel}\label{sec:compactification}

Stable irrationality of the generic fibre does not settle the
question for $X_{p,\la}$. A parametrization after stabilization
could ignore the projection to the plane. The elliptic curve $D$
will give us a projection we can recover. At $\tau=0$ the
factor $b$ cancels in \eqref{eq:example}, leaving $x/y$, but
the limit of the graphs retains the whole cubic.

\Needspace{7\baselineskip}
Work over $k=\kbar$. Let $\Delta_p$ be the branch set of the
cover $w\mapsto w^p-w$ and $\Gamma\to\PP^1$ its smooth
projective Galois closure.\label{sec:ycompact}
The split torus $\prod_{i=1}^p z_i=1$ admits a smooth projective
$S_p$-equivariant compactification. Take its closure in
$(\PP^1)^p$ and resolve equivariantly off the torus \cite{Wlo}.
Form the quotient of its product with $\Gamma$ by the diagonal
$S_p$-action. Over $\PP^1\setminus\Delta_p$ this is \'etale descent.
Resolving away from this open gives a smooth projective $Y_p$
with $\pi_p:Y_p\to\PP^1$ smooth off $\Delta_p$. Its generic fibre
compactifies the norm-one torus of $k(w)/k(u)$. Thus $Y_p$ is
retract rational by Lemmas~\ref{lem:endo}--\ref{lem:basicfield}.

Writing $\pi_p=[U_0:U_1]$, pull the graph equation back
to $Y_p\times\PP^2$. This gives the family
\begin{equation}\label{eq:basicpencil}
       \underbrace{(U_0y-U_1x)}_{A_0}\,b
                 = t\,\underbrace{(U_0x^4+2U_1y^4)}_{C_0}.
\end{equation}
Off the base locus this says $\pi_p=u_t$. Thus the generic
member is birational to the pullback of the norm equation. At $t=0$
the two components and their intersection are
\[
 A=(A_0=0),\qquad B=Y_p\times D,\qquad
 I_p=Y_p\times_{\PP^1}D .
\]
The first component is a projective-line bundle over $Y_p$.
The intersection is smooth because the branch values of $q$
avoid $\Delta_p$. It is flat over $D$ by base change from
$\pi_p$, hence integral since the generic fibre is geometrically
integral. This fibre compactifies the norm torus over $k(D)$.
It is geometrically rational but stably irrational over $k(D)$
by Lemmas~\ref{lem:endo} and~\ref{lem:basicfield}.

\begin{lemma}\label{lem:cubicmodel}
Over $k[[t]]$ the blowup of \eqref{eq:basicpencil} in $(A_0,t)$
is strictly semistable. The two components of its special fibre
are birational to
$A$ and $B$ and still meet along $I_p$.
\end{lemma}
\begin{proof}
The equation is flat over the base since its reduction is a
nonzero divisor. The two components meet transversely in the
ambient product. The total space can be singular along the
special fibre only where $A_0=b=C_0=0$. On $I_p$ the last
equation cuts out the fibres over $u^5=-2$. These values avoid
both branch sets, since their absolute values are greater than
one. Thus $C_0$ cuts out a smooth divisor on $I_p$.
Locally $a=A_0,b,c=C_0$ are part of an \'etale coordinate
system, and the family has equation $ab=tc$.

The ratio $[a:t]=[c:b]$ is defined off $a=b=c=t=0$.
Adjoining it gives two charts
\[
 \begin{array}{lll}
 {[1:s]} & t=as,\quad b=sc, & \text{special fibre }as=0,\\
 {[w:1]} & a=tw,\quad c=wb, & \text{special fibre }t=0 .
 \end{array}
\]
Both charts are regular and $t\ne0$ is dense in each. The
equations $b=sc$ and $c=wb$, with $sw=1$ on the overlap, identify
the transform of $A$ with its blowup in $(b,c)$. The transform
of $B$ is just $s=0$ in the first chart, where $a=s=0$ gives
$I_p$. In particular the resolution adds no component and leaves
the intersection unchanged.

By properness these local checks near the special fibre suffice
for semistability. The generic fibre is smooth, and semicontinuity
of $h^0(\mathcal O)$ makes it geometrically connected since the
special fibre is reduced and connected. It is therefore
geometrically integral.
\end{proof}

\subsubsection*{The three terms of the volume.}\label{sec:normmodel}
A putative rational partner of the generic member may itself
degenerate. We therefore need a specialization that respects
products. For any field $k$, let $\SB_k$ be the
monoid of stable birational classes of geometrically integral
$k$-varieties under the product $[U][V]=[U\times_k V]$. Its
integral monoid ring $\Z[\SB_k]$ is the free abelian group on
these classes, with multiplication extended by bilinearity.

\Needspace{7\baselineskip}
For algebraically closed $k$ the Puiseux field
$K=\pui{k}{t}=\bigcup_{m\ge1}k((t^{1/m}))$ is algebraically closed. The motivic volume of Nicaise
and Shinder \cite[Corollary~3.1.4]{NS} preserves the class
$\LL$ of the affine line. By Larsen and Lunts \cite{LL} its
reduction modulo $\LL$ gives a ring homomorphism
\[
          \vol:\Z[\SB_K]\longrightarrow\Z[\SB_k].
\]
This map fixes constant classes. Recall that a $K$-variety $Z$
is stably rational if and only if $[Z]=1$ in $\SB_K$, and
factor rational if and only if $[Z]$ is a unit in $\SB_K$.
Applying $\vol$ gives two necessary conditions in $\Z[\SB_k]$.
Stable rationality forces $\vol([Z])=1$, and factor rationality
forces $\vol([Z])$ to be a unit.

When the special fibre of a strictly semistable model has two
components, we add their classes and subtract the class of
their intersection, summing over its connected components if
necessary. See also \cite[Section~5]{KT} and
\cite[Example~2.2, Theorem~2.4]{NO}.

For the generic member of \eqref{eq:basicpencil} over $K$,
denoted by $X_t$, Lemma~\ref{lem:cubicmodel} gives
\begin{equation}\label{eq:cubicvolume}
             \vol([X_t])=[Y_p]+[Y_p\times D]-[I_p]\qquad\text{in }\Z[\SB_k].
\end{equation}
If $X_t\times W$ were stably rational for some $K$-variety $W$,
then $\vol([W])$ would be an inverse of the right-hand side
of \eqref{eq:cubicvolume}.

\subsection{The obstruction to a rational partner}\label{sec:mrc}

In \eqref{eq:cubicvolume} the two terms containing $[Y_p]$
cancel under any ring homomorphism to $\F_2$ that sends $[D]$
to one. We seek such a homomorphism that also sends $[I_p]$
to zero.

The curve $D$ is non-uniruled and $I_p$ is uniruled.
Uniruledness alone cannot distinguish their stable birational
classes, since $D\times\PP^1$ is also uniruled. We ask instead
which classes occur as factors of a non-uniruled variety.

\begin{defn}\label{def:character}
For $[Z]\in\SB_k$ define $\eps([Z])\in\F_2$ by the rule
\[
  \eps([Z])=1 \quad\Longleftrightarrow\quad
  Z\times W\sbir P \text{ for some } W
       \text{ and some non-uniruled }P .
\]
\end{defn}

\begin{lemma}\label{lem:character}
The function $\eps$ extends linearly to a unital ring
homomorphism $\Z[\SB_k]\to\F_2$.
\end{lemma}
\begin{proof}
The point has value one. Classes of value one are closed under
products because products of non-uniruled varieties are
non-uniruled. They are closed under taking factors because
we can absorb any other factor into $W$. This proves
multiplicativity.
\end{proof}

\Needspace{8\baselineskip}

\begin{lemma}\label{lem:parity}
Let $D$ be a smooth projective curve of positive genus over an algebraically closed field $k$ of characteristic
zero. Let $\pi_I\colon I\to D$ be a dominant morphism with $I$ a smooth projective
integral $k$-variety. Suppose its generic fibre $T$ is geometrically integral,
geometrically stably rational, and stably irrational over $k(D)$.
Then $\eps([I])=0$. In particular, for every integral $k$-variety $Y$, the element
\[
                       [Y](1+[D])-[I]
\]
is a nonunit in $\Z[\SB_k]$.
\end{lemma}
\begin{proof}
Choose a smooth projective model of an arbitrary variety $W$.
Let $W\dto H$ be its maximal rationally connected (MRC)
fibration and $U$ the generic fibre. Then the MRC fibration
of $I\times W$ is $I\times W\dto D\times H$. Its geometric
generic fibre is rationally connected and its base is non-uniruled.
These properties characterize the fibration up to birational
equivalence \cite[IV, Section~5]{Kollar}, \cite[Corollary~1.4]{GHS}.
Adjoining projective spaces leaves its base unchanged.

Suppose $I\times W$ were stably birational to a non-uniruled
variety $P$. For some nonnegative integers $a$ and $b$ there
would be a birational map $(I\times W)\times\PP^a\dto P\times\PP^b$.
Since the MRC fibration of $P\times\PP^b$ is projection to $P$,
this map identifies the bases birationally. Restricting to their generic points gives
stable rationality of $T\times U$ over $k(D\times H)$.

Choose models of $T$ and $U$ over nonempty opens of $D$ and $H$.
The stable parametrization of $T\times U$ spreads out over a
nonempty open $\Omega\subset D\times H$. After shrinking $D$
we may also assume that $T_d$ is stably rational for every
$d\in D(k)$. Indeed, a stable parametrization of the geometric
generic fibre spreads out over a finite cover of an open of $D$.
Choose $(d,h)\in\Omega(k)$. The generic point of $D\times\{h\}$
also lies in $\Omega$. Specializing first at this generic point
and then at $(d,h)$ gives
\[
 \begin{array}{ll}
       T\times U_h\ \text{stably rational}       &\text{over }k(D),\\
       T_d\times U_h\ \text{stably rational}     &\text{over }k .
 \end{array}
\]
Since $T_d$ is stably rational, the second line gives stable
rationality of $U_h$ over $k$. The first now gives stable
rationality of $T$ over $k(D)$, a contradiction.
Thus $\eps([I])=0$. Since $\eps([D])=1$, the displayed
element of the lemma maps to zero in $\F_2$ and cannot be a unit.
\end{proof}

Lemma~\ref{lem:two} gives a general form of this specialization argument.

\subsection{Proof of Theorem~\ref{thm:A}}\label{sec:nonunit}

Since $\la$ is transcendental over $k=\kbar$, we can view
$\C$ and $\pui{k}{t}$ as extensions of the same field $k(t)$
by sending $t$ to $\la$ in $\C$. The next lemma lets us
transfer the obstruction from one extension to the other.

\begin{lemma}\label{lem:nonunit}
Let $k$ be algebraically closed of characteristic zero and let
$X$ be a geometrically integral variety over $k(t)$. Write $X_t$
for its scalar extension to $\pui{k}{t}$. If $\vol([X_t])$ is a
nonunit in $\Z[\SB_k]$, then $X$ has no rational partner over
any algebraically closed extension of $k(t)$.
\end{lemma}
\begin{proof}
A rational partner over $\pui{k}{t}$ would give an inverse to
$\vol([X_t])$ by multiplicativity. Fix an embedding of
$\overline{k(t)}$ in $\pui{k}{t}$ over $k(t)$. If a partner
existed over any algebraically closed extension of $k(t)$,
it and the birational parametrization of the product would
be defined over a finitely generated extension of
$\overline{k(t)}$. Spreading out and specializing at a general
closed point gives a partner over $\overline{k(t)}$, hence
over $\pui{k}{t}$, a contradiction.
\end{proof}

\Needspace{9\baselineskip}
\begin{theorem}\label{thm:family}
For every prime $p\ge5$ and every $\la\in\C$ transcendental
over $\Q$, the variety $X_{p,\la}$ of Section~\ref{sec:graph} is
retract rational and $X_{p,\la}\times W$ is stably irrational
for every integral complex variety $W$.
\end{theorem}

\begin{mainproof}{Theorems~\ref{thm:family} and}{thm:A}
Put $k=\kbar$ and $K=\pui{k}{t}$. The construction of
Section~\ref{sec:graph} gives a retraction both for $X_{p,\la}$
over $\C$ and for $X_t$ over $K$. The generic fibre of
$I_p\to D$ is geometrically rational and stably irrational
over $k(D)$. Applying Lemma~\ref{lem:parity} to \eqref{eq:cubicvolume} gives
\[
   (\eps\circ\vol)([X_t])
       =\eps([Y_p])\bigl(1+\eps([D])\bigr)-\eps([I_p])=0 .
\]
Since $\eps(1)=1$, the volume $\vol([X_t])$ is a nonunit in
$\Z[\SB_k]$. In particular, it differs from the class of a point.
This answers the question of Hotchkiss and Stapleton
\cite[Question~1.7]{HS} affirmatively. The volume computed by
Gong, Liang and Xu in the proof of \cite[Theorem~1.1]{GLX}
gives another such example.

Under the embedding $k(t)\hookrightarrow\C$ given by
$t\mapsto\la$, the generic member becomes a model of $X_{p,\la}$.
By Lemma~\ref{lem:nonunit}, $X_{p,\la}$ has no rational partner.
Equivalently, $X_{p,\la}\times W$ is stably irrational for
every integral complex variety $W$.

For Theorem~\ref{thm:A} take $X=X_{5,\la}\times\PP^{n-6}$.
The product of the retraction of $X_{5,\la}$ with the identity
of $\PP^{n-6}$ gives a retraction through a rational variety.
If $W$ were a rational partner of $X$, then
$\PP^{n-6}\times W$ would be a rational partner of $X_{5,\la}$,
which we have just ruled out.
\end{mainproof}

\Needspace{19\baselineskip}
\section{Rational partners and specialization}\label{sec:partners}

Fix a prime $p\ge5$ and a complex number $\la$ transcendental
over $\Q$. Could $X_{p,\la}\times W$ be stably birational to $W$
for some stably irrational complex variety $W$? Embed $\C$ in a
Puiseux field with $\la\mapsto t$. By Section~\ref{sec:parity},
$\eps$ sends the volume of the product to zero. If it also
vanishes on the volume of $W$, this test is inconclusive.
We answer the question in Section~\ref{sec:orders2}. Here we determine what $\eps$ detects
on the generic fibre and extend the construction to other
fibrations and curves of higher genus.

\subsection{Products over independent bases}\label{sec:spread}

In Lemma~\ref{lem:parity} the general closed fibre $T_d$ was
stably rational. What can we conclude from the two
specializations without this hypothesis? We first recall the
standard spreading-out argument and derive its consequence for
the minimum stable dimension. For a $k$-variety $Z$, write $\mu_k(Z)$ for
the least dimension of a $k$-variety stably birational to $Z$
over $k$.

\begin{lemma}\label{lem:spread}
Let $k$ be algebraically closed and $k'/k$ an algebraically
closed extension.

\textup{(i)} Consider two families over the same integral
$k$-variety, both with geometrically integral generic fibres. A stable
birational equivalence between the generic fibres specializes
to a stable birational equivalence of the fibres over every point
of some nonempty open of the base.

\textup{(ii)} The map $\SB_k\to\SB_{k'}$ is injective and
reflects divisibility.

\textup{(iii)} For every $k$-variety $Z$ we have
$\mu_{k'}(Z_{k'})=\mu_k(Z)$.
\end{lemma}
\begin{proof}
After stabilization the equivalence in (i) is an isomorphism of
dense opens. It spreads out by finite presentation. Shrink the
base so that the fibres are geometrically integral and both
opens meet every fibre. The isomorphism can then be specialized
even at the generic point of a subvariety of this open.

Suppose $A_{k'}\times W\sbir B_{k'}$ for $k$-varieties $A,B$.
The variety $W$ and the equivalence descend to a finitely
generated extension of $k$. Spread them over an integral
$k$-variety and apply (i) at a closed point where the fibre
of $W$ has dimension $\dim W$. This proves divisibility over
$k$. Taking $W$ to be a point gives injectivity. Taking $A$
to be a point and $W$ a representative of $[B_{k'}]\in\SB_{k'}$
of minimum dimension gives $\mu_k(B)\le\mu_{k'}(B_{k'})$. The reverse
inequality follows by extension of scalars.
\end{proof}

We now return to the two independent bases. Specializing at
a point and along the two slices through it gives three
identities. Together they show that each generic fibre is
stably birational to a closed fibre after extension of scalars.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:two}
Let $D,H$ be integral varieties over an algebraically closed field
$k$ and let $T/k(D)$ and $U/k(H)$ be geometrically integral.
Suppose their product over $k(D\times H)$ is stably rational.

\textup{(i)} For models of $T$ and $U$ over nonempty opens of
their bases, there are $k$-points $d,h$ of these opens such that
\[
 \begin{array}{rcl@{\qquad}l}
    [T_d][U_h]&=&1 &\text{in }\SB_k,\\
    {[T]}&=&[(T_d)_{k(D)}] &\text{in }\SB_{k(D)},\\
    {[U]}&=&[(U_h)_{k(H)}] &\text{in }\SB_{k(H)}.
 \end{array}
\]
\textup{(ii)} If $T$ is geometrically stably rational, then $T$ and
$U$ are stably rational over their respective fields.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:spread}(i) choose $(d,h)\in D(k)\times H(k)$ in
the open where stable rationality of the product specializes.
At this point we obtain $[T_d][U_h]=1$ in $\SB_k$. The generic
points of the two slices through $(d,h)$ also lie in the open,
so
\[
 [T][(U_h)_{k(D)}]=1\quad\text{in }\SB_{k(D)},\qquad
 [(T_d)_{k(H)}][U]=1\quad\text{in }\SB_{k(H)} .
\]
After base change to $k(D)$, both $[T]$ and $[(T_d)_{k(D)}]$
are inverses of $[(U_h)_{k(D)}]$ in $\SB_{k(D)}$, so they
coincide. The same argument over $k(H)$ gives the last
equality in \textup{(i)}. Only uniqueness of inverses is needed.

Under the hypothesis of \textup{(ii)}, the image of $[T_d]$ in
$\SB_{\overline{k(D)}}$ is one. By Lemma~\ref{lem:spread}(ii)
we have $[T_d]=1$ in $\SB_k$, hence also $[U_h]=1$ there.
Now apply the two base change identities in \textup{(i)}.
\end{proof}

\subsection{Computing the character on the generic fibre}\label{sec:criterion}
To apply Lemma~\ref{lem:two} to a product $Z\times W$, we
need a fibration on each factor that a stable birational map
must respect. Let $Z$ be an integral variety over an algebraically closed
field $k$. On a smooth projective model write
\[
                     Z\dto B_Z,\qquad r(Z)=\dim B_Z
\]
for the maximal rationally connected (MRC) fibration and the
dimension of its base. Let $F_Z$ be a smooth projective model
of the generic fibre over $k(B_Z)$. We recall the standard
properties of the MRC fibration that we will use and spell out
how a stable birational map acts on the generic fibres.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:mrc}
The MRC fibration is characterized up to birational equivalence
by the following two properties. Its generic fibre is geometrically
rationally connected and its base is non-uniruled. Products of MRC fibrations are
MRC fibrations. In particular $r$ is additive.

For any nonnegative integers $a$ and $b$, a birational map
$Z\times\PP^a\dto Z'\times\PP^b$ induces a
birational map $\varphi:B_Z\dto B_{Z'}$ and an equivalence
\[
 F_Z\times\PP^a\ \bir\
        \varphi^*F_{Z'}\times\PP^b\qquad\text{over } k(B_Z).
\]
\end{lemma}
\begin{proof}
The two properties hold for the MRC fibration by
\cite[IV, Section~5]{Kollar} and \cite[Corollary~1.4]{GHS}.
For any fibration with these properties, a dominant rational map
from $Z$ to a non-uniruled variety contracts the general fibres.
Otherwise their images would cover the target by rational curves.
Geometric integrality then gives a factorization through the
base. Applying this in both directions proves uniqueness.

Moreover, the geometric generic fibre of a product of MRC
fibrations is rationally connected. A covering family of rational
curves on the product base would project to one on at least one
factor. This proves the product assertion. In particular adjoining
a projective space leaves the base unchanged. Applying uniqueness
to the two stabilized varieties and restricting to the generic
fibres gives the last assertion.
\end{proof}

For example, a stable birational map between two such
fibrations over $D$ may induce a nontrivial automorphism of
$D$. We must therefore compare the generic fibres via the induced
isomorphism of function fields.

\begin{remark}
To apply the complex results over $k$, descend the variety and
its MRC fibration to the algebraic closure $k_0\subseteq k$ of
a finitely generated field and choose an embedding
$k_0\hookrightarrow\C$. The assertion that rational curves
through a very general point are vertical means that no family
of nonvertical rational curves dominates the total space.
Any such family over $\C$ would spread out and specialize to
one over $k_0$, hence give one over $k$. Thus we can apply
the complex theorem on non-uniruledness of the base. The same
argument with covering families and very free curves shows
that uniruledness and rational connectedness are unchanged by
extension of algebraically closed fields.
\end{remark}

We can test the condition in Definition~\ref{def:character}
on the generic MRC fibre of $Z$ alone. Indeed, if $Z\times W$
is stably birational to a non-uniruled variety, the generic
MRC fibres of the two factors become inverse over the product
of the bases. Lemma~\ref{lem:two} then applies.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:criterion}
For an integral $k$-variety $Z$ we have $\eps([Z])=1$ if and
only if there is a unit $[U]\in\SB_k$ such that
\[
             [F_Z]=[U_{k(B_Z)}]\qquad\text{in }\SB_{k(B_Z)} .
\]
If $F_Z$ is geometrically stably rational, this is equivalent
to stable rationality of $F_Z$ over $k(B_Z)$.
\end{lemma}
\begin{proof}
For the forward implication take $W,P$ as in
Definition~\ref{def:character}. Since the MRC fibration of $P$
is the identity, Lemma~\ref{lem:mrc} gives, over the common
field $L=k(B_Z\times B_W)$,
\[
             [(F_Z)_L][(F_W)_L]=1\qquad\text{in }\SB_L .
\]
By Lemma~\ref{lem:two}(i), $F_Z$ is stably birational over
$k(B_Z)$ to the base change of a closed fibre whose class is a
unit in $\SB_k$.
Conversely, the displayed condition on $F_Z$ gives
$Z\sbir B_Z\times U$ on passing to total spaces. Multiplication
by the inverse of $[U]$ in $\SB_k$ recovers $[B_Z]$. The last assertion
follows from Lemma~\ref{lem:two}(ii) applied to $F_Z$ and $F_W$
in the forward direction, and by taking $U$ to be a point in
the converse.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Varying the plane curve and the fibration}\label{sec:components}\label{sec:pencil}

The cubic in \eqref{eq:basicpencil} gave us a base that could
be recovered after stabilization. Later we shall vary this base
to prescribe fields of definition. We shall also put several
norm equations over the same plane. Both operations are possible
because the local calculation in Lemma~\ref{lem:cubicmodel}
depends only on the position of the branch values.

For each integer $r\ge3$ write $b_r=x^r+y^r+z^r$, $D_r=(b_r=0)$ and
\[
 u^{(r)}_\tau=[xb_r+2\tau y^{r+1}:yb_r-\tau x^{r+1}].
\]
The original pencil is the case $r=3$.
\Needspace{5\baselineskip}
\begin{lemma}\label{lem:field}
Let $p\ge5$ be a prime and $k$ an algebraically closed field
of characteristic zero. The equation $w^p-w=u$ has Galois group
$S_p$ over $k(u)$. For every integer $r\ge3$ the group remains
$S_p$ over $k(D_r)$ via $[x:y]$ and over
$k(\PP^2)$ via $u^{(r)}_\tau$ for $\tau\in k^*$.
\end{lemma}
\begin{proof}
The first assertion and the calculation over the plane are
those of Lemma~\ref{lem:basicfield}. Indeed, for every $r$ the
linear parts of the two forms at $[0:0:1]$ are $x,y$. On
$D_r$ the relation $(z/y)^r=-(1+u^r)$ again puts the finite
branch values on the unit circle. The same disjointness
argument gives the assertion over $k(D_r)$.
\end{proof}

\subsubsection*{The general pencil.}
Let $k$ be algebraically closed of characteristic zero and
$\pi\colon Y\to\PP^1_k$ a dominant morphism from a smooth
projective integral variety, with geometrically integral generic
fibre $V$. The morphism $\pi$ is flat by torsion freeness over
the local rings of the line. Let $\Delta$ be a finite set off
which $\pi$ is smooth.

Choose a smooth plane curve $D=(b=0)$ of degree $r\ge3$ missing
$[0:0:1]$. We require that the branch values of the projection
$q=[x:y]\colon D\to\PP^1$ avoid $\Delta$, so that the fibre
product $I=Y\times_{\PP^1}D$ is smooth. Choose $e\in k^*$ so
that the roots of $u^{r+2}=-e$ avoid both sets of values.
These roots will locate the singularities of the total space.

For $Y_p$ and the Fermat curve $D_r$ we can take $e=2$
for every $p$ and $r$. Indeed, in any complex embedding
of the algebraic constants the three sets of finite values
lie on circles of distinct radii,
\[
  |c|<1\quad(c\in\Delta_p\setminus\{\infty\}),\qquad
  |u|=1\quad(u^r=-1),\qquad |u|>1\quad(u^{r+2}=-2).
\]
The projection of $D_r$ is unramified at infinity. This
explains the coefficient $2$ in \eqref{eq:example}.

Pull back $[U_0:U_1]$ by $\pi$ and write $u=U_0/U_1$.
On $Y\times\PP^2$ consider the pencil
\begin{equation}\label{eq:pencil}
 A_0b=tC_0,\qquad
 A_0=U_0y-U_1x,\qquad C_0=U_0x^{r+1}+e U_1y^{r+1}.
\end{equation}
Both sides are sections of the pullback of
$\mathcal O_{\PP^1\times\PP^2}(1,r+1)$.
Write $X_t$ for the generic member over $k(t)$ and its scalar
extensions, and $\mathcal X$ for the family over $k[[t]]$.
In \eqref{eq:basicpencil} we have $Y=Y_p$,
$r=3$ and $e=2$.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:pencilmodel}
The scheme $\mathcal X$ is flat and projective over $k[[t]]$, with smooth geometrically
integral generic fibre. Its special fibre has two smooth integral components
\[
 A=(A_0=0),\qquad B=Y\times D,\qquad A\cap B=I ,
\]
with $A$ a projective-line bundle over $Y$. The two components meet transversely along the double locus $I$.
The blowup of the ideal $(A_0,t)$ in $\mathcal X$ is a strictly semistable model.
Its special fibre has components $A'$ and $B$, where $A'$ is the blowup of $A$
along $(b=C_0=0)$ in $A$, and $A'\cap B\simeq I$.
\end{lemma}
\begin{proof}
Flatness follows since the defining equation remains a
nonzerodivisor modulo $t$. At $t=0$ its two factors give $A$
and $B$. The first is a projective-line bundle over $Y$, since
$U_0y-U_1x=0$ cuts out a line over each point. Their intersection
is $I$ scheme-theoretically. At each of its points at least one
of $\pi,q$ is smooth, so $I$ is smooth of the expected dimension
and the two components meet transversely in $Y\times\PP^2$.
Flatness over $D$ and geometric integrality of the generic fibre
give integrality of $I$.

Along the special fibre the Jacobian criterion puts every
singularity of the total space on $I\cap(C_0=0)$.
On $I$ we have $[U_0:U_1]=[x:y]$, so the zeros of $C_0$ lie
over the simple roots of $u^{r+2}=-e$. Both maps are smooth
there. Consequently $C_0$ cuts out a smooth divisor on $I$ and,
after local trivializations, $a=A_0,b,c=C_0$ extend to \'etale
coordinates. The equation is $ab=tc$.
The two blowup charts in the proof of Lemma~\ref{lem:cubicmodel}
apply verbatim. On the first chart the intersection is still
$a=s=0$ and the transform of $A$ is given by $a=0$, $b=sc$.
Together the charts give precisely the stated blowup of $A$
and leave $B$ unchanged. Properness and semicontinuity give
smoothness and geometric integrality of the generic fibre as
in that lemma.
\end{proof}

\subsubsection*{The volume of the pencil.}\label{sec:fullvolume}
We recall the formula for any number of components.
Put $K=\pui{k}{t}$. Let $Z/K$ be smooth and projective. After descent to a finite
Puiseux level and finite extension, semistable reduction gives a
proper strictly semistable model over $k[[t^{1/m}]]$ for
some positive integer $m$ \cite{KKMSD}, \cite[Section~2.2 and Lemma~7.6(1)]{HS}. Write $E_i$,
$i\in J$, for the components of the special fibre and
$E_{J'}=\bigcap_{i\in J'}E_i$. All multiplicities are one,
so modulo $\LL$ the motivic volume is the class of the special
fibre \cite[Corollary~3.1.4]{NS}. Inclusion--exclusion gives
\begin{equation}\label{eq:snc}
  \vol([Z])=\sum_{\varnothing\ne J'\subseteq J}(-1)^{|J'|-1}
       \sum_{E\in\pi_0(E_{J'})} [E]\qquad\text{in }\Z[\SB_k].
\end{equation}
We call the connected components $E\in\pi_0(E_{J'})$ the
closed strata. They are smooth and proper. A stratum of
codimension $c=|J'|-1$ in the special fibre contributes with
sign $(-1)^c$. In Section~\ref{sec:dimension} we use the
converse observation. A class with negative coefficient after
collecting terms must occur in odd codimension.

\Needspace{9\baselineskip}
\begin{proposition}\label{prop:volume}
Under the hypotheses of Lemma~\ref{lem:pencilmodel} put
\[
       f_t=[xb+t e y^{r+1}:yb-t x^{r+1}]\colon\PP^2_K\dto\PP^1_K.
\]
The generic member $X_t$ over $K$ is a smooth projective integral
model of the pullback of $V$ by $f_t$, and
\begin{equation}\label{eq:volume}
                      \vol([X_t])=[Y]+[Y\times D]-[I]\qquad\text{in }\Z[\SB_k].
\end{equation}
\end{proposition}
\begin{proof}
The two forms defining $f_t$ have independent linear parts at
$[0:0:1]$, since $b(0,0,1)\ne0$. In particular they are not proportional,
so $f_t$ is dominant.
Off its base locus \eqref{eq:pencil} says precisely $\pi=f_t$,
which identifies the function field of $X_t$. By
Lemma~\ref{lem:pencilmodel} the two components of the semistable
model meet along $I$, and $A'$ is birational to a projective-line
bundle over $Y$. Thus $[A']=[Y]$ and $[B]=[Y\times D]$ in
$\SB_k$. Substitution in \eqref{eq:snc} gives \eqref{eq:volume}.
\end{proof}

\Needspace{13\baselineskip}
\subsection{Rational partners in families}\label{sec:transfer}

We now vary the pencil used in Theorem~\ref{thm:family}.
If the geometric generic fibre of a smooth projective family
has a rational partner, every geometric fibre has one of the
same dimension. Even when the partner has bad reduction,
ordinary birational specialization pairs each stratum of
codimension $c$ with a factor $\PP^c$.

\begin{proposition}\label{prop:partners-family}
Let $S$ be a variety over an algebraically closed field of
characteristic zero and let $\mathcal X,\mathcal Z\to S$ be smooth
projective with geometrically integral fibres. For each
nonnegative integer $e$, the locus of $s\in S$ such that
\[
 X_{\bar s}\times W\bir Z_{\bar s}
 \quad\text{for some integral $e$-fold $W$ over $\overline{\kappa(s)}$}
\]
is a countable union of closed subsets. The same holds for the
locus where $X_{\bar s}$ has a rational partner of dimension at
most $e$ and for the factor rational locus.
\end{proposition}
\begin{proof}
First pull the families back to a complete discrete valuation
ring with algebraically closed residue field. If the comparison holds on
the geometric generic fibre, a finite extension defines a smooth
projective model of $W$ and the birational map. After a further
finite extension take a strictly semistable model of $W$ as in
Section~\ref{sec:fullvolume}, with special fibre $\bigcup_i E_i$.
Its product over the ring with $\mathcal X$ is again strictly
semistable, with components $X_0\times E_i$, where $X_0$ is
the special fibre of $\mathcal X$.

\Needspace{7\baselineskip}
We apply the specialization formula of Kontsevich and
Tschinkel \cite[Theorem~4 and (3.2)]{KT} directly to this
product model and to $\mathcal Z$ with special fibre $Z_0$.
In this way we need only the birational invariance of the
specialization.
Writing $\{V\}$ for the ordinary birational class of $V$ over
the residue field, we obtain in the free abelian group on
these classes
\[
 \{Z_0\}=\sum_{J\ne\varnothing}(-1)^{|J|-1}
    \sum_{D\in\pi_0(\bigcap_{j\in J}E_j)}
       \{X_0\times D\times\PP^{|J|-1}\}.
\]
The coefficient of $\{Z_0\}$ is one, so some positive term
represents this class. Since $\dim D=e-|J|+1$, its factor
$D\times\PP^{|J|-1}$ has dimension exactly $e$.

We next express the locus as a countable union of constructible
sets. Parametrize smooth projective integral models of $W$ by
Hilbert schemes. In projective embeddings, two tuples of forms
of fixed degrees define mutually inverse rational maps precisely
when both compositions are defined and equal to the identity
on dense opens. Clearing denominators gives polynomial identities
and nonvanishing conditions. Chevalley's theorem gives a
constructible set for each choice of ambient dimensions, Hilbert
polynomials and degrees. There are only countably many choices.

As in the proof of \cite[Theorem~4.1.4]{NS}, it remains to take
closures. Let $s$ lie on the boundary of an irreducible locally
closed piece. After base change to $\overline{\kappa(s)}$, choose
in the closure an integral curve through $\bar s$ meeting the
piece. Normalize the curve and complete at a point above $\bar s$.
The geometric generic point lies in the piece, so the specialization
just proved puts $s$ in the locus.

Take $\mathcal Z=\PP^{n+e}_S$ for $n$ the relative dimension of
$\mathcal X$. A smaller partner can be enlarged by a projective
space. Taking the union over $e$ proves the last assertion.
\end{proof}

\Needspace{14\baselineskip}
\subsubsection*{Other pencils.}
For the general pencil of Section~\ref{sec:components}, the two
conclusions of Theorem~\ref{thm:family} follow from separate
hypotheses on the generic fibre $V$ of $\pi\colon Y\to\PP^1$.
For the obstruction we pull $V$ back to the curve $D$. For
the retraction we pull it back to the plane by $f_t$.

\Needspace{9\baselineskip}
\begin{proposition}\label{prop:transfer}
Under the hypotheses of Lemma~\ref{lem:pencilmodel}, suppose
that $V$ is geometrically stably rational and $V_{k(D)}$ is
stably irrational. Then the geometric generic member $X$ of
the pencil has no rational partner. If the pullback of $V$ to
$\overline{k(t)}(\PP^2)$ is retract rational, so is $X$.

For $k=\C$ a very general member has no rational partner.
\end{proposition}
\begin{proof}
The generic fibre of $I\to D$ is $V_{k(D)}$, so the volume in
Proposition~\ref{prop:volume} is a nonunit in $\Z[\SB_k]$ by
Lemma~\ref{lem:parity}.
Now apply Lemma~\ref{lem:nonunit}. A retraction over the function
field of the plane spreads by Lemma~\ref{lem:retract}.

For $k=\C$, restrict the pencil to the open where it is smooth
with geometrically integral fibres. By
Proposition~\ref{prop:partners-family} the factor rational locus
is a countable union of closed subsets. Each is proper since
the geometric generic member has no rational partner.
\end{proof}

\Needspace{10\baselineskip}
\subsection{The double locus and \texorpdfstring{$R$}{R}-equivalence}\label{sec:requiv}

Why does the obstruction disappear when we pass to
$R$-equivalence? Hotchkiss and Stapleton \cite[Corollary~1.5]{HS}
show that the volume of a smooth projective retract rational
variety becomes the class of a point after this passage.
For our pencil one can see exactly which terms cancel.

We recall two consequences of retract rationality for
$R$-equivalence and zero-cycles, due to Kahn and Sujatha
and to Colliot-Th\'el\`ene and Pirutka, respectively.

\begin{lemma}\label{lem:runiv}
Let $K$ be a field of characteristic zero, let $X$ be a smooth
projective retract rational variety over $K$, and let $K'/K$
be any field extension.

\textup{(i)} The set $X(K')/R$ is a singleton
\textup{\cite[Theorem~8.5.1(a) and Proposition~8.6.2]{KS}}.

\textup{(ii)} The degree map $\mathrm{CH}_0(X_{K'})\to\Z$ is an
isomorphism \textup{\cite[Lemma~1.5]{CTP}}.
\end{lemma}

The dominant map from projective space in a retraction also
shows that a retract rational variety is unirational, hence
rationally connected over an algebraically closed field.

All the $X_{p,\la}$ are universally $R$-trivial and
universally $\mathrm{CH}_0$-trivial by Lemma~\ref{lem:runiv}.
In particular they admit an integral decomposition of the
diagonal, so the obstruction used in \cite{PS,LangeSkauli}
does not detect their stable irrationality.

To compare the three terms of \eqref{eq:cubicvolume},
let $\RE_k$ be the Kahn--Sujatha category obtained by
localizing smooth projective varieties at birational morphisms. Products
descend, since they preserve birational morphisms in each
variable. For smooth projective $U,V$ one has
\[
     \Hom_{\RE_k}(U,V)=V(k(U))/R
\]
by \cite[Theorem~6.6.3, Corollary~6.6.4 and Remark~6.6.5]{KS}.
In particular a universally $R$-trivial variety is isomorphic
to a point. This holds for $X_{p,\la}$ over $\C$ even though it
is stably irrational. Thus two varieties can be isomorphic in
$\RE_\C$ without being stably birational, settling the issue
raised in \cite[Remark~1.2]{HS}. The example of Gong, Liang and
Xu \cite[Theorem~1.1]{GLX} gives the same conclusion. In our
degeneration we can already see this loss of information on
the double locus.

\begin{proposition}\label{prop:RE}
Over every algebraically closed field $k$ of characteristic zero, the norm
double locus $I_p$ is isomorphic to the elliptic curve $D$ in the Kahn--Sujatha
category $\RE_k$, whereas $[I_p]\ne[D]$ in $\SB_k$.
\end{proposition}
\begin{proof}
Write $\pi_I\colon I_p\to D$ for the projection. The identity
element of the generic torus gives a rational section, which
extends to a section $s\colon D\to I_p$ by properness.
We have $\pi_I s=\id_D$. To compare
$s\pi_I$ with $\id_{I_p}$ it suffices to evaluate both at the
generic point of $I_p$. The two $k(I_p)$-points lie in the
same retract rational fibre, so they are $R$-equivalent there
by Lemma~\ref{lem:runiv} and hence on $I_p$. Thus $s$ is an inverse in $\RE_k$.
The stable birational classes are distinct by
Lemma~\ref{lem:parity}, since $\eps([I_p])=0$ and $\eps([D])=1$.
\end{proof}

Since $Y_p$ is retract rational, the image of the volume
\eqref{eq:cubicvolume} in the monoid ring of isomorphism classes
of $\RE_k$ is $1+[D]-[D]=1$. The contribution of $Y_p\times D$ cancels that of $I_p$.

Now $X_{p,\la}$ itself is isomorphic to a point in $\RE_\C$.
Thus for every smooth projective complex variety $W$ we have
\[
                   X_{p,\la}\times W\simeq W
                       \quad\text{in }\RE_\C .
\]
Could these two varieties be stably birational? Theorem~\ref{thm:family}
already excludes this when $W$ is stably rational. To deal with
an arbitrary $W$ we shall construct an additive invariant that
increases by one on taking the product with $X_{p,\la}$.

\Needspace{12\baselineskip}
\section{The Picard weight}\label{sec:lattice}

The character $\eps$ detects the obstruction on the double
locus $I_p$, but gives the same value $\eps([I_p])=0$ for
every prime $p\ge5$. To recover $p$ we use the Galois action on
divisor classes of the geometric generic fibre over the cubic.
In this section we construct an invariant $\beta$ satisfying
\[
         \beta_q(I_p)=
         \begin{cases}1& q=p,\\ 0& q\ne p.\end{cases}
\]
We call $\beta=(\beta_q)_{q\ge5}$ the \emph{Picard weight},
with $q$ running through the primes. It is additive on products
and is defined on all integral varieties over an algebraically
closed field of characteristic zero. In Section~\ref{sec:orders}
we shall use it to recognize the contribution of $I_p$ to the
volume of a product.

The generic fibre over the cubic compactifies the norm torus
of Lemma~\ref{lem:endo}. We first express the obstruction to
stable rationality of this torus as a difference of two
character multiplicities. We then recover this difference
from the geometric Picard group in a way that is independent
of the compactification.

\subsection{The character lattice}
As in Lemma~\ref{lem:endo}, let $E/K$ be a separable extension
of prime degree $p\ge5$ and $L$ its Galois closure. Assume
that $G=\Gal(L/K)$ acts as $S_p$ on the embeddings of $E$
into $L$. Let $T$ be the norm-one torus of $E/K$.
To study stable rationality we compare invertible functions
on the split torus with those on affine space. Over $L$ the
norm is the product of the coordinates indexed by the $p$
embeddings of $E$. Their restrictions to $T_L$ generate the
character lattice with a single relation. Thus the character
lattice is the $G$-module
\[
 J_p=\Z^p/\Z{\bf 1},\qquad {\bf 1}=(1,\ldots,1).
\]
A lattice is \emph{permutation} if the group permutes a basis.
We need one implication of the classical lattice criterion for
tori \cite[Section~2, Proposition~6]{CTS77}.

\begin{lemma}\label{lem:quasiperm}
If $T$ is stably rational over $K$, there is an exact sequence of $G$-lattices
\begin{equation}\label{eq:quasi}
 0\longrightarrow J_p\longrightarrow P_1\longrightarrow P_2\longrightarrow0
\end{equation}
with $P_1$ and $P_2$ permutation lattices.
\end{lemma}
\begin{proof}
For some nonnegative integer $m$, the varieties $T\times\A^m$
and $\A^{m+p-1}$ have a common dense open $U$. We compute the units on $U_L$
in the two embeddings. For either ambient variety $V$, the
coordinate ring of $V_L$ is factorial. Thus we have an exact sequence
\[
 0\to\mathcal O(V_L)^*/L^*\to\mathcal O(U_L)^*/L^*
       \xrightarrow{\operatorname{div}}\operatorname{Div}_{V_L\setminus U_L}(V_L)\to0 .
\]
The boundary primes give a permutation basis on the right.
Taking $V=\A^{m+p-1}$ shows that the middle term is permutation,
since the only units on affine space are constants. Taking
$V=T\times\A^m$ now gives \eqref{eq:quasi}, since the left term
is $J_p$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Two characters of the normalizer}\label{sec:normalizer}
Restrict \eqref{eq:quasi} to the normalizer of a $p$-cycle.
In a permutation representation of a cyclic group of order
prime to the characteristic, each character and its inverse
have equal multiplicity. We shall apply this
observation to the action of the normalizer on a Tate
cohomology group. Passing from $P_1$ to $P_2$ would add one
copy of a character without adding its inverse.

Identify the letters with $\F_p$. The translation $n:x\mapsto x+1$
generates a subgroup $N$ with normalizer
\[
 H_p=N\rtimes\F_p^\times\subset S_p.
\]
Choose a generator $a$ of $\F_p^\times$ and let $g$ act by
$x\mapsto ax$. The subgroup $\langle g\rangle\simeq\F_p^\times$
is our complement to $N$ in $H_p$. We have $gng^{-1}=n^a$,
with the exponent read in $\Z/p$. For an $H_p$-lattice $A$ write
\[
 \tq(A)=A^N/\norm A,\qquad \norm=\sum_{\gamma\in N}\gamma.
\]
This is the Tate cohomology group $\widehat H^0(N,A)$, regarded as an $\F_p[H_p/N]$-module.

For a finite-dimensional $\F_p[H_p/N]$-module $U$ write $U_c$
for the $c$-eigenspace of $g$ and put
\[
             \delta(U)=\dim U_{a^{-1}}-\dim U_a .
\]
For instance, when $p=5$ we can take $a=2$. We then compare
the eigenspaces for $3$ and $2$. Gong, Liang and Xu make the same
comparison in the proof of \cite[Proposition~2.2]{GLX}.
This is where we need $p\ge5$, since for $p=3$ the two
characters coincide.
As the complement has order prime to $p$, $\delta$ is additive
in exact sequences.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:defect}
For every permutation $H_p$-lattice $P$ we have $\delta\tq(P)=0$.
In any exact sequence of $H_p$-lattices
$0\to J_p\to P\to M\to0$ with $P$ permutation, one has
\[
                 H^1(N,M)=0,\qquad \delta\tq(M)=1.
\]
\end{lemma}
\begin{proof}
The free $N$-orbits of a permutation basis of $P$ contribute
nothing to $\tq(P)$, since each orbit sum is a norm. The
remaining basis elements give a permutation basis of $\tq(P)$.
On any cycle of the complement an eigenvalue and its inverse
occur with the same multiplicity. Hence $\delta\tq(P)=0$.

The norm on $\Z^p$ has image the diagonal, so it acts as
zero on $J_p$. Since it acts as multiplication by $p$ on
invariants and $J_p$ is torsion free, $J_p^N=0$. Thus
$\tq(J_p)=H^2(N,J_p)=0$ by cyclic periodicity. Also $H^1(N,P)=0$
by Shapiro's lemma. The Tate sequence gives $H^1(N,M)=0$ and
\begin{equation}\label{eq:normqui}
 0\to\tq(P)\to\tq(M)\to H^1(N,J_p)\to0 .
\end{equation}
Evaluation at $n$ identifies $H^1(N,J_p)$ as an abelian group
with $J_p/(n-1)J_p$. Here the $p$ letters coalesce into one
generator, and the diagonal imposes the single relation $p=0$.
Explicitly, summing the coordinates gives the isomorphism
\[
 J_p/(n-1)J_p=\frac{\Z^p}{\Z{\bf 1}+(n-1)\Z^p}
       \xrightarrow{\ \sim\ }\Z/p,\qquad [x]\longmapsto\sum_i x_i\bmod p .
\]

It is important here to distinguish two actions. Permuting
the letters fixes the common generator, but the action of
$g$ on a cocycle $f$ also changes its argument. We obtain
\[
 (g f)(n)=g f(g^{-1}ng)=g f(n^{a^{-1}})
                   \equiv a^{-1}f(n)\pmod{(n-1)J_p}.
\]
Indeed the cocycle identity becomes additivity after passage to
coinvariants. Thus
\begin{equation}\label{eq:character}
 H^1(N,J_p)\simeq\F_p,\qquad g\cdot u=a^{-1}u .
\end{equation}
Since $p\ge5$, the eigenvalues $a^{-1}$ and $a$ are distinct.
Applying $\delta$ to \eqref{eq:normqui} gives $\delta\tq(M)=1$.
\end{proof}

\begin{proof}[The obstruction to stable rationality in Lemma~\ref{lem:endo}]
By Lemma~\ref{lem:defect}, restriction of \eqref{eq:quasi} to
$H_p$ would give $\delta\tq(P_2)=1$, impossible for a permutation
lattice.
\end{proof}

\Needspace{5\baselineskip}
\subsection{An additive invariant of Galois lattices}\label{sec:tests}
Let $U/F$ be smooth, projective and geometrically rationally
connected. Its geometric Picard group $L_U=\Pic(U_{\bar F})$
is a lattice. Indeed, rational connectedness gives
$H^1(U_{\bar F},\mathcal O)=0$ and geometric simple connectedness
\cite[Chapter~4]{Debarre}. The vanishing of $H^1$ makes the
Picard variety trivial, and simple connectedness excludes
torsion by Kummer theory.
These complex results apply by descent and base change of the
Picard scheme. The Galois action factors through a finite group,
since a finite set of generators is defined over a common finite
extension.

A numerical invariant of the stable birational class of $U$
must be independent both of the model of $U$ and of the finite
quotient through which Galois acts. We consider the model first.

\Needspace{5\baselineskip}
\begin{lemma}[Picard comparison]\label{lem:pic}
Let $U,U'$ be smooth projective geometrically rationally
connected varieties over $F$. If $U\sbir U'$ over $F$, then
$L_U\oplus P\simeq L_{U'}\oplus P'$ for permutation lattices
$P,P'$ over a common finite Galois quotient.
\end{lemma}
\begin{proof}
Apply the classical comparison of geometric Picard groups
for birational varieties, as stated by Colliot-Th\'el\`ene
\cite[Theorem~3.17(a)]{CTstable}, to the stabilized varieties.
Each positive-dimensional projective space contributes one
trivial summand to the Picard lattice, and all the actions
factor through a common finite Galois quotient.
\end{proof}

The choice of quotient is more delicate. Suppose, for
instance, that we replace $S_p$ by a larger Galois group
$G'\twoheadrightarrow S_p$. The normalizer $H_p\subset S_p$
need not lift isomorphically to $G'$. Its inverse image
$J\subset G'$, however, still maps onto $H_p$. Taking invariants
under the kernel gives an $H_p$-lattice on which we can make
the calculation of Section~\ref{sec:normalizer}. This explains why
we use quotients of subgroups.

Fix a prime $p\ge5$. As in Section~\ref{sec:normalizer}, $H_p=N\rtimes\F_p^\times$,
where $N=\langle n\rangle$ has order $p$ and a generator $g$ of
the complement satisfies $gng^{-1}=n^a$ for a generator $a$ of
$\F_p^\times$.

\Needspace{4\baselineskip}
For the norm tori it would suffice to use the difference of
multiplicities in Lemma~\ref{lem:defect}. For the dimension
bounds in Sections~\ref{sec:dimension} and~\ref{sec:asymptotic} we need
to control the invariant on arbitrary geometrically rationally
connected varieties.

\Needspace{11\baselineskip}
\begin{defn}\label{def:integers}
For a finite-dimensional $\F_p[H_p/N]$-module $U$ recall that
$\delta(U)=\dim U_{a^{-1}}-\dim U_a$, using the indicated eigenspaces of $g$. For an
$H_p$-lattice $L$ put
\[
 \tq(L)=L^N/\norm L,\qquad \td(L)=\ker(\norm\colon L\to L)/(n-1)L .
\]
Here $\norm=\sum_{\gamma\in N}\gamma$. Both groups are killed by $p$ and carry the quotient actions
induced by the given action on $L$. We use the integers
\[
       d_0(L)=\delta \tq(L),\qquad e(L)=d_0(L)-\delta \td(L),
       \qquad b(L)=d_0(L)-\dim_{\F_p}\td(L).
\]
\end{defn}

We need one invariant to which two different estimates apply.
For surfaces, the intersection pairing gives an upper bound for
$d_0$ in Section~\ref{sec:surface}. In higher dimension we must
also account for vertical divisors. In Section~\ref{sec:uniform}
we show that their contributions cancel in $e$. Either estimate
gives an upper bound for $b$. Indeed, if $U=\td(L)$, then
$\delta(U)\le\dim U$, so
\[
 b(L)=d_0(L)-\dim U\le d_0(L),\qquad
 b(L)\le d_0(L)-\delta(U)=e(L).
\]
When $U=0$ all three integers agree.

The value of $b$ may depend on the subgroup and on its map
to $H_p$. We therefore maximize over both choices.

\begin{defn}\label{def:tests}
For a finite group $G$, a \emph{test} is an epimorphism
$\theta\colon J\twoheadrightarrow H_p$ from a subgroup $J\le G$.
Write $K_\theta=\ker\theta$. For a $G$-lattice $L$ put
\begin{equation}\label{eq:max}
 B_p(G,L)=\max\bigl(\{0\}\cup
 \{b(L^{K_\theta}): J\le G,\ \theta\colon J\twoheadrightarrow H_p\}\bigr).
\end{equation}
\end{defn}

We include zero because there may be no test, or all tests
may give negative values.

The functions $d_0,e,b$ are additive on direct sums and depend
only on the localization at $p$. For a permutation lattice $P$ we
have $\delta\tq(P)=0$ by Lemma~\ref{lem:defect}.
Also $\td(P)=0$. Indeed, on a fixed basis vector the norm is
multiplication by $p$, and on a free orbit its kernel is the
augmentation ideal, generated by $n-1$. Thus all three integers
vanish on permutation lattices.

They vanish as well when $N$ acts trivially. In that case
$\td=0$ and $\tq=L/pL$. The characteristic polynomial of $g$
over $\Q$ is a product of cyclotomic polynomials of orders
dividing $p-1$, so $a$ and $a^{-1}$ occur with equal
multiplicity modulo $p$. Replacing $g$ and $a$ by corresponding
generators leaves the two eigenspaces unchanged.

One distinction about the actions will be useful. Evaluation
at $n$ identifies $H^1(N,L)$ with $\td(L)$ as groups. As
\eqref{eq:character} shows, the action on cocycles carries an
extra factor $a^{-1}$ from conjugation of the argument. We use
this identification only for dimensions and vanishing.

A maximum of additive functions need not be additive. A test
that maximizes the value on one summand may fail to do so on
the other. For varieties over independent bases the Galois group
will be a direct product. In this case a fibre product of
subgroups realizes the two maxima simultaneously.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:max}
The maximum \eqref{eq:max} is unchanged by adding permutation lattices or inflating through any
surjection of finite groups. For actions through the two respective projections,
\[
 B_p(G_1\times G_2,L_1\oplus L_2)=B_p(G_1,L_1)+B_p(G_2,L_2).
\]
\end{lemma}
\begin{proof}
Taking kernel invariants preserves permutation lattices, since
the orbit sums give a permutation basis. Thus adding permutation
summands changes no test value.

Consider inflation along $G'\twoheadrightarrow G$. Every test
on $G$ lifts with its value unchanged. For the converse, let
$\theta:J'\twoheadrightarrow H_p$ be a test on $G'$ and put
$U=\ker(J'\to G)$. Either $\theta$ kills $U$, in which case
the test descends, or $\theta(U)$ contains $N$. Indeed a normal
subgroup of $H_p$ disjoint from $N$ centralizes $N$, whose
centralizer is $N$ itself. In the second case $N$ acts trivially
on the kernel invariants because $U$ acts trivially on the
inflated lattice. The test then has value zero.

For a product, inflation along each projection bounds the
contribution of each summand by its own maximum. To attain
both positive maxima at once, choose maximizing tests $\theta_i$
and take their fibre product
\[
 \theta:J_1\times_{H_p}J_2\twoheadrightarrow H_p,\qquad
 \ker\theta=\ker\theta_1\times\ker\theta_2 .
\]
Its restriction to each summand recovers the chosen test.
If just one maximum is positive, use its subgroup alone.
The other summand then has trivial action.
\end{proof}

\Needspace{7\baselineskip}
\subsubsection*{The weight of a norm torus.}
We return to the generic fibre of $I_p\to D$ in
Section~\ref{sec:compactification}. This is a smooth projective
compactification of the norm torus over $k(D)$. Let $M_p$ be
its geometric Picard lattice.
The split torus has trivial Picard group and its units modulo
constants form $J_p$. The divisor sequence of the boundary is
\begin{equation}\label{eq:boundary}
 0\longrightarrow J_p\xrightarrow{\partial} P\longrightarrow M_p\longrightarrow0 .
\end{equation}
Here $P$ is free on the boundary primes. The action factors
through $S_p$, since the split compactification is defined over
$k$ and the descent permutes the coordinates. This is precisely
the sequence of Lemma~\ref{lem:defect}.

For the standard action of $H_p$, the two outer terms of
\eqref{eq:boundary} give
\[
 (d_0,e,b)(J_p)=(0,0,-1),\qquad (d_0,e,b)(M_p)=(1,1,1).
\]
Indeed, $\tq(J_p)=0$ and $\td(J_p)=J_p/(n-1)J_p$ is
one-dimensional. The quotient $H_p/N$ fixes the common class
of the $p$ letters, so $\delta\td(J_p)=0$. For $M_p$,
Lemma~\ref{lem:defect} gives $d_0(M_p)=1$ and $H^1(N,M_p)=0$,
hence $\td(M_p)=0$.

This calculation gives a test of value one at $p$. We must
still show that no test gives a larger value and that every
test at a different prime gives zero.

\Needspace{7\baselineskip}
\begin{proposition}\label{prop:primes}
For every prime $\ell\ge5$,
\[
                   B_\ell(S_p,M_p)=
  \begin{cases}1&\ell=p,\\0&\ell\ne p.\end{cases}
\]
For $\ell\ne p$, $M_p$ is stably permutation over $\Z_{(\ell)}$.
\end{proposition}
\begin{proof}
At $\ell=p$ there is essentially only one test. Indeed, if
$J\le S_p$ maps onto $H_p$, then $J$ contains a $p$-cycle
and is transitive. Its kernel has orbits of equal size, hence
of size one or $p$. In the latter case $p^2$ would divide
$|J|$, which is impossible in $S_p$. Thus the kernel is trivial.
Now $J$ normalizes its Sylow $p$-subgroup and has the full order
$p(p-1)$ of the normalizer. The lift of $g$ acts on that
subgroup by the $a$-th power. Applying Lemma~\ref{lem:defect}
to \eqref{eq:boundary} gives $d_0(M_p)=1$ and $\td(M_p)=0$.

For $\ell\ne p$ we construct a left inverse to $\partial$
after inverting $p$. The cocharacters
$\gamma_i(t)=(t^{-1},\ldots,t^{p-1},\ldots,t^{-1})$, with
$t^{p-1}$ in position $i$, extend across zero by properness.
Orders along these curves define an equivariant map
\[
 P\to\Z^p,\qquad B\mapsto(\ord_0\gamma_i^*B)_i .
\]
For a character $\bar m\in J_p$ the orders of its pullbacks are
$pm_i-\sum_j m_j$. Modulo the diagonal this gives $p\bar m$,
so the composite $J_p\to P\to\Z^p\to J_p$ is multiplication by
$p$. Over $\Z_{(\ell)}$ for $\ell\ne p$ we can divide by $p$.
Averaging also splits the diagonal in $\Z^p$, whence
$M_p\oplus\Z^p\simeq P\oplus\Z$ locally. As kernel invariants
commute with localization, every $\ell$-test vanishes.
\end{proof}

\Needspace{5\baselineskip}
\subsection{The weight of the generic MRC fibre}\label{sec:weight}
Over an algebraically closed field $k$, the absolute Galois
group of the ground field is trivial. For $I_p$ the action
in Proposition~\ref{prop:primes} comes from the function
field of $D$, its MRC base. This suggests the same construction
for any $Z/k$. We pass to $k(B_Z)$ and apply \eqref{eq:max}
to the geometric Picard lattice of the generic MRC fibre $F_Z$.

\Needspace{4\baselineskip}
\begin{defn}\label{def:beta}
Let $\mathcal P$ be the set of primes $p\ge5$.
For a finite Galois quotient $G$ through which the action on
$L_{F_Z}$ factors, put $\beta_p(Z)=B_p(G,L_{F_Z})$. We call
\[
 \beta(Z)=(\beta_p(Z))_{p\in\mathcal P}\quad\text{and}\quad
 \omega(Z)=\sum_{p\in\mathcal P}(p-1)\beta_p(Z)
\]
the \emph{Picard weight} and the \emph{total Picard weight} of
$Z$, respectively.
\end{defn}

\Needspace{4\baselineskip}
\begin{proposition}\label{prop:beta}
The integers $\beta_p$ are stable birational invariants, unchanged by
extension of algebraically closed constants, and
\[
                \beta_p(Z\times Z')=\beta_p(Z)+\beta_p(Z').
\]
Only finitely many are nonzero for each $Z$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:mrc} a stable birational map identifies the
generic MRC fibres up to stabilization and an isomorphism of
the base fields. Lemmas~\ref{lem:pic} and~\ref{lem:max}
give invariance, and only primes dividing the order of the
finite Galois image can occur.

To see additivity, realize the two actions on finite Galois
covers of opens of the two bases. Their product is integral,
since the ground field is algebraically closed, and its degree
is the product of the degrees. The product cover therefore has Galois group
$G\times G'$. This remains true for two copies of the same
fibration, since their base points vary independently. As the
Picard varieties vanish, the see-saw principle identifies the
geometric Picard lattice of the product with the direct sum.
Now apply Lemma~\ref{lem:max}. Extending algebraically closed
constants preserves integrality and degrees of the covers as
well as the discrete geometric Picard groups.
\end{proof}

If $Z$ is rationally connected, its MRC base is a point and
the Galois group is trivial. If $Z$ is non-uniruled, the fibre
is a point and the lattice is zero. In the cubic pencil for
the prime $q$, the two components represent $[Y_q]$ and
$[Y_q\times D]$ in $\SB_k$. Both have weight zero since $Y_q$
is rationally connected and $D$ is non-uniruled. The MRC
fibration of $I_q$ is its projection to $D$. Thus
Proposition~\ref{prop:primes} gives
\[
          \beta_p(Y_q)=\beta_p(D)=0,\qquad \beta_p(I_q)=\mathbf 1_{p=q}.
\]
The coefficients $p-1$ reflect the dimensions of the norm-one tori.
In particular, $\omega(I_p)=p-1$.

\Needspace{10\baselineskip}
\section{Stable birational multiplicities}\label{sec:orders}

The Picard weight distinguishes the double loci $I_p$.
Each $X_{p,\la}$, however, is retract rational and hence
rationally connected. Its MRC base is a point, so
$\beta(X_{p,\la})=0$. How can we use the weight to count factors
in a product over $\C$? We apply it to the individual terms of
the volume \eqref{eq:cubicvolume} and associate a polynomial to
the generic member $X_t$. The construction is multiplicative,
so a simple root for $X_t$ becomes a root of multiplicity $m$
for $X_t^m$.

Two difficulties remain. First, we must distinguish several
equations over one plane from the same equations over
independent planes. The coherent cohomology of the strata
will distinguish these cases. Second, the volume of an
auxiliary factor $W$ can vanish. The polynomial of the whole
product then vanishes as well. In Section~\ref{sec:orders2}
we overcome this difficulty by working on the fibres of the
MRC fibration.

\Needspace{5\baselineskip}
\subsection{One polynomial for each plane}\label{sec:system}

Consider two copies of \eqref{eq:affine} with the same $p$ and
$\la$. In the product $X_{p,\la}^2$ the two points of the plane
vary independently. We can also require the two equations to
lie over the same point $[x:y:z]$ of the plane, keeping their
norm coordinates separate. The first construction uses two
planes and the second uses one. We shall see that the stable
birational class determines how the equations were grouped.

\Needspace{8\baselineskip}
\begin{defn}\label{def:systems}
For a set $S$ write $\N^{(S)}$ for the finitely supported
families of nonnegative integers indexed by $S$. Let $\mathcal P$
be the set of primes $p\ge5$ and put
\[
             \mathcal A=\N^{(\mathcal P)}\setminus\{0\}.
\]
A nonempty \emph{system of norm equations over one plane} is
specified by a vector $\alpha=(\alpha_p)\in\mathcal A$. For each
prime $p\ge5$ we take $\alpha_p$ equations of degree $p$. All
equations use the same pencil $u_\la$, and each has its own norm
coordinates. Write $\epsilon_p$ for the vector corresponding to
a single equation of degree $p$.
\end{defn}

We first work over the line. For $\alpha\in\mathcal A$ write
$\Delta_\alpha$ for the
union of the branch sets $\Delta_p$ with $\alpha_p>0$. Over
$\PP^1\setminus\Delta_\alpha$ form the fibre product of the
compactified torus families with multiplicities $\alpha_p$.
Taking the reduced closure in the fibre product over the full
line and resolving away from the smooth open gives $Y_\alpha$.
The morphism $Y_\alpha\to\PP^1$ is smooth off $\Delta_\alpha$,
so the calculation in Section~\ref{sec:components} allows us to use
the same cubic $D$ and $e=2$ for the entire system. Put
$I_\alpha=Y_\alpha\times_{\PP^1}D$.

Write $X_{\alpha,t}$ for the generic member of the resulting
pencil, as in Proposition~\ref{prop:volume}. For $\la$
transcendental over $\Q$ let $X_{\alpha,\la}$ be a smooth
projective model of the pullback of $Y_\alpha$ by $u_\la$.
For a single equation of degree $p$ we write
$X_{p,t}=X_{\epsilon_p,t}$ and take $X_{\epsilon_p,\la}=X_{p,\la}$.
Two such equations on the same plane give $X_{2\epsilon_p,\la}$.
Since each equation of degree $p$ contributes $p-1$ to the
dimension of the generic fibre, we have
\[
                \dim X_{\alpha,\la}=2+\sum_p(p-1)\alpha_p .
\]

In Proposition~\ref{prop:beta} the Galois covers had independent
bases. Here they all lie over $D$, so we cannot assume that
their splitting fields are disjoint. Nevertheless the geometric
Picard lattice at the generic point of $D$ is
\[
                       \bigoplus_q M_q^{\oplus\alpha_q}.
\]
Take a common Galois group with its projections onto the $S_q$.
For $q\ne p$ the lattice $M_q$ is stably permutation over $\Zp$
by Proposition~\ref{prop:primes}. This property is preserved by
inflation, restriction to a subgroup and passage to kernel
invariants. Thus each such summand contributes zero to every
test at $p$. On the $\alpha_p$ copies of $M_p$ the actions are
identical. Their total contribution is
at most $\alpha_p$, and if $\alpha_p>0$ the test lifted from
the normalizer in $S_p$ attains this value.
Since $I_\alpha\to D$ is the MRC fibration,
\begin{equation}\label{eq:multiple}
               \beta_p(I_\alpha)=\alpha_p,\qquad \beta_p(Y_\alpha)=0 .
\end{equation}
The second equality follows because $Y_\alpha$ is retract rational.
Indeed the product of the torus retractions spreads over the line,
and after pullback over the plane it gives retract rationality of
$X_{\alpha,\la}$ as well.

\Needspace{7\baselineskip}
The weight forgets how the equations were grouped. For instance,
$I_\alpha\times I_\gamma$ and $I_{\alpha+\gamma}$ both have
weight $\alpha+\gamma$, whereas their MRC bases are $D\times D$
and $D$, respectively. The coherent cohomology of the two
varieties distinguishes these cases. On a smooth projective
model of $E$ we consider the polynomial of Larsen and Lunts
\cite[Definition~3.4]{LL}
\[
     \hpol_E(z)=\sum_{i\ge0} h^i(E,\mathcal O_E)z^i .
\]
It equals one for a point and $1+gz$ for a curve of genus $g$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:hodge}
The polynomial $\hpol_E$ is a stable birational invariant, multiplicative
on products, with $\deg\hpol_E\le r(E)$. If $E$ is rationally connected,
then $\hpol_E=1$. For the norm family one has
$\hpol_{I_\alpha}=\hpol_D=1+z$.
\end{lemma}
\begin{proof}
After comparison with $\C$, Hodge symmetry gives the formula
of Larsen and Lunts in terms of regular forms. They note that
$\hpol_E$ is birationally invariant and multiplicative, so
$\hpol_{\PP^m}=1$ gives stable birational invariance.

We will also use that a dominant rational map between smooth
projective varieties pulls back regular forms injectively.
Properness gives a map in codimension one, forms extend across
codimension two, and separability gives injectivity.

On a rationally connected variety every regular form of positive
degree vanishes. Its restriction as a section of the ambient
bundle along a very free curve is zero, since the pulled-back
cotangent bundle is a sum of negative line bundles. Such curves
pass through a general point \cite[IV, Section~3]{Kollar}.

Now resolve the MRC fibration and let $F$ be a general fibre.
The conormal sequence is
\[
 0\longrightarrow\mathcal O_F^{r(E)}
  \longrightarrow\Omega_E^1|_F\longrightarrow\Omega_F^1
  \longrightarrow0 .
\]
For $i>r(E)$ the induced filtration of $\Omega_E^i|_F$ has
successive quotients that are sums of $\Omega_F^j$ with $j>0$.
None has a nonzero section, since $F$ is rationally connected.
A regular $i$-form on $E$ therefore vanishes along a general
fibre, proving the degree bound.

Finally the generic fibre of $I_\alpha\to D$ is unirational
over $k(D)$. Spreading out gives dominant rational maps
$D\times\PP^m\dto I_\alpha\to D$ for some nonnegative integer $m$. Since $\hpol_{D\times\PP^m}=\hpol_D$,
injectivity of both pullbacks gives
$\hpol_{I_\alpha}=\hpol_D$. This works for every curve $D$
used here.
\end{proof}

Thus $\hpol_{I_\alpha\times I_\gamma}=(1+z)^2$, whereas
$\hpol_{I_{\alpha+\gamma}}=1+z$. To record both the polynomial
and the Picard weight of each stratum, let $k$ be algebraically
closed of characteristic zero and put $K=\pui{k}{t}$. Write
$\svars^\alpha=\prod_p s_p^{\alpha_p}$ and define
\begin{equation}\label{eq:R}
 R:\Z[\SB_K]\xrightarrow{\ \vol\ }\Z[\SB_k]
     \xrightarrow{\ \mathcal W\ }\Z[z,\svars],\qquad
     \mathcal W([E])=\hpol_E(z)\svars^{\beta(E)} .
\end{equation}
Both arrows are ring homomorphisms and each polynomial involves
only finitely many variables. We call $R([V])$ the \emph{specialization
polynomial} of $V/K$. For the cubic, \eqref{eq:multiple} and
Lemma~\ref{lem:hodge} give the three terms in
Table~\ref{tab:strata}. The signs in the second and last
columns are those of the volume formula \eqref{eq:snc}.

\Needspace{10\baselineskip}
\begin{center}
\refstepcounter{table}\label{tab:strata}%
\textsc{Table \thetable.} Contributions to the volume over the cubic\par
\smallskip
\begin{tabular}{@{}lcccc@{}}
\hline
Stratum & Volume term & $r$ & $\beta$ & Polynomial term\\
\hline
$A'$ & $[Y_\alpha]$ & $0$ & $0$ & $1$\\
$B$  & $[Y_\alpha\times D]$ & $1$ & $0$ & $1+z$\\
$I_\alpha$ & $-[I_\alpha]$ & $1$ & $\alpha$ & $-(1+z)\svars^\alpha$\\
\hline
\end{tabular}
\end{center}
Here $A'$ is the blowup of the projective-line bundle $A$ over
$Y_\alpha$, so $[A']=[Y_\alpha]$ in $\SB_k$. Adding the last
column gives
\begin{equation}\label{eq:twos}
             R([X_{\alpha,t}])=1+(1+z)(1-\svars^\alpha).
\end{equation}

Already this formula rules out a rational partner for
$X_{\alpha,\la}$ whenever $\alpha\ne0$ and $\la$ is transcendental
over $\Q$. Indeed, setting $z=-2$ and all $s_p=0$ gives zero
in \eqref{eq:twos} and one on a point. The volume is therefore
a nonunit in $\Z[\SB_k]$, and we apply Lemma~\ref{lem:nonunit}
with $k=\kbar$.

To count the occurrences of a given system in a product we
keep the variables. Over
$\mathcal K=\Q(\svars)$ the polynomial in \eqref{eq:twos} is
linear in $z$. Write
\[
   \Phi_\alpha=1+(1+z)(1-\svars^\alpha),\qquad
   \rho_\alpha=-\frac{2-\svars^\alpha}{1-\svars^\alpha}
\]
for the polynomial and its root. We recover the monomial from the root by
$\svars^\alpha=(\rho_\alpha+2)/(\rho_\alpha+1)$, and hence
recover every $\alpha_p$. Since the
two coefficients of $\Phi_\alpha$ differ by one, Gauss's lemma
shows that the $\Phi_\alpha$ are pairwise nonassociate primes
in $\Z[z,\svars]$. Their multiplicities there agree with the
orders of vanishing at $\rho_\alpha$ in $\mathcal K[z]$.
Only finitely many variables enter each calculation.

\Needspace{10\baselineskip}
\subsection{Multiplicities on the MRC fibres}\label{sec:orders2}
For a product of the $X_{\alpha,t}$, the order at $\rho_\alpha$
counts the occurrences of the system $\alpha$. If we multiply
two such products by the same $W$, we can subtract the order
of $R([W])$ provided this polynomial is nonzero. Even for a smooth
plane cubic this polynomial can vanish.
\begin{example}\label{ex:triangle}
The cubic $xyz=t(x^3+y^3+z^3)$ has smooth generic fibre $C$.
At a singular point with $xyz\ne0$ the partial derivatives would imply
$27t^3=1$, and a zero coordinate is impossible at a singular point.
The special fibre is a triangle and the coefficient of $t$ is a unit at
the vertices. Thus the model is semistable and
$\vol([C])=3[\PP^1]-3[*]=0$ in $\Z[\SB_k]$. The polynomial
of $X_{p,t}\times C$ vanishes
identically, independently of $p$. Its MRC fibration, however, has fibre
$X_{p,t}$ over every point of $C$.
\end{example}

In this example every closed fibre recovers the polynomial
of $X_{p,t}$. In general the fibre polynomials may vary, so
we shall retain their common factors over a suitable open.

The MRC fibration enters at two stages. Before
specialization we take a general \emph{closed} MRC fibre of
the original variety. Its rational connectedness ensures that
its polynomial is nonzero. After specialization we use the
\emph{generic} MRC fibre of each stratum to compute its Picard
weight, as in Section~\ref{sec:weight}.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:dual}
For every smooth projective integral $V/K$ of dimension $d$,
\[
          \deg_z R([V])\le d,\qquad
          R([V])(-1,\mathbf1)=\chi(V,\mathcal O_V).
\]
In particular the polynomial is nonzero if $V$ is rationally connected.
\end{lemma}
\begin{proof}
Every stratum in \eqref{eq:snc} has dimension at most $d$,
so Lemma~\ref{lem:hodge} gives the degree bound, with
$\deg_z0=-\infty$. Evaluation at $(-1,\mathbf1)$ replaces each
stratum $E$ by its coherent Euler characteristic. Indeed, even
if $E$ is only proper, a smooth projective modification
$f\colon\widetilde E\to E$ satisfies
$Rf_*\mathcal O_{\widetilde E}=\mathcal O_E$, since $E$ is
smooth in characteristic zero. Thus
$\hpol_E(-1)=\chi(\widetilde E,\mathcal O_{\widetilde E})
=\chi(E,\mathcal O_E)$.

To see that the
alternating sum gives the Euler characteristic of the entire
special fibre, adjoin one component $B$ at a time. If $A$ is
the union already obtained, then
\[
 0\to\mathcal O_{A\cup B}\to\mathcal O_A\oplus\mathcal O_B
        \to\mathcal O_{A\cap B}\to0
\]
is exact and $A\cap B$ is again a reduced normal crossings
union. The result follows by induction and constancy of the
Euler characteristic in proper flat families
\cite[Tag~0B9T]{Stacks}. For rationally connected $V$ it is
one by Lemma~\ref{lem:hodge}.
\end{proof}

\subsubsection*{A common divisor on the MRC fibres.}
Fix a variety $Z/K$ and a root $\rho=\rho_\alpha$. On a
nonempty open of the MRC base $B_Z$ with rationally connected
fibres $F_b$, let $n_b$ be the order of $R([F_b])$ at $\rho$
for each closed point $b$.
We want to count the factors common to all fibres after
shrinking the base. Equivalently, we seek the largest order
that is a lower bound for every $n_b$ on some nonempty open.
This is
\[
                   \max_{U\ne\varnothing}\ \min_{b\in U} n_b ,
\]
where $U$ runs through nonempty opens and $b$ through their
closed points. The maximum exists because the fibre dimension
bounds all these orders. Taking the monic gcd on a sufficiently
small open computes these maxima simultaneously for every root.

The essential point is that this common divisor is
multiplicative on products, even though the open on which it
stabilizes need not be a product. We work over a factorial
domain so that we can use the same argument for fields of
definition and deformations.

Let $L$ be algebraically closed of characteristic zero. Spread
a smooth projective model of the generic MRC fibre of $Z/L$ over
an open of $B_Z$. Shrinking this open and spreading very free
curves, we may take the closed fibres $F_b$ to be smooth,
projective, integral and rationally connected.
For a factorial domain $A$ put $A^\bullet=(A\setminus\{0\})/A^\times$.
Thus we identify nonzero elements that differ by a unit.
The length of an element of $A^\bullet$ is the number of its
irreducible factors counted with multiplicity.

\Needspace{12\baselineskip}
\begin{lemma}\label{lem:gcd}
Let $f\colon\SB_L\to(A,\cdot)$ be a monoid homomorphism. Assume that
for rationally connected $V$ the value $f([V])$ is nonzero and
its length is bounded in terms of $\dim V$. For nonempty opens
$U$ in the domain of the family put
\[
                 g_U(Z)=\gcd_{b\in U(L)} f([F_b])\ \in A^\bullet .
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item On some nonempty open this gcd is unchanged by further
shrinking. The resulting value $g_f(Z)$ depends only on $[Z]\in\SB_L$.
\item One has $g_f(Z\times Z')=g_f(Z)g_f(Z')$. For rationally
connected $Z$, $g_f(Z)$ is the class of $f([Z])$ in $A^\bullet$.
\item Suppose $L_0\subseteq L$ is algebraically closed and
$f([V_L])$ is a unit for every rationally connected $V/L_0$.
Then $g_f(Z)=1$ for every class defined over $L_0$. For a fixed
irreducible $\pi\in A$, the same implication holds with both
unit conditions replaced by vanishing of the order at $\pi$.
\end{enumerate}
\end{lemma}
\begin{proof}
A gcd exists even for this possibly infinite family. Only
irreducibles dividing any one chosen value can occur, and we
take the minimum of their respective orders. Shrinking $U$ can
only increase $g_U$ in the divisibility order. Its length is
bounded by the hypothesis on $f$, since the fibre dimension
is fixed. Choose an open maximizing the length. Every further
shrinking gives the same gcd, and intersecting two maximizing
opens proves uniqueness. By Lemmas~\ref{lem:mrc} and
\ref{lem:spread}(i), stably birational varieties have isomorphic
opens of their MRC bases over which corresponding fibres are
stably birational. This proves \textup{(i)}, including independence
of the chosen models.

For \textup{(ii)} take opens $U,U'$ on which the two gcds
have stabilized. The product family represents the MRC
fibration of the product by Lemma~\ref{lem:mrc}. Its gcd on
$U\times U'$ is the product of the two gcds. We must check
that it stays so on every nonempty open $\Omega\subseteq U\times U'$. Such an open
need not contain a product of nonempty opens. For instance,
in a product of two copies of the same positive-dimensional
base we could remove the diagonal.

The projection of $\Omega$ onto $U$ has open image $V$.
For each $b\in V(L)$ the slice $\Omega_b$ is a nonempty
open of $U'$. These slices may vary with $b$, but the gcd
for the second factor is the same on each of them, since
it has already stabilized on $U'$. Thus in $A^\bullet$ we have
\[
 \gcd_{b'\in\Omega_b(L)} f([F_b\times F'_{b'}])
             = f([F_b])\,g_f(Z').
\]
Taking the gcd over $b\in V(L)$ now gives $g_f(Z)g_f(Z')$
for every nonempty $\Omega$. For rationally connected $Z$
the base is a point and there is just one fibre.

For \textup{(iii)} choose a model and an MRC fibration over
$L_0$ and extend scalars to $L$. The $L_0$-points of the open
base remain dense over $L$, as one sees on affine charts by
expanding coefficients in an $L_0$-basis of $L$. In particular
the stabilizing open contains such a point. Its fibre has unit
value, or order zero at $\pi$, and the same holds for every
divisor of that value.
\end{proof}

\subsubsection*{Multiplicities at a parameter.}
We specialize one parameter at a time, keeping the others fixed.
Let $L$ be an algebraically closed field of characteristic zero
with transcendence basis $\B$ over $\kbar$. An index
$(\alpha,\la)\in\I=\mathcal A\times\B$ specifies a system
of norm equations over one plane as in Definition~\ref{def:systems}
and a parameter $\la$ for its pencil. Write $\ee_{\alpha,\la}$
for the corresponding basis vector of $\N^{(\I)}$. For example,
$\epsilon_p$ specifies one equation of degree $p$, and
$\ee_{\epsilon_p,\la}$ records one copy of $X_{p,\la}$ in a product.
For $\la\in\B$ let
$k=k_\la$ be the relative algebraic closure in $L$ of
$\kbar(\B\setminus\{\la\})$. Fix an embedding
\[
                  j_\la:L\hookrightarrow K=\pui{k}{t}
                  \quad\text{over }k,\qquad \la\longmapsto t .
\]
Such an embedding exists because $L$ is algebraic over $k(\la)$
and $K$ is algebraically closed. Using the same embedding for
all varieties at $\la$, write $R_\la(V)=R([V\times_{j_\la}K])$.

For rationally connected $V$, Lemma~\ref{lem:dual} gives
$R_\la(V)(-1,\mathbf1)=1$ and $\deg_z R_\la(V)\le\dim V$.
Thus $R_\la(V)$ is nonzero and its length in $\mathcal K[z]$,
where $\mathcal K=\Q(\svars)$, is at most $\dim V$. These are
exactly the hypotheses of Lemma~\ref{lem:gcd}.

\Needspace{9\baselineskip}
\begin{defn}\label{def:orders}
Fix $\B$ and the embeddings $j_\la$. The \emph{multiplicity
polynomial} $G_\la(Z)$ is the monic representative of the
stabilized gcd of Lemma~\ref{lem:gcd} for $R_\la$, namely
\[
          G_\la(Z)=\gcd_{b\in U(L)} R_\la(F_b)\quad
          \text{in }\mathcal K[z]
\]
for a sufficiently small nonempty open $U\subseteq B_Z$.
Its orders of vanishing give the \emph{stable birational
multiplicities}
\begin{equation}\label{eq:v}
        v_{\alpha,\la}(Z)=\ord_{z=\rho_\alpha}G_\la(Z),\qquad
        v(Z)=\bigl(v_{\alpha,\la}(Z)\bigr)_{(\alpha,\la)\in\I}.
\end{equation}
\end{defn}

Equivalently, $v_{\alpha,\la}(Z)$ is the largest $n$ such that
$\Phi_\alpha^n$ divides every fibre polynomial over some nonempty
open. For fixed $\la$ one open works for all $\alpha$.

\Needspace{7\baselineskip}
\begin{proposition}\label{prop:add}
The polynomial $G_\la(Z)$ is a multiplicative stable birational
invariant. It equals one if $[Z]$ is defined over $k_\la$, in
particular for all but finitely many $\la$. The multiplicities \eqref{eq:v} are additive, have
finite support in $(\alpha,\la)$ and satisfy
\begin{equation}\label{eq:coarse}
       \sum_{\alpha\in\mathcal A}v_{\alpha,\la}(Z)
             \le\deg_z G_\la(Z)\le\dim F_Z .
\end{equation}
\end{proposition}
\begin{proof}
Lemma~\ref{lem:gcd}(i)--(ii) gives invariance and
multiplicativity, hence additivity of each order. On a
rationally connected variety defined over $k_\la$ the polynomial
$R_\la$ is one by constancy of the volume, Lemma~\ref{lem:hodge}
and vanishing of the Picard weight. Thus $G_\la(Z)=1$ for all
classes defined over $k_\la$ by Lemma~\ref{lem:gcd}(iii).

A model of $Z$ involves coefficients algebraic over the field
generated by finitely many basis elements, so this applies to
all but finitely many $\la$. For each remaining $\la$, the
degree estimate of Lemma~\ref{lem:dual} on any fibre over the
stabilizing open and the distinctness of the roots give
\eqref{eq:coarse}. This proves joint finite support.
\end{proof}

\Needspace{10\baselineskip}
For $i=(\alpha,\la)\in\I$ put $X_i=X_{\alpha,\la}$.
Given $\va=(a_i)_{i\in\I}\in\N^{(\I)}$, write
\[
                 P_{\va}=\prod_{i\in\I}X_i^{a_i},
\]
with the empty product a point. Here each copy of $X_i$ has
its own base plane.

\begin{mainproof}{Theorem}{thm:B}
Take $L=\C$ and use $\I=\mathcal A\times\B$ as the index
set in the theorem.
Each $X_{\gamma,\la'}$ is retract rational by
Section~\ref{sec:system}, so its MRC base is a point.
If $\la=\la'$, then $R_\la(X_{\gamma,\la'})=\Phi_\gamma$
by \eqref{eq:twos}, and $G_\la(X_{\gamma,\la'})$ is the monic
associate of $\Phi_\gamma$. If $\la\ne\la'$, then
$\la'\in k_\la$, so $X_{\gamma,\la'}$ has a model over $k_\la$
and $G_\la(X_{\gamma,\la'})=1$ by Proposition~\ref{prop:add}. Thus
\begin{equation}\label{eq:vdelta}
       v_{\alpha,\la}(X_{\gamma,\la'})=\mathbf 1_{(\alpha,\la)=(\gamma,\la')}.
\end{equation}
Together with Proposition~\ref{prop:add} this gives the
homomorphism
\[
 v\colon\SB_\C\longrightarrow\N^{(\I)},\qquad
 v([X_{\alpha,\la}])=\ee_{\alpha,\la}.
\]
The identity $v(P_{\va})=\va$ shows that $\va\mapsto[P_{\va}]$
is a section. In particular, distinct indices give distinct
stable birational classes. Since $\mathcal A$ is countably
infinite and $|\B|=2^{\aleph_0}$, the free retract has rank
$2^{\aleph_0}$.

Every unit of $\SB_\C$ maps to zero, the only unit of
$\N^{(\I)}$. Thus $P_{\va}$ has no rational partner whenever
$\va\ne0$. In particular, each $X_i$ is not factor rational.
\end{mainproof}

For instance, the two constructions at the beginning of
Section~\ref{sec:system} give
\[
 v(X_{p,\la}^2)=2\ee_{\epsilon_p,\la},\qquad
 v(X_{2\epsilon_p,\la})=\ee_{2\epsilon_p,\la}
 \qquad(\la\in\B).
\]
No common factor can make these varieties stably birational.

The map $v$ depends on the choice of $\B$ and of the
embeddings $j_\la$. Over any algebraically closed field $L$ of positive
transcendence degree over $\Q$ the same construction yields
a free retract indexed by $\mathcal A\times\B$ for a
transcendence basis $\B$ of $L/\kbar$.
Lemma~\ref{lem:nonunit} likewise gives
Theorems~\ref{thm:A} and~\ref{thm:family} over $L$.
Over $\kbar$ there is no transcendental parameter to specialize.
Our argument does not decide whether every retract rational
variety over $\kbar$ is stably rational.

For any transcendental $\la$, choose a basis containing $\la$.
The corresponding multiplicity shows that
$X_{p,\la}\times W\not\sbir W$ for every $W$, answering the
question in Section~\ref{sec:intro}. For descent we can choose a different
basis for each parameter. It suffices that the other factors
contribute nonnegatively to the multiplicity being tested.

\Needspace{9\baselineskip}
\begin{corollary}\label{cor:fields-product}
Let $c_1,\ldots,c_q\in\C$ be transcendental over $\Q$, with
repetitions and algebraic dependence allowed. For
$P=\prod_{i=1}^q X_{5,c_i}$ and $K\subseteq\C$ algebraically
closed, the comparison
\[
                  P\times U\times W\sbir Y_\C\times W
\]
holds over $\C$ for some integral $K$-variety $Y$ and integral
complex varieties $U,W$ if and only if $c_1,\ldots,c_q\in K$.
In particular the least algebraically closed field of definition
of $[P]\in\SB_\C$ is the algebraic closure of
$\Q(c_1,\ldots,c_q)$ in $\C$.
\end{corollary}
\begin{proof}
If the parameters lie in $K$, take the product model over $K$
given by \eqref{eq:example} and \eqref{eq:affine}, and let
$U,W$ be points. Conversely,
suppose $c_i\notin K$. As $K$ is algebraically closed, we can
adjoin $c_i$ to a transcendence basis of $K/\kbar$ and complete
it to a basis $\B$ of $\C/\kbar$. Then $K\subseteq k_{c_i}$.
Proposition~\ref{prop:add} gives $G_{c_i}(Y_\C)=1$.

Write $v_i=v_{\epsilon_5,c_i}$ for this choice of $\B$.
Applying $v_i$ and cancelling $v_i(W)$ gives
\[
              0=v_i(Y_\C)=v_i(P)+v_i(U)\ge v_i(X_{5,c_i})=1
\]
by \eqref{eq:vdelta}. Only the parameter being tested has to
belong to $\B$, since all other factors contribute nonnegatively.
\end{proof}

Corollary~\ref{cor:fields-product} holds more generally for
$P=\prod_{i=1}^q X_{\alpha_i,c_i}$, with the same auxiliary
factors $U,W$ and the same formula for the least algebraically
closed field of definition. Each factor comes from a
nonempty system of norm equations over its own plane, and
$\alpha_i$ records the number of equations of each prime degree
$p\ge5$ on that plane. The parameters $c_i$ are transcendental
over $\Q$ and may repeat or be algebraically dependent.
If they all lie in $K$, the equations give a model over $K$.
For any $c_i\notin K$, extend a transcendence basis of $K/\kbar$
to one of $\C/\kbar$ containing $c_i$. Then $v_{\alpha_i,c_i}$
vanishes on $Y_\C$ but is positive on $P$, since the chosen
factor contributes one by \eqref{eq:vdelta} and every other
factor contributes a nonnegative integer. Cancelling
$v_{\alpha_i,c_i}(W)$ gives the same contradiction. We may
choose the basis separately for each parameter we test.

\subsection{Independent classes over a function field}\label{sec:single}
To construct the multiplicities in Theorem~\ref{thm:B}\textup{(ii)},
we specialized each element of a transcendence basis to zero
in turn. Over
$\overline{\Q(\tau)}$ we have only one parameter, but we
can specialize it at different points of the line. This
already gives infinitely many independent classes from the
quintic pencil.

Let $k$ be algebraically closed of characteristic zero and put
$L=\overline{k(\tau)}$ for an indeterminate $\tau$.

\Needspace{6\baselineskip}
\begin{corollary}\label{cor:shifts}
There is a positive integer $N$ such that the classes
\[
                        [X_{5,\tau-nN}]\qquad(n\in\Z)
\]
freely generate a retract of $\SB_L$. This holds in particular
over $\overline{\Q(\tau)}$ and over $\C$.
\end{corollary}
\begin{proof}
We may assume that $k$ is uncountable. Indeed, after extending
$k$ to an uncountable algebraically closed field, we can compose
base change on stable birational classes with the left inverse
constructed over the larger field. This gives a left inverse
over $L$ for the same generators.

Let $S$ be a finite subset of the parameter line such that
the quintic pencil is smooth and projective with geometrically
integral fibres off $S$. Any positive integer $N$ with
$S\cap N\Z\subseteq\{0\}$ suffices. For example, take $N$
larger than the absolute value of every integer in $S$.
Then whenever one translate specializes to zero, every other
translate has good reduction.

For each $n\in\Z$ fix a $k$-embedding $L\hookrightarrow\pui{k}{t}$
sending $\tau$ to $nN+t$. Take the order at $\rho_{\epsilon_5}$
of the stabilized gcd for this embedding, as in
Definition~\ref{def:orders}. Lemma~\ref{lem:gcd}(ii) gives additivity, and
\eqref{eq:twos} gives order one on the $n$-th generator. For $j\ne n$ the parameter of the $j$-th pencil
specializes to $(n-j)N$. At a point of good reduction the
polynomial is a monomial in $\svars$ times a nonzero polynomial
in $\Z[z]$, so its order at the nonconstant root
$\rho_{\epsilon_5}$ is zero.

It remains to prove finite support. Proposition~\ref{prop:add}
used the fact that a model involves only finitely many basis
elements. Here every translate involves the same element $\tau$.

For a given variety $Z$ we can test all the orders on a single
closed MRC fibre. Choose for each $n\in\Z$ an open on which
the corresponding gcd has stabilized. Since $L$ is uncountable,
these countably many opens have an $L$-point in common.
The fibre there descends to a finite extension of $k(\tau)$ and has good reduction away from finitely
many points of the corresponding curve. Only their images on
the line can give nonzero orders on this fibre, hence on the
gcds. For $\C$ take $k$ to be the relative algebraic closure
of $\kbar(\B\setminus\{\tau\})$ for a basis $\B$ containing $\tau$.
\end{proof}

\Needspace{8\baselineskip}
\begin{remark}\label{rem:degrees}
One can instead fix the specialization $\tau\mapsto t$ and
vary the curve. Replace $u_\tau$ by $u^{(r)}_\tau$ of
Section~\ref{sec:components} for any integer $r\ge3$. By Lemma~\ref{lem:field}
the intersection still has Picard weight $\epsilon_5$, but
the Fermat curve now has genus $g_r=(r-1)(r-2)/2$.
Table~\ref{tab:strata} with $1+g_rz$ in place of $1+z$ gives
\[
                 1+(1+g_r z)(1-s_5).
\]
The roots are distinct as $r$ varies. The orders of $G_\tau$
at these roots are additive and have finite support by
Proposition~\ref{prop:add}. They send the resulting sixfolds to
the respective basis vectors, so these classes too freely
generate a retract of $\SB_L$.
\end{remark}

\Needspace{9\baselineskip}
\section{Fields of definition in dimension six}\label{sec:fields}

Each factor of the product in Corollary~\ref{cor:fields-product}
depends on one parameter. To prove Theorem~\ref{thm:fields}
we must recover arbitrarily many algebraically independent
parameters from the stable birational class of a single sixfold.

We keep the quintic norm equation and vary the curve in the
double locus. Consider first two algebraically independent
parameters $\la,a$. We retain $\la$ as the parameter of the
pencil and replace the Fermat cubic by the plane quartic
\[
                    z_0^4=xy(x-y)(x-ay).
\]
Its projection to the line has branch set $\{0,1,\infty,a\}$,
which we shall move away from the bad fibres of $\pi_5$.
The genus is independent of $a$, so the polynomial of
Remark~\ref{rem:degrees} cannot distinguish these curves.
Their isomorphism classes determine $a$ up to finitely many
choices.

For a curve $C$ of genus $g$ the two strata that fibre over
$C$ contribute the same factor $1+gz$. We attach to both an
additional variable $x_C$ recording the isomorphism class of
$C$. Writing $s=s_5$ for the variable attached to the prime
$5$, we obtain the linear factor
\[
                         1+(1+gz)x_C(1-s).
\]
Its root determines the isomorphism class of $C$.

Suppose the class of the sixfold is defined over an algebraically
closed field $K\subseteq\C$. The displayed factor must then
divide the multiplicity polynomial of a model over $K$. If
$K$ omits a parameter, we shall choose a valuation for which
either the model becomes constant or the curve can vary while
the model stays fixed. In the first case the polynomial of the
model is one. In the second, a fixed nonzero polynomial would
have infinitely many roots.
The main difficulty is the choice of valuation.

\Needspace{10\baselineskip}
\subsection{The curve in the pencil}
Let $F\subseteq\C$ be an algebraically closed field of positive
finite transcendence degree over $k=\kbar$. Choose a
transcendence basis $\la,a_1,\ldots,a_m$ of $F/k$. The case
$m=0$ follows from Corollary~\ref{cor:fields-product}. For
$m\ge1$ write $\va=(a_1,\ldots,a_m)$ for the tuple of branch
parameters and put $d=m+3$.

Recall that $\Delta_5$ is the branch set of $w\mapsto w^5-w$.
Apply a fractional linear transformation over $k$ to the list
\[
                     0,\ 1,\ \infty,\ a_1,\ldots,a_m .
\]
Choose the transformation so that the first three images are
finite and avoid both $\Delta_5$ and the roots of $u^{d+2}=-2$.
The other images do so by transcendence. With $\xi$ running
through the transformed list, use coordinates $[x:y:z_0]$ on
the plane and put
\[
 b=z_0^d-\prod_\xi(x-\xi y),\qquad C_{\va}=(b=0)\subset\PP^2,
 \qquad g=\frac{(d-1)(d-2)}2 .
\]
The roots are simple, so $C_{\va}$ is smooth of genus $g\ge3$.
Projection by $[x:y]$ is a cyclic cover of degree $d$, totally
ramified at the listed values and unramified elsewhere.

The abstract curve determines $\va$ up to finitely many choices.
Indeed, its finite automorphism group contains only finitely many
possible deck groups. For each of them the quotient determines
the branch set up to a projective transformation. Ordering the
points and normalizing the first three to $0,1,\infty$ gives
only finitely many lists. This argument works over any
algebraically closed extension of $k$.

Take the pencil \eqref{eq:pencil} for $Y_5$ and $C_{\va}$ with
$e=2$ at the parameter $\la$. Its map from the plane is
\[
             [xb+2\la y^{d+1}:yb-\la x^{d+1}].
\]
The branch values of $C_{\va}\to\PP^1$, the set $\Delta_5$
and the roots of $u^{d+2}=-2$ are pairwise disjoint, as
required in Section~\ref{sec:components}.
The quintic retains its group $S_5$ on the curve and on the
plane. Indeed, the intersection of its splitting field with
the curve field is unramified everywhere over the line, and
$b(0,0,1)=1$ gives the exceptional section on the plane as in
Lemma~\ref{lem:field}.

Since $\la$ is transcendental over $k(\va)$, we may apply
Lemma~\ref{lem:pencilmodel} and Proposition~\ref{prop:volume}
over an algebraic closure of $k(\va)$ with $\la$ as the pencil
parameter. The equation is defined over $k(\la,\va)$, and
smoothness and geometric integrality descend to this field.
We thus obtain a smooth projective sixfold birational to the
pullback of the norm torus. Its base change $X$ to $\C$ is
retract rational by Lemmas~\ref{lem:endo} and~\ref{lem:retract}.

\Needspace{10\baselineskip}
\subsection{Recovering the curve from the volume}
Keep the genus $g\ge3$ fixed. Let $\Omega$ be an algebraically
closed extension of $k$ and put $H=\pui{\Omega}{t}$. For an
integral $\Omega$-variety $E$ and a smooth projective curve $C$
of genus $g$ over $\Omega$, let $m_C(E)$ count dominant rational
maps $E\dto C$ modulo automorphisms of $C$. We may replace $E$
by a smooth projective model. Since $g\ge3$, every such curve
is of general type. By Maehara's finiteness theorem \cite{Mae}
(see also \cite[Section~1]{BJR}), only finitely many such maps
occur up to birational equivalence of the target, even as $C$
varies. For smooth projective curves
this is the same as isomorphism. Introduce one indeterminate
$x_C$ for each isomorphism class and set
\[
                         \mathcal M_g(E)=\prod_C x_C^{m_C(E)} .
\]
For the two strata lying over our curve we want precisely one
factor $x_C$. We also need the assignment to respect products.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:curve-factor}
$\mathcal M_g$ is multiplicative on stable birational classes. It takes the value one
on rationally connected varieties and the value $x_C$ on
varieties whose MRC base is a curve $C$ of genus $g$.
\end{lemma}
\begin{proof}
A dominant rational map $E\times E'\dto C$ factors through one
of the two projections. To see this, take smooth projective
models and pull back two independent regular one-forms on $C$.
Their pullbacks $(u_i,w_i)$, $i=1,2$, in the direct sum of the
spaces of forms on the factors are independent, as in
Lemma~\ref{lem:hodge}. Their wedge vanishes. Its mixed component gives
\[
                         u_1\otimes w_2=u_2\otimes w_1 .
\]
If the two tensors were nonzero, the two pullbacks would be
proportional. Thus both tensors vanish, and independence
forces either $u_1=u_2=0$ or $w_1=w_2=0$. Suppose, for instance,
that $w_1=w_2=0$. The restriction to a general slice
$\{e\}\times E'$ pulls back a nonzero one-form on $C$ to zero.
By separability the restriction is constant. Fixing a general
$e'\in E'$ now gives the rational map $E\dto C$ through which
the original map factors. The other case is symmetric.

Thus $m_C$ is additive. It vanishes on rationally connected
varieties, in particular on projective spaces, which gives
stability. Every map to such a curve factors through the MRC
base. A nonconstant map between curves of the same genus
$g\ge2$ is an isomorphism by Riemann--Hurwitz, so a base $C$
contributes exactly one factor $x_C$.
\end{proof}

We now refine the specialization polynomial of \eqref{eq:R}.
For an integral $H$-variety $V$, apply $\vol$ to $[V]$ and
then weight each term by the rule
\[
           [E]\longmapsto \hpol_E(z)s^{\beta_5(E)}\mathcal M_g(E).
\]
Denote the resulting polynomial by $R_g(V)$. Both operations
are multiplicative. By Lemma~\ref{lem:dual}
we have $\deg_z R_g(V)\le\dim V$ and, for rationally connected
$V$, evaluation at $z=-1$, $s=1$ and all $x_C=1$ gives one.

Apply Lemma~\ref{lem:gcd} over $H$ with $f([V])=R_g(V)$ and
$A=\Q(s,(x_C)_C)[z]$. Each coefficient involves finitely many
variables, and the $z$-degree bounds the length. For an integral
$H$-variety $Z$, let $G_g(Z)$ be the monic gcd of the polynomials
$R_g(F_b)$ of the closed fibres over a sufficiently small nonempty
open of the MRC base $B_Z$. The polynomial $G_g(Z)$ is nonzero
and multiplicative in $Z$. For rationally connected varieties
over $\Omega$ the three weights $\hpol_E$, $s^{\beta_5(E)}$ and
$\mathcal M_g(E)$ are all one. Thus $G_g(Z)=1$ on classes defined over
$\Omega$ by part \textup{(iii)} of the lemma.

\Needspace{7\baselineskip}
\subsubsection*{Specializing the curve.}
For the specialization to be useful we must allow the branch
parameters to vary with $t$. We verify that only their residues
enter the polynomial.

Suppose $j:\C\hookrightarrow H$ fixes $k$, $j(\la)$ has positive
valuation and the $j(a_i)$ are units with residues $\bar a_i$
algebraically independent over $k$. Write $X_j$ for the base
change along $j$ and $C=C_{\bar{\va}}$. We claim that
\begin{equation}\label{eq:curve-factor}
 G_g(X_j)\ \text{is the monic associate of}\quad
             \Phi_C=1+(1+gz)x_C(1-s).
\end{equation}
Choose a positive integer $N$ so that the $j(a_i)$ and $j(\la)$ all lie in
$\Omega[[t^{1/N}]]$. Independence of the residues makes every
nonzero element of $j(k(\va))$ a unit there. Since $j(\la)$ has
positive valuation, substitution therefore defines a homomorphism
$k(\va)[[\la]]\to\Omega[[t^{1/N}]]$. The blowup charts of
Lemma~\ref{lem:pencilmodel} are defined over the source ring.
After base change the curve reduces to $C$. With $\pi=t^{1/N}$,
a local equation $xy=\la$ becomes $xy=\pi^q$ up to a unit, where
$q=\ord_\pi j(\la)$ is a positive integer.
These charts are strictly toroidal, so the same closed strata
give the volume \cite[Section~2.2, Theorem~2.4]{NO}. Writing
$Y_5$ also for its base change to $\Omega$, we obtain
\[
  \vol([X_j])=[Y_5]+[Y_5\times C]-[Y_5\times_{\PP^1}C]
                         \qquad\text{in }\Z[\SB_\Omega].
\]
The last two varieties have MRC base $C$, so both contribute
$x_C$ by Lemma~\ref{lem:curve-factor} and have Hodge polynomial
$1+gz$ by Lemma~\ref{lem:hodge}. Only the intersection has
nonzero $\beta_5$, equal to one by Proposition~\ref{prop:primes}
and the unchanged Galois group. Since $X_j$ is rationally
connected, its single fibre polynomial gives \eqref{eq:curve-factor}.

In particular, nonisomorphic curves of genus $g$ give distinct
roots $-(1+(x_C(1-s))^{-1})/g$. To exclude descent we shall
produce infinitely many of these roots for a single nonzero
polynomial.

\Needspace{10\baselineskip}
\subsection{Choosing the valuation}
The residue field of the proposed model may contain a branch
parameter even when the field of definition does not. Take
$\la,a,b$ algebraically independent over $k$ and let
$L=k(\la,a+\la b)$. The parameter $a$ is transcendental over
$L$, yet if we set $\la=t$ and leave $a,b$ constant, the
residue of $a+\la b$ is $a$. Thus the residue field of $L$
would already contain the parameter we want to vary.

Instead take $A,B$ algebraically independent over $k$ and set
\[
              \la=t,\qquad a=A,\qquad b=B/t .
\]
Now the image of $L$ is $k(t,A+B)$, with residue field
$k(A+B)$, and $A$ remains transcendental over that field.
The next lemma makes this choice for a general field $L$
of definition of a proposed model. In case \textup{(i)} the
model becomes constant. In case \textup{(ii)} the coefficients
of its defining equations lie in a Puiseux field over $k'$,
while at least one branch parameter still has residue
transcendental over $k'$.

\Needspace{11\baselineskip}
\begin{lemma}\label{lem:field-place}
Let $k=\kbar$ and $\va=(a_1,\ldots,a_m)$ with $m\ge1$.
Suppose that $\la,a_1,\ldots,a_m\in\C$ are algebraically
independent over $k$. Let $L\subseteq\C$ be finitely generated
over $k$ and put
$L^+=L(\la,\va)$. If $r=\tr_L L^+>0$, there is a $k$-embedding
$j:\C\hookrightarrow H=\pui{\Omega}{t}$ for some algebraically
closed $\Omega$ such that $j(\la)$ has positive valuation and
the $j(a_i)$ are units with residues $\bar a_i$ algebraically
independent over $k$. Moreover, we may arrange that either
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item $j(L)\subseteq\Omega$, or
\item $j(L)\subseteq\pui{k'}{t}$ for an algebraically closed
subfield $k'\subseteq\Omega$ containing $k$, with
$\tr_{k'} k'(\bar{\va})=r$.
\end{enumerate}
\end{lemma}
\begin{proof}
We first choose a divisorial valuation $w'$ on $L^+$ extending
the $\la$-adic valuation of $k(\la,\va)$ up to scaling. Write
$\kappa$ for residue fields. We want $w'$ to be trivial on $L$
or to satisfy
\begin{equation}\label{eq:residue-rank}
        \tr_{\kappa(w'|_L)}\kappa(w'|_L)(\bar{\va})=r .
\end{equation}
We shall then realize $w'$ by a series embedding with the
required control on the coefficients of $j(L)$.

\emph{Restriction to $L$.}
Begin with any divisorial extension $w$ of the $\la$-adic
valuation. For example, give a transcendence basis of
$L^+/k(\la,\va)$ independent residues over $k(\bar{\va})$
and extend across the finite extension. If $w$ is trivial
on $L$, take $w'=w$ and pass to the series embedding below.

Otherwise put $u=w|_L$, $\ell=\tr_k L$. Then $u$ is discrete
and
\[
 \ell+r-1=\tr_k\kappa(w)\le\tr_k\kappa(u)+r\le\ell-1+r .
\]
Indeed, lifts of independent residues over $\kappa(u)$ are
algebraically independent over $L$, as one sees by dividing a
putative relation by a coefficient of least value and reducing.
For the second inequality, a uniformizer of $u$ is transcendental
over the field generated over $k$ by lifts of a residue
transcendence basis. Thus $\tr_k\kappa(u)=\ell-1$ and the
valuation ring $R$ of $u$ is essentially of finite type over $k$.
To see the latter, normalize the polynomial ring on those lifts
and the uniformizer in $L$. The centre lies over the height-one
prime generated by the uniformizer, so localization gives a
discrete valuation ring dominated by $R$, hence equal to $R$.

\emph{Choosing a divisor above $\la=0$.}
We have proved that $\tr_{\kappa(u)}\kappa(w)=r$.
For the application to the covering curve, we need the residues
of the branch parameters $a_i$ themselves to account for all
$r$ dimensions whenever the valuation is nontrivial on $L$.
The example preceding the lemma shows why the dimension count
alone does not suffice. We therefore choose a divisor above
$\la=0$ on a model generated over $R$ by $\la$ and the $a_i$.
Put
\[
                        A=R[\la,\va]\subseteq\mathcal O_w .
\]
Inside the centre of $w$ on $A$ choose a prime $\mathfrak q$
minimal over $(\la)$. It has height one. Its contraction to
$k[\la,\va]$ contains $(\la)$ and is contained in the contraction
of the centre, which is $(\la)$ as well. Localize the normalization
of $A$ at a prime above $\mathfrak q$. This gives a divisorial
valuation $w'$ of $L^+$ with $w'(\la)>0$ and the $\bar a_i$
still algebraically independent over $k$.

If $\mathfrak q\cap R=0$, the restriction of $w'$ to $L$ is
trivial. Otherwise $\mathcal O_{w'}\cap L=R$. Since $A/\mathfrak q$
is generated over $\kappa(u)$ by the $\bar a_i$, the dimension
formula gives
\[
   \ell+r-1=\tr_k\operatorname{Frac}(A/\mathfrak q)
            =\tr_k\kappa(u)(\bar{\va}).
\]
Subtracting $\tr_k\kappa(u)=\ell-1$ proves \eqref{eq:residue-rank}.

\emph{The series embedding.}
Choose a transcendence basis of $\kappa(w')/k$ starting with
one of $\kappa(w'|_L)/k$. Lift it to units
$b_1,\ldots,b_n$ of $\mathcal O_{w'}$, taking the initial lifts
$b_1,\ldots,b_h$ in $L$. If $w'$ is trivial on $L$, these first
lifts form a transcendence basis of $L/k$ and we take a
uniformizer $\pi$ of $w'$. Otherwise take a uniformizer $\pi$
of $w'|_L$. In both cases $L^+$ is finite over $k(\pi,b_1,\ldots,b_n)$
by divisoriality.

Choose an algebraically closed field $\Omega$ containing
$\kappa(w')$ with $\tr_{\kappa(w')}\Omega\ge\tr_{L^+}\C$.
Send $\pi$ to $t$ and $b_i$ to $\bar b_i$ in $H$. This realizes
the restriction of $w'$ up to scaling, since the residues are
independent. It extends to $L^+$ with the prescribed valuation
by conjugacy of extensions of a valuation in a finite normal
extension. Indeed, embed a normal closure in the algebraically
closed field $H$ and precompose with a suitable Galois
automorphism. Send a transcendence basis of $\C/L^+$ to
constants in $\Omega$ algebraically independent over
$\kappa(w')$. These constants are algebraically independent
over the image of $L^+$, which is algebraic over
$k(t,\bar b_1,\ldots,\bar b_n)$. Since $H$ is algebraically
closed, the embedding extends to $\C$.

Put $k_0=k(\bar b_1,\ldots,\bar b_h)$ and let $k'$ be its
algebraic closure in $\Omega$. In the trivial case every element
of $j(L)$ is algebraic over $k_0$, so $j(L)\subseteq k'$.
Otherwise each element is algebraic over $k_0(t)$ and hence
lies in the algebraically closed field $\pui{k'}{t}$. The induced
residue embedding preserves \eqref{eq:residue-rank}. Since
$k'$ is algebraic over the image of $\kappa(w'|_L)$, adjoining
it preserves the transcendence degree $r$ of the residue tuple.
This gives \textup{(ii)}.
\end{proof}

\Needspace{14\baselineskip}
\subsection{Proof of Theorem~\ref{thm:fields}}
We prove the same criterion for descent as in
Corollary~\ref{cor:fields-product}. Even with the extra factors
$U$ and $W$ in \textup{(iii)}, the field $K$ over which the
model $Y$ is defined must contain $F$.

\begin{theorem}\label{thm:strongfields}
Let $F\subseteq\C$ be algebraically closed with
$0<\tr_{\Q}F<\infty$. There is a smooth projective retract
rational complex sixfold $X$ with a model over $F$ such that
for every algebraically closed $K\subseteq\C$ the following
are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item $F\subseteq K$.
\item $X\sbir Y_\C$ for some integral $K$-variety $Y$.
\item $X\times U\times W\sbir Y_\C\times W$ for some integral
$K$-variety $Y$ and integral complex varieties $U,W$.
\end{enumerate}
\end{theorem}
\begin{mainproof}{Theorems~\ref{thm:strongfields} and}{thm:fields}
Put $k=\kbar$. For $\tr_{\Q}F=1$, choose a transcendence
basis $\{\la\}$ of $F/k$ and apply Corollary~\ref{cor:fields-product}
to the smooth projective pencil model of $X_{5,\la}$.
Otherwise take the sixfold $X$ constructed from the pencil
parameter $\la$ and the branch parameters $\va=(a_1,\ldots,a_m)$. Its model over $k(\la,\va)$ gives
\textup{(i)}$\Rightarrow$\textup{(ii)}, and taking $U,W$ to be
points gives \textup{(ii)}$\Rightarrow$\textup{(iii)}.

Assume \textup{(iii)} and suppose $F\nsubseteq K$. Descend $Y$
to a finitely generated field $k\subseteq L\subseteq K$. Since
$F$ is the algebraic closure of $k(\la,\va)$ inside $\C$ and
$K$ is algebraically closed, at least one of $\la,a_1,\ldots,a_m$
is transcendental over $L$. Lemma~\ref{lem:field-place} gives
an embedding $j\colon\C\hookrightarrow H=\pui{\Omega}{t}$.
For a complex variety $V$, write $V_j$ for its base change
along $j$, and write $Y_j$ for the base change of $Y$ along
$j|_K$. Applying $G_g$ to the equivalence in \textup{(iii)}
and cancelling the nonzero polynomial $G_g(W_j)$ gives
\[
                    G_g(X_j)G_g(U_j)=G_g(Y_j).
\]
In case \textup{(i)} of the lemma the right-hand side is one,
contrary to \eqref{eq:curve-factor}.

In case \textup{(ii)} of the lemma, $Y_j$ has a model over
$\pui{k'}{t}$ and at least one branch residue is transcendental
over $k'$. This lets us vary the divisor $G_g(X_j)$ of the
fixed polynomial $G_g(Y_j)$. Indeed, each $\sigma\in\Aut(\Omega/k')$
acts on $H$ coefficientwise, fixing all fractional powers of
$t$ and hence the model of $Y_j$. Conjugating the original stable birational
equivalence and then taking multiplicity polynomials gives
\[
 G_g(X_{\sigma j})G_g(U_{\sigma j})G_g(W_{\sigma j})
             =G_g(Y_j)G_g(W_{\sigma j}).
\]
The auxiliary varieties may change with $\sigma$. For each
$\sigma$ we can cancel the nonzero factor $G_g(W_{\sigma j})$
in the same polynomial ring $\Q(s,(x_C)_C)[z]$.
The embedding $\sigma j$ still satisfies the hypotheses of
\eqref{eq:curve-factor}, with residue tuple $\sigma(\bar{\va})$.
Consequently
\[
              \Phi_{C_{\sigma(\bar{\va})}}\mid G_g(Y_j)
                    \qquad\text{for every }\sigma\in\Aut(\Omega/k').
\]

Since $\tr_{k'}k'(\bar{\va})>0$, some $\bar a_i$ is
transcendental over $k'$. Extend it to a transcendence basis
of $\Omega/k'$. Translating this basis element by integers
and fixing the others gives automorphisms of the rational
function field that extend to $\Omega$. Thus the tuples
$\sigma(\bar{\va})$ form an infinite set. Only finitely many
of them yield any given curve up to isomorphism, by the
branch-set argument above. The independent variables $x_C$
therefore give infinitely many distinct roots of $G_g(Y_j)$.
This contradicts its nonvanishing and finite degree.
\end{mainproof}

\Needspace{7\baselineskip}
For the sixfold $X$ of Theorem~\ref{thm:strongfields} and any
integral complex varieties $U$ and $W$, we thus have
\[
             [X\times U\times W]\ne[W]\qquad\text{in }\SB_\C .
\]
Indeed, equality would give \textup{(iii)} with $K=\kbar$ and
$Y=\operatorname{Spec} K$. By \textup{(i)} we would have
$F\subseteq\kbar$, whereas $F$ has positive transcendence
degree over $\Q$. Taking $W$ to be a point shows in particular
that $X$ has no rational partner.

\Needspace{12\baselineskip}
\section{Cancellation and dimension bounds for products}\label{sec:dimension}

Let $\la,\eta\in\C$ be algebraically independent over $\Q$.
By Corollary~\ref{cor:fields-product}, the smallest algebraically
closed field of definition of $[X_{5,\la}\times X_{5,\eta}]$ is
the algebraic closure of $\Q(\la,\eta)$ in $\C$.
Theorem~\ref{thm:fields} realizes the same field with a single
sixfold. Could that sixfold represent the class of the product?
We shall show that every representative of the product has
dimension at least seven.

As in Definition~\ref{def:systems}, let $\mathcal P$ be the set
of primes $p\ge5$. Each $\alpha\in\mathcal A$ specifies a nonempty
system over one plane with $\alpha_p$ norm equations of degree $p$
for each $p\in\mathcal P$. Only finitely many $\alpha_p$ are nonzero.
We write $\epsilon_p$ for the system consisting of one equation
of degree~$p$.

Fix a transcendence basis $\B$ of $\C$ over $\kbar$ and the
embeddings $j_\la$ of Section~\ref{sec:orders2}. For the example
above we choose $\B$ to contain both $\la$ and $\eta$. For each
$i=(\alpha,\la)\in\I=\mathcal A\times\B$, let $X_i=X_{\alpha,\la}$
be a smooth projective model of the system $\alpha$ at~$\la$.
For a finitely supported family of multiplicities
$\va=(a_i)\in\N^{(\I)}$ put $P_{\va}=\prod_i X_i^{a_i}$.
By \eqref{eq:vdelta} the additive invariant $v$ satisfies
\[
            v(X_{\alpha,\la})=\ee_{\alpha,\la},\qquad v(P_{\va})=\va ,
\]
where $\ee_{\alpha,\la}$ is the basis vector indexed by $(\alpha,\la)$.

Each copy of $X_i$ has its own plane, so $m=\sum_i a_i$ counts
the planes. Let $\ell$ be the number of distinct parameters
among the factors. For example, $X_{p,\la}^2$ has two planes
and one parameter, whereas $X_{2\epsilon_p,\la}$ has one of each.

We first ask when the multiplicities detect divisibility.
For the dimension bound, we count the planes at one parameter
in Section~\ref{sec:surface} and combine the bounds by successive
specializations in Section~\ref{sec:partner}.

\subsection{Divisibility and independence}\label{sec:divisibility}
Among products of the $X_i$, divisibility is determined by the
multiplicities, even after multiplication by a common factor.
For every integral complex variety $W$ we have
\[
 \bigl(\exists U\quad P_{\va}\times W\times U\sbir P_{\vb}\times W\bigr)
 \quad\Longleftrightarrow\quad \va\le\vb\ \text{coordinatewise}.
\]
Indeed, applying $v$ and cancelling $v(W)$ gives
$\va+v(U)=\vb$. Conversely, take $U=P_{\vb-\va}$.

Recall that $\Phi_\alpha=R_\la(X_{\alpha,\la})$ is the
specialization polynomial of the system $\alpha$ at $\la$.
For an integral complex variety $Z$, Definition~\ref{def:orders}
says that $v_{\alpha,\la}(Z)>0$ precisely when $\Phi_\alpha$
divides $R_\la(F_b)$ for every closed fibre $F_b$ over some
nonempty open of the MRC base of $Z$. Does $[X_{\alpha,\la}]$
then divide $[Z]$ in $\SB_\C$? A change of transcendence basis
gives a negative answer.

\Needspace{8\baselineskip}
\begin{proposition}\label{prop:incomparable}
Fix $\la\in\B$ and $\alpha\in\mathcal A$. The fibre of $v$ over
$\ee_{\alpha,\la}$ contains continuum many classes, including
$[X_{\alpha,\la}]$, which freely generate a retract of $\SB_\C$.
No two of these classes divide one another, even after both
are multiplied by the same class.
\end{proposition}
\begin{proof}
Write $v_\B$ for $v$ to indicate the choice of basis. For each
$\eta\in\B\setminus\{\la\}$ put $\tau_\eta=\la(1+\eta)$. We claim
that
\[
 v_\B(X_{\alpha,\tau_\eta})=v_\B(X_{\alpha,\la})=\ee_{\alpha,\la}.
\]
Both varieties are rationally connected, so we can compute the
multiplicities on the varieties themselves.

At $\la\mapsto t$ the new parameter becomes $(1+\eta)t$.
Replacing $t$ by $ct$ for $c\in k_\la^*$ induces an automorphism
of $k_\la[[t]]$ which fixes the residue field. The closed strata
of the model in Lemma~\ref{lem:pencilmodel} are unchanged, so
\eqref{eq:twos} gives the same polynomial $\Phi_\alpha$ for both
varieties. At $\eta\mapsto t$ the parameter becomes $\la(1+t)$.
Here we have good reduction. Indeed, the pencil has a smooth
projective model over a nonempty open of the parameter line over
$\kbar$, and $\la$ is transcendental. The special fibre is a
model of $X_{\alpha,\la}$ over $k_\eta$, so its polynomial is
one. At every other basis element the family is constant.
This proves the claim.

Now replace all the $\eta\ne\la$ at once. Since
$\eta=\tau_\eta/\la-1$, the set
\[
        \B'=\{\la\}\cup\{\tau_\eta:\eta\in\B\setminus\{\la\}\}
\]
is again a transcendence basis. For $v_{\B'}$ the very same
classes have distinct basis vectors as their images.
Projecting onto these coordinates gives the required retraction
by Theorem~\ref{thm:B}\textup{(ii)}. The vectors are pairwise incomparable,
and adding $v_{\B'}(W)$ to all of them preserves this property.
\end{proof}

Thus a positive multiplicity need not imply divisibility by
the corresponding class. We can also vary the multiplicities
and the Picard weight independently while keeping the variety
isomorphic to the Fermat cubic $D$ in the Kahn--Sujatha
category $\RE_\C$ of Section~\ref{sec:requiv}.

\Needspace{10\baselineskip}
\begin{corollary}\label{cor:joint}
Given $\gamma\in\N^{(\mathcal P)}$ and $\va\in\N^{(\I)}$,
some smooth projective complex variety $Z$ satisfies
\[
 Z\simeq D\ \text{in }\RE_\C,\qquad
           \beta(Z)=\gamma,\qquad v(Z)=\va .
\]
\end{corollary}
\begin{proof}
Put $I_0=D$ and take $I_\gamma$ as in Section~\ref{sec:system} for
$\gamma\ne0$. By \eqref{eq:multiple}, $\beta(I_\gamma)=\gamma$.
Since $I_\gamma$ descends to $\kbar\subseteq k_\la$,
Proposition~\ref{prop:add} gives $G_\la(I_\gamma)=1$ for every
$\la\in\B$, hence $v(I_\gamma)=0$.

The product $P_{\va}$ has Picard weight zero by rational
connectedness, and $v(P_{\va})=\va$ by Theorem~\ref{thm:B}\textup{(ii)}.
By additivity,
\[
          (\beta,v)(I_\gamma\times P_{\va})=(\gamma,\va).
\]
The generic fibre of $I_\gamma\to D$ is a compactification of a
product of retract rational tori. As in Proposition~\ref{prop:RE},
the identity section gives an inverse in $\RE_\C$. Since $P_{\va}$ is
retract rational, we obtain $I_\gamma\times P_{\va}\simeq D$ in $\RE_\C$.
\end{proof}

\Needspace{10\baselineskip}
\subsection{The lower bound at one parameter}\label{sec:surface}
A positive multiplicity does force a lower bound on dimension.
Consider first one equation of degree $p$ at $\la\in\B$. In
\[
               R_\la(X_{p,\la})=\Phi_{\epsilon_p}=2+z-s_p-zs_p
\]
the term $-zs_p$ comes from the double locus $I_p$. On another
model we may no longer recognize this locus, but the sign and
the two exponents still impose three conditions on a stratum.

After base change along $j_\la$, take any smooth projective
representative $V$ of the resulting stable birational class
and choose a semistable model. For a closed stratum $E$ write
$\operatorname{codim}E$ for its codimension in the special
fibre. Recall that $r(E)$ and $\dim F_E$ are the dimensions
of its MRC base and generic fibre. Thus
\[
                \dim V=r(E)+\operatorname{codim} E+\dim F_E .
\]
Every coefficient of $\hpol_E$ is nonnegative. Since the
coefficient of $zs_p$ is negative, some stratum $E$ of odd
codimension contributes to this monomial. The exponent of $z$
gives $r(E)\ge1$ by Lemma~\ref{lem:hodge}. The factor $s_p$
gives $\beta_p(E)=1$. We shall prove that a nonzero Picard
weight forces $\dim F_E\ge3$. For this one stratum we then have
\[
             \dim V\ \ge\ 1+1+3=5.
\]
For $n$ factors at the same parameter, the degree in $z$ will
give at least $n$ dimensions in the MRC base. The issue is to
obtain the bounds on the base, the codimension and the fibre
on a single stratum, even after collecting equal classes in
the volume.

\subsubsection*{Vertical divisors.}
The surface case leads to conic bundles. The same calculation
will apply to Mori fibre spaces in Section~\ref{sec:uniform}. In
both cases we compare the Picard group of the total space with
those of the base and generic fibre.

Let $f\colon X\to S$ be a dominant morphism of smooth projective
geometrically integral varieties over a field $F$ of characteristic
zero. Assume that the generic fibre is geometrically integral and
that $X$, $S$ and the generic fibre are geometrically rationally
connected. Let $A$ be the image of $L_X$ in the Picard lattice
of the geometric generic fibre.
The action on $A$ factors through $\Gal(\bar F/F)$, since
$\Gal(\overline{F(S)}/F(S))\to\Gal(\bar F/F)$ is surjective
by geometric integrality and its kernel fixes every restricted
class.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:vertical}
There is an exact sequence of Galois lattices
\begin{equation}\label{eq:vertical}
 0\to R\to L_S\oplus P\to L_X\to A\to0
\end{equation}
in which $R$ and $P$ are permutation lattices.
Put $B=\ker(L_X\to A)$. If the generic
fibre has a zero-cycle of degree prime to $p$ over $F(S)$, then
\[
                   B\oplus R\simeq L_S\oplus P\qquad\text{over }\Zp .
\]
\end{lemma}
\begin{proof}
Choose an open $S^\circ$ over which $f$ is smooth with
geometrically integral fibres. Over $\bar F$ let $R,P$ be free
on the boundary primes of $S^\circ$ in $S$ and of $f^{-1}(S^\circ)$
in $X$, respectively. Each boundary prime of $S$ occurs twice,
as a class on $S$ and by pullback as a divisor on $X$. The
first two maps in \eqref{eq:vertical} are therefore
\[
        \Delta\longmapsto([\Delta],-f^*\Delta),\qquad
        ([D_S],V_{\rm vert})\longmapsto[f^*D_S+V_{\rm vert}].
\]
Pullback is injective on divisors, so the first map is injective.
To determine the image of the second, take a class in $B$.
By Hilbert 90 it is already trivial on the generic fibre over
$\bar F(S)$ and hence has a vertical representative. Over
$S^\circ$ every vertical prime is the full pullback of its
image, and the remaining vertical primes belong to $P$.

There are no further relations. Indeed, if
$f^*D_S+V_{\rm vert}=\operatorname{div}(h)$, then $h$ is a
unit on the proper geometrically integral generic fibre, so
$h\in\bar F(S)^*$. Thus $D_S-\operatorname{div}_S(h)$ is a
boundary divisor whose pullback is $-V_{\rm vert}$.

For the splitting, close up the zero-cycle to obtain a sum
$\Gamma$ of multisections of total degree $u$ prime to $p$.
The intersections of $\Gamma$ with vertical divisors are proper.
The degree formula on the normalized multisections gives
$f_*(\Gamma\cdot f^*\Delta)=u\Delta$ as cycles. Hence the map
\[
    ([D_S],V_{\rm vert})\longmapsto -u^{-1}f_*(\Gamma\cdot V_{\rm vert})
\]
takes values in $R\otimes\Zp$ and is a left inverse to the
first map of \eqref{eq:vertical}.
\end{proof}

\subsubsection*{The surface bound.}
The intersection pairing makes the Picard lattice of a
geometrically rational surface self-dual. Recall from
Section~\ref{sec:tests} that $H_p=N\rtimes\F_p^\times$, where
$N$ is cyclic of order $p$. For an $H_p$-lattice $L$ we have
$d_0(L)=\delta\tq(L)$, where $\tq(L)=L^N/\norm L$ and
$\norm=\sum_{\gamma\in N}\gamma$. The operator $\delta$ subtracts
the multiplicity of the natural character of $\F_p^\times$
from that of its inverse. Evaluation modulo $p$
induces a perfect pairing
\[
             \tq(L)\times \tq(L^\vee)\longrightarrow\F_p.
\]
Indeed, norms pair with invariant elements in $p\Z$. Conversely,
suppose $x\in L^N$ pairs into $p\Z$ with $(L^\vee)^N$. The
functional $\ell\mapsto\ell(x)/p$ on this primitive sublattice
extends to an element $y$ of $L$. Then $\norm y=x$, since the
two vectors agree on every invariant functional and these separate
invariant vectors over $\Q$. Applying the same argument to
$L^\vee$ proves nondegeneracy on both sides.

Equivariance pairs inverse eigenspaces perfectly. It follows
that $d_0(L^\vee)=-d_0(L)$, so self-duality over $\Zp$ forces
$d_0(L)=0$. Negative test values do occur. For example,
$d_0(M_p^\vee)=-1$ on $H_p$ by Proposition~\ref{prop:primes},
so $b(M_p^\vee)<0$.

The lattice used by a test is $L^{K_\theta}$. Even when $L$
is self-dual, this sublattice need not be self-dual at $p$.
For a del Pezzo surface, the rank bound rules out the only
case in which this could give a nonzero $d_0$.

\begin{proposition}\label{prop:surface}
Let $U/F$ be smooth, projective and geometrically rationally
connected of dimension at most two. Let $G$ be a finite Galois
quotient through which the action on $L_U$ factors. For every
prime $p\ge5$ and every test $\theta\colon J\twoheadrightarrow H_p$
with $J\le G$ and kernel $K_\theta$, we have
$d_0(L_U^{K_\theta})=0$. In particular $B_p(G,L_U)=0$.
\end{proposition}
\begin{proof}
In dimensions zero and one the Picard lattice is permutation.
In dimension two the surface is geometrically rational. We may pass to a smooth del Pezzo surface
or a conic fibration over a geometrically rational curve
\cite{Isk}, \cite[Proposition~3.3]{Pie}. Indeed, lift the given
test to a common finite Galois quotient as in Lemma~\ref{lem:max}.
By Lemma~\ref{lem:pic} the two lattices then agree up to
permutation summands, which contribute zero to $d_0$ even
after taking kernel invariants.

In the conic bundle case the restriction of $-K_U$ to the
generic conic has degree two. This gives the zero-cycle in
Lemma~\ref{lem:vertical}, and $-K_U/2$ splits the restriction
map over $\Zp$. The base and the
geometric generic fibre have Picard group $\Z$ with trivial
action, so $L_U$ is stably permutation at $p$.

For a del Pezzo surface put $L=L_U$ and $M=L^{K_\theta}$.
The intersection pairing on $L$ is unimodular. If the image
of $K_\theta$ on $L$ has order prime to $p$, averaging gives
an orthogonal projection onto $M_{(p)}$, so this lattice too is
self-dual and $d_0(M)=0$.

Suppose, then, that $d_0(M)\ne0$. In the filtration
$M^N\subset M\subset L$ both successive quotients have rank
at least $p-1$.
Indeed, an element of order $p$ in the image of $K_\theta$
fixes $M$ and acts nontrivially on $(L/M)_\Q$. Likewise $N$
acts nontrivially on $M_\Q$, since otherwise $d_0(M)=0$.
Each action requires a cyclotomic summand of dimension $p-1$.

Moreover $M^N$ contains the canonical class. If it had rank
one the complement would fix it pointwise and act trivially
on $\tq(M)$, again forcing $d_0(M)=0$. Thus
\[
  9\ge 10-K_U^2=\rk L
    =\rk(L/M)+\rk(M/M^N)+\rk M^N\ge 2(p-1)+2 ,
\]
which is impossible for $p\ge5$. The assertion about $B_p$
follows from $b\le d_0$.
\end{proof}

\subsubsection*{The sign of a coefficient.}
For two copies of $X_{p,\la}$ the coefficient of $z^2$ is
$(1-s_p)^2=1-2s_p+s_p^2$. The term of highest weight has
positive sign. It is the middle term that has both positive
weight and negative sign. To find such a term for $n$ planes
at one parameter, even in the presence of an arbitrary
additional factor, we use the order of vanishing at
$\svars=\mathbf1$.

Set all $s_p=y$. If $0\ne C(y)=\sum_j a_jy^j\in\Z[y]$ is divisible by $(1-y)^n$
for a positive integer $n$, then
\begin{equation}\label{eq:sign}
                  a_j<0\quad\text{for some index }j\ge n-1 .
\end{equation}
Since $\deg C\ge n$, both signs must occur in the vanishing sum
\[
       0=\frac{C^{(n-1)}(1)}{(n-1)!}
         =\sum_{j\ge n-1}\binom{j}{n-1}a_j .
\]

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:expense}
Let $V$ be smooth, projective and integral over $K=\pui{k}{t}$,
with $\chi(V,\mathcal O_V)=1$. Let $n$ be a positive integer
and suppose that $\prod_{i=1}^n\Phi_{\alpha_i}$ divides $R([V])$
in $\Z[z,\svars]$. In any semistable model as in \eqref{eq:snc} there is a closed
stratum $E$ whose class has nonzero coefficient in $\vol([V])$
and for which
\[
      r(E)\ge n,\qquad r(E)+\operatorname{codim}E\ge n+1,
      \qquad \beta(E)\ne0 .
\]
In particular $\dim V\ge n+4$.
\end{lemma}
\begin{proof}
Write $\vol([V])=\sum_\xi c_\xi[\xi]$ in $\Z[\SB_k]$,
choosing one smooth projective representative $\xi$ for each
class in the support. Write
$R([V])=Q\prod_i\Phi_{\alpha_i}$ with $Q\in\Z[z,\svars]$. Since each factor evaluates to one
at $(-1,\mathbf1)$, Lemma~\ref{lem:dual} gives $Q(-1,\mathbf1)=1$.
Thus $\deg_z R([V])=j=n+\deg_z Q$. Comparing leading coefficients
gives
\[
  \sum_\xi c_\xi h^j(\xi,\mathcal O_\xi)\svars^{\beta(\xi)}
         =\operatorname{lc}_z(Q)\prod_i(1-\svars^{\alpha_i}).
\]
By Lemma~\ref{lem:hodge} every contributing class has
$r(\xi)\ge j$. The right-hand side is nonzero and vanishes at
$\svars=\mathbf1$, so it has a nonconstant monomial with
nonzero coefficient. Choose a class $[\xi]$ contributing to
this monomial. Then $c_\xi\ne0$ and $\beta(\xi)\ne0$.
If $j>n$, any stratum $E$ representing this class has
$r(E)\ge n+1$ and satisfies all three conditions.

If $j=n$, we need one more dimension. We get it by choosing
a stratum of odd codimension. Now $Q$ is independent of $z$
and $Q(\mathbf1)=1$. Set all $s_p=y$. Writing
$|\alpha|=\sum_p\alpha_p$, we obtain
\[
              C(y)=Q(y,y,\ldots)\prod_i(1-y^{|\alpha_i|}).
\]
This polynomial has a zero of order exactly $n$ at one.
For $n\ge2$ the sign rule \eqref{eq:sign} gives a negative
coefficient in positive degree. For $n=1$ the same conclusion
follows from \mbox{$C'(1)=-|\alpha_1|<0$}. Since all $h^j$ are
nonnegative, some contributing class has $c_\xi<0$ and
$\beta(\xi)\ne0$. By \eqref{eq:snc} we may choose a stratum $E$
of odd codimension representing this class.

In both cases Proposition~\ref{prop:surface} gives $\dim F_E\ge3$.
We conclude that
\[
            \dim V=r(E)+\operatorname{codim}E+\dim F_E\ge n+4 .
            \qedhere
\]
\end{proof}

For a nonnegative integer $d$ let $\cL_d$ be the submonoid
of $\SB_\C$ generated by classes of varieties of dimension at
most $d$. The bound applies to each factor separately. There
is no restriction on the number of factors.

\Needspace{7\baselineskip}
\begin{corollary}\label{cor:low}
For every integral complex variety $Z$ and every $\la\in\B$,
\[
     \sum_{\alpha\in\mathcal A}v_{\alpha,\la}(Z)
               \le\max\{0,\dim F_Z-4\}.
\]
In particular $v$ vanishes on $\cL_4$ over $\C$.
\end{corollary}
\begin{proof}
Choose a closed MRC fibre on the open where $G_\la(Z)$ has
stabilized. Its Euler characteristic is one and its
specialization polynomial is divisible by
$\prod_\alpha\Phi_\alpha^{v_{\alpha,\la}(Z)}$ in $\Z[z,\svars]$
by the application of Gauss's lemma in Section~\ref{sec:system}. If the sum is $n>0$,
Lemma~\ref{lem:expense} gives $\dim F_Z\ge n+4$. The last
assertion follows by additivity.
\end{proof}

\Needspace{8\baselineskip}
\begin{mainproof}{Corollary}{cor:small}
For each $i\in\I$ we have $v_i(X_i\times W)=1+v_i(W)>0$.
By Corollary~\ref{cor:low} this excludes $[X_i\times W]\in\cL_4$.
More generally, if $[A],[B]\in\cL_4$, then
\begin{equation}\label{eq:diff}
 P_{\va}\times A\times W\sbir P_{\vb}\times B\times W
 \quad\Longrightarrow\quad \va=\vb ,
\end{equation}
since applying $v$ gives $\va+v(W)=\vb+v(W)$.
\end{mainproof}

\subsection{Successive specializations}\label{sec:partner}
The bounds at different parameters cannot simply be added.
For distinct $\la,\eta\in\B$, compare
\[
            Z=X_{5,\la\eta}\qquad\text{and}\qquad
            P=X_{5,\la}\times X_{5,\eta}.
\]
These varieties have the same multiplicities. Indeed,
specializing either parameter to $t$ replaces $\la\eta$
by a nonzero constant times $t$. Yet $\dim Z=6$, and we
shall see that $\mu_\C(P)\ge7$.

What distinguishes the product is already visible in the
stable birational volume. When $\la$ specializes, the factor
$X_{5,\eta}$ is constant and divides every class occurring
with nonzero coefficient. Passing to the polynomial loses
this information, since $R_\la(X_{5,\eta})=1$.

Let $L$ be algebraically closed of characteristic zero, with
transcendence basis $\B$ over $\kbar$. For $\la\in\B$ set
$k=k_\la$ as in Section~\ref{sec:orders2}. Write
\[
 \Psi_\la\colon\Z[\SB_L]\xrightarrow{\ j_\la^*\ }
        \Z[\SB_{\pui{k}{t}}]\xrightarrow{\ \vol\ }\Z[\SB_k].
\]
Thus $R_\la$ is obtained from $\Psi_\la$ by applying the
weighting map $\mathcal W$ of \eqref{eq:R}.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:survival}
Write $\Psi_\la([Z])=\sum_E c_E[E]$ in $\Z[\SB_k]$, collecting
equal classes.
For each $c_E\ne0$ we have
\begin{equation}\label{eq:negative}
           \mu_k(E)\le\mu_L(Z)-\mathbf1_{\{c_E<0\}} .
\end{equation}
If $Z\sbir C_L\times Z'$ with $C$ defined over $k$, then
$[C]$ divides every such $[E]$ in $\SB_k$.
\end{lemma}
\begin{proof}
Apply \eqref{eq:snc} to a smooth projective representative of
$[Z]\in\SB_L$ of minimum dimension, after extending scalars. A stratum
has at most this dimension, and a negative coefficient requires
a stratum of positive codimension. The same estimate holds for
$\vol$ alone. Finally $\Psi_\la([Z])=[C]\Psi_\la([Z'])$ in
$\Z[\SB_k]$, and collecting terms can only remove classes
from the support.
\end{proof}

\Needspace{7\baselineskip}
Return to $L=\C$ and $P=X_{5,\la}\times X_{5,\eta}$.
Since $\eta$ belongs to $k=k_\la$, we have
\[
      \Psi_\la([P])=[X_{5,\eta}]\bigl([Y_5](1+[D])-[I_5]\bigr)
                       \qquad\text{in }\Z[\SB_k].
\]
The negative term cannot cancel. Its Picard weight at $5$ is
one, whereas both positive terms have weight zero. Hence
\eqref{eq:negative} gives
\[
             \mu_L(P)\ge 1+\mu_k(X_{5,\eta}\times I_5).
\]
The MRC base of $X_{5,\eta}\times I_5$ is $D$. Over a general
closed point of $D$ the torus splits, so the fibre is stably
birational to $X_{5,\eta}$. The same holds on any representative
of minimum dimension, by Lemmas~\ref{lem:mrc} and~\ref{lem:spread}.
The base contributes one dimension. After extension from $k$
to $\C$, the fibre has multiplicity one at $(\epsilon_5,\eta)$,
so it contributes at least five by Corollary~\ref{cor:low}.
Thus $\mu_L(P)\ge1+1+5=7$.

In general, if $\la$ occurs on $n$ planes,
Lemma~\ref{lem:expense} supplies $n+1$ dimensions in place of
the first two. Lemma~\ref{lem:survival} preserves all the
remaining factors, so we can repeat the argument.

\Needspace{8\baselineskip}
\begin{proposition}\label{prop:partner}
Let $L$ be an algebraically closed field of characteristic zero
with transcendence basis $\B$ over $\kbar$. Let $P=P_{\va}$
be a nonempty product over $L$ with $m$ planes and $\ell$
distinct parameters in $\B$. For every integral $L$-variety $W$,
\begin{equation}\label{eq:dimintro}
                \mu_L(P\times W)\ge r(W)+m+\ell+3 .
\end{equation}
\end{proposition}
\begin{proof}
We argue by induction on $\ell$, allowing $L$ to vary.
The volume of $W$ may vanish, as in Example~\ref{ex:triangle}.
We therefore pass to a general closed MRC fibre before the
first specialization. This also accounts for the summand $r(W)$.

Take $W$ smooth and projective up to birational equivalence,
and let $Y$ be a smooth projective representative of
$[P\times W]\in\SB_L$ of minimum dimension. Since $P$ is rationally
connected, the stable birational equivalence identifies the
MRC bases of $Y$ and $W$ over a common open. On corresponding
general closed fibres $V$ and $U$, Lemmas~\ref{lem:mrc}
and~\ref{lem:spread}(i) give
\begin{equation}\label{eq:partnerfibre}
         V\sbir P\times U,\qquad
         \dim V=\mu_L(P\times W)-r(W).
\end{equation}
We may take both fibres smooth, projective and rationally connected.

Choose a parameter $\la$ occurring on $n$ planes with systems
$\alpha_1,\ldots,\alpha_n$ and write $P'$ for the product of
the remaining factors. All parameters of $P'$ lie in $k=k_\la$.
Writing $P'$ also for the product over $k$, we have
\[
 \Psi_\la([V])=[P']\,\Psi_\la([U])
            \prod_{i=1}^n\Psi_\la([X_{\alpha_i,\la}])
                            \qquad\text{in }\Z[\SB_k].
\]
Thus $\prod_i\Phi_{\alpha_i}$ divides $R_\la(V)$ by
\eqref{eq:twos}, and $R_\la(V)(-1,\mathbf1)=1$ by
Lemma~\ref{lem:dual}. If $\ell=1$, Lemma~\ref{lem:expense}
gives $\dim V\ge n+4=m+\ell+3$.

Suppose $\ell>1$. The same lemma gives a closed stratum $E$
whose class occurs with nonzero coefficient and for which
$r(E)+\operatorname{codim}E\ge n+1$. By Lemma~\ref{lem:survival}
we can write $E\sbir P'\times W'$ over $k$. The product
$P'$ is rationally connected, so $r(E)=r(W')$. Separating
$r(E)$ from $\dim E$ gives
\[
\begin{aligned}
 \mu_L(P\times W)-r(W)
   &=\operatorname{codim}E+r(E)+\bigl(\dim E-r(E)\bigr)\\
   &\ge n+1+\mu_k(P'\times W')-r(W').
\end{aligned}
\]
The remaining parameters belong to the basis
$\B\setminus\{\la\}$ of $k$. Induction bounds the last
difference from below by $(m-n)+(\ell-1)+3$, as required.
\end{proof}

\Needspace{4\baselineskip}
\begin{mainproof}{Corollary}{thm:C}
Extend the set of distinct parameters of $P$ to a transcendence
basis of $\C$ over $\kbar$. Each factor $X_{p,\la}$ contributes
one plane. The assertion follows from \eqref{eq:dimintro} and
$r(W)\ge0$. For $X_{5,\la}$ alone, $m=\ell=1$, so the minimum
stable dimension is at least five and the given model has
dimension six.
\end{mainproof}

\Needspace{9\baselineskip}
\begin{example}\label{ex:support}
Why do we count multiplicities at a \emph{fixed} parameter in
Corollary~\ref{cor:low}? Take a finite nonempty set $S\subset\B$
and put
\[
 u=\prod_{\la\in S}\la,\qquad Z=X_{5,u},\qquad
 P=\prod_{\la\in S}X_{5,\la}.
\]
At each $\la\in S$ the parameter $u$ specializes to a nonzero
constant times $t$. Elsewhere the sixfold is constant. The calculation in
Proposition~\ref{prop:incomparable} and the bound in
Corollary~\ref{thm:C} give
\[
 v(Z)=\sum_{\la\in S}\ee_{\epsilon_5,\la}=v(P),\qquad
 \mu_\C(Z)\le6,\qquad \mu_\C(P)\ge 2|S|+3 .
\]
Thus a single sixfold can have arbitrarily many nonzero
multiplicities. Even for two parameters, the same vector of
multiplicities occurs for classes of different minimum stable
dimensions.

By Corollary~\ref{cor:fields-product} the least algebraically closed
fields of definition of $[Z]$ and $[P]$ are respectively
$\overline{\Q(u)}$ and $\overline{\Q(S)}$ inside $\C$.
Their transcendence degrees are $1$ and $|S|$.

In fact, if $|S|\ge2$, then $[P\times W]$ cannot divide
$[Z\times W]$ in $\SB_\C$ for any integral complex variety $W$.
Indeed, $Z$ has a model over $\overline{\Q(u)}$.
By Corollary~\ref{cor:fields-product} such divisibility would
put all of $S$ in this field of transcendence degree one,
contrary to the algebraic independence of $S$.
\end{example}

\Needspace{14\baselineskip}
\section{Growth of the minimum stable dimension}\label{sec:asymptotic}

For $\la\in\C$ transcendental over $\Q$, the bound
$\mu_\C(X_{p,\la}^m)\ge m+4$ of Proposition~\ref{prop:partner}
is independent of $p$. For a stratum $E$ with $\beta(E)\ne0$
we used only the bound $\dim F_E\ge3$ for its generic MRC fibre.

To prove Corollary~\ref{thm:D} we retain the full Picard weight.
We first show that a bound on $\dim F_E$ leaves only finitely
many possibilities for $\beta(E)$. This will imply that
$\mu_\C(X_{p,\la})$ tends to infinity with $p$. For products we
must also control how much of the weight survives cancellation
in the volume.

\Needspace{10\baselineskip}
\subsection{Picard weights in fixed dimension}\label{sec:uniform}
We argue by induction on dimension. For a geometrically
rationally connected variety we pass to a Mori fibre space
and apply induction to its base. Boundedness of terminal Fano
varieties controls the Picard rank of a model of the generic
fibre. Even for a fixed generic fibre there can be arbitrarily
many vertical divisors. The correction term in
Definition~\ref{def:integers} cancels their contribution.

Fix a prime $p\ge5$. Let $N\subset S_p$ be generated by a
$p$-cycle and let $H_p=N\rtimes\F_p^\times$ be its normalizer.
For an $H_p$-lattice $L$ recall that
\[
    e(L)=d_0(L)-\delta\td(L),\qquad d_0(L)=\delta\tq(L).
\]
Both Tate groups are taken with respect to $N$. The operator
$\delta$ subtracts the multiplicity of the natural character
of $\F_p^\times$ from that of its inverse.

As in Lemma~\ref{lem:vertical}, let $f:X\to S$ be a dominant
morphism between smooth projective varieties over a field of
characteristic zero. Assume that $X$, $S$ and the generic fibre
are geometrically integral and geometrically rationally
connected. The geometric Picard lattices $L_S,L_X$
fit into the exact sequence \eqref{eq:vertical}
\[
             0\to R\to L_S\oplus P\to L_X\to A\to0 ,
\]
where $R$ and $P$ are permutation lattices and $A$ is the image
of restriction to the geometric generic fibre.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:estimate}
Choose a finite Galois quotient $G$ through which the actions
in this sequence factor. For any test $\theta\colon J\twoheadrightarrow H_p$
with $J\le G$ as in Definition~\ref{def:tests}, let
$K_\theta=\ker\theta$. Then
\[
                   |e(L_X^{K_\theta})-e(L_S^{K_\theta})|\le\rk A .
\]
\end{lemma}
\begin{proof}
Put $B=\ker(L_X\to A)$ and write bars for $K_\theta$-invariants.
Since $R$ is permutation,
$H^1(K_\theta,R)=0$. Breaking \eqref{eq:vertical} at $B$ and
taking invariants gives two exact sequences
\[
 0\to\bar R\to\bar L_S\oplus\bar P\to\bar B\to0,\qquad
 0\to\bar B\to\bar L_X\to A'\to0
\]
with $A'\subseteq\bar A$. In the first sequence we need the
permutation terms to cancel exactly, whatever their ranks.
In the second we can allow an error of $\rk A'$.

Both facts follow from the same calculation. For an exact
sequence $0\to L'\to L\to L''\to0$ of $H_p$-lattices write
$H^-(M)=\td(M)$ and $H^0(M)=\tq(M)$ for the two Tate groups.
Put
\[
 U=\ker\bigl(H^-(L')\to H^-(L)\bigr),\qquad
 V=\im\bigl(H^0(L)\to H^0(L'')\bigr).
\]
The part of the Tate sequence we need is
\[
 0\to U\to H^-(L')\to H^-(L)\to H^-(L'')\to
 H^0(L')\to H^0(L)\to V\to0 .
\]
It is equivariant for the actions of Section~\ref{sec:tests}, since
the connecting map $H^-(L'')\to H^0(L')$ takes the norm of a
lift. Taking the alternating sum of the $\delta$-values gives
\[
           e(L)-e(L')=\delta U-\delta H^-(L'')+\delta V .
\]
The next connecting map and cyclic periodicity identify
$H^0(L'')/V$ with $U$ as vector spaces. Here we need only
dimensions, so the character twist of Section~\ref{sec:tests} has
no effect. It follows that
\[
\begin{aligned}
 |e(L)-e(L')| &\le \dim U+\dim H^-(L'')+\dim V\\
               &=\dim H^0(L'')+\dim H^-(L'')\le\rk L'' .
\end{aligned}
\]
Indeed, $H^0(L'')$ and $H^-(L'')$ are quotients killed by $p$
of $(L'')^N$ and $\ker(\norm|_{L''})$, whose ranks sum to
$\rk L''$. If $H^-(L')=0$, then $U=0$ and $V=H^0(L'')$.
The formula for $e(L)-e(L')$ now gives exact additivity.

Returning to the first sequence, we have $H^-(\bar R)=0$ and
$e(\bar R)=e(\bar P)=0$. Hence $e(\bar B)=e(\bar L_S)$.
The second sequence changes this value by at most
$\rk A'\le\rk A$.
\end{proof}

\subsubsection*{Smooth models of Fano varieties.}
We need two bounds on a single smooth model of the generic
fibre. Its Picard rank controls the error in
Lemma~\ref{lem:estimate}, while a zero-cycle of bounded degree
gives the splitting of Lemma~\ref{lem:vertical} for all large
primes. We deduce both bounds from Birkar's boundedness
theorem \cite[Theorem~1.1]{Bir} by constructing the smooth
model over the ground field.

\begin{lemma}\label{lem:boundedmodels}
In dimensions at most $d$, every geometrically integral terminal Fano variety
over a characteristic-zero field $F$ has a smooth projective birational model
over $F$ of geometric Picard rank at most $c(d)$ and with a zero-cycle of
positive degree at most $m(d)$, for constants depending only on $d$.
\end{lemma}
\begin{proof}
Terminal Fano varieties are $1$-log canonical. We apply
Birkar's theorem over $\C$ as in the proof of
\cite[Proposition~3.4]{Pie}. In dimensions at
most $d$ a single anticanonical multiple gives embeddings
with bounded ambient dimension and finitely many Hilbert
polynomials. By descent to a finitely generated subfield and
comparison with $\C$, the same multiple works over $F$.
Indeed, invertibility and very ampleness descend under field
extension.

To obtain bounds on smooth models over the original field,
consider the geometrically integral loci of the resulting
Hilbert schemes over $\Q$. Resolve the generic member of each
component and spread the resolution together with the dense
open on which it is an isomorphism. After shrinking, the new
fibres are smooth, projective and geometrically integral and
the opens remain fibrewise dense. Noetherian induction gives
finitely many such families covering the loci in question.

Smooth proper base change bounds their second geometric Betti
numbers, hence the Picard ranks. The models of the terminal
Fano varieties are geometrically rationally connected
\cite[Theorem~1]{Zhang}, so their Picard groups are lattices.
Their degrees in relative projective embeddings are also
bounded. A general complementary linear section over the infinite
field $F$ gives the desired zero-cycle. We may take both bounds
nondecreasing.
\end{proof}

\subsubsection*{Induction on the dimension.}
For a fixed prime we use the estimate for $e$. For large
primes we can do more. The zero-cycle splits the sequence for
the vertical divisors, and the cyclic group of order $p$ acts
trivially on the restriction image once its rank is less than
$p-1$.

\Needspace{8\baselineskip}
\begin{proposition}\label{prop:uniform}
There are nondecreasing constants $C(d),p_0(d)$ independent of the
characteristic-zero field $F$ with the following properties.
Let $X/F$ be smooth, projective and geometrically rationally
connected of dimension at most $d$. Let $G$ be a finite Galois
quotient through which the action on $L_X$ factors. For every
test $\theta\colon J\twoheadrightarrow H_p$ with $J\le G$ we have
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $|e(L_X^{K_\theta})|\le C(d)$ for all primes $p\ge5$,
\item $\td(L_X^{K_\theta})=0$ and $d_0(L_X^{K_\theta})=0$ if $p>p_0(d)$.
\end{enumerate}
In particular $0\le B_p(G,L_X)\le C(d)$, and $B_p(G,L_X)=0$ for $p>p_0(d)$.
\end{proposition}
\begin{proof}
Let $c(d),m(d)$ be the bounds of Lemma~\ref{lem:boundedmodels}.
We take $C(d)=d\,c(d)$ and $p_0(d)=\max\{m(d),c(d)+1\}$ and argue
by induction on $d$, starting with a point. By Lemma~\ref{lem:pic}
we may change smooth models and lift the test to a common finite
quotient. The additional permutation summands contribute nothing
to $\td$, $d_0$ or $e$, even after taking kernel invariants.

Choose a birational Mori fibre space $X'\to Y$ over $F$
\cite[Proposition~3.3]{Pie}, \cite[Corollary~1.3.3]{BCHM}.
The base is geometrically rationally connected of smaller
dimension, and the generic fibre is terminal Fano. The fibre
is geometrically connected by Stein factorization and
geometrically normal in characteristic zero, hence geometrically
integral. Apply Lemma~\ref{lem:boundedmodels} to this fibre. Spread the resulting model over a smooth projective
model $S$ of $Y$, then complete and resolve without changing
the generic fibre. We now use $X$ for this smooth model. The
restriction image $A$ has rank at most $c(d)$. If the Mori base
is a point, $S$ is a point and $A=L_X$. With bars denoting
$K_\theta$-invariants, we have
by Lemma~\ref{lem:estimate} and induction
\[
 |e(\bar L_X)|\le C(d-1)+c(d)\le C(d).
\]

Suppose $p>p_0(d)$. Put $B=\ker(L_X\to A)$ as in
Lemma~\ref{lem:vertical}. The zero-cycle on the chosen model
of the generic fibre has degree prime to $p$, so that lemma
identifies $B$ with $L_S$ up to permutation summands over $\Zp$.
Hence $\td$ and $e$ vanish on $\bar B$ by induction. They also
vanish on $A'=\bar L_X/\bar B\subseteq\bar A$, since
$\rk A'\le c(d)<p-1$ forces $N$ to act trivially.
The Tate sequence gives $\td(\bar L_X)=0$, and exact additivity
in Lemma~\ref{lem:estimate} gives $e(\bar L_X)=0$. Since $\td(\bar L_X)=0$, we obtain
$d_0(\bar L_X)=e(\bar L_X)=0$. Now $b\le e$ gives the asserted
bounds after taking the maximum over the tests.
\end{proof}

The argument gives no effective values for $C(d)$ or $p_0(d)$.
Their finiteness suffices for our application.

\Needspace{13\baselineskip}
Recall that $\mathcal A$ indexes the nonempty systems of norm
equations over one plane. For each prime $p\ge5$, the number
$\alpha_p$ of equations of degree $p$ in the system $\alpha$
is the degree of its polynomial $\Phi_\alpha$ in $s_p$.
The Picard weights of the strata in a specialization bound
these degrees.

Fix a transcendence basis $\B$ of $\C$ over $\kbar$ and the
embeddings of Section~\ref{sec:orders2}. For an integral complex
variety $Z$, let $F_Z$ be a smooth projective model of the
generic fibre of its MRC fibration. Write $\cL_d\subseteq\SB_\C$
for the submonoid generated by classes of varieties of
dimension at most~$d$.

\begin{corollary}\label{cor:dimensionuniform}
For each nonnegative integer $d$ there is a finite set
$\mathcal A_d\subset\mathcal A$ with the following property.
For every integral complex variety $Z$ with $\dim F_Z\le d$ we have
\[
    v_{\alpha,\la}(Z)=0\qquad
    \text{for all }\alpha\in\mathcal A\setminus\mathcal A_d
       \text{ and }\la\in\B .
\]
In particular, all these multiplicities vanish on $\cL_d$.
\end{corollary}
\begin{proof}
Suppose $v_{\alpha,\la}(Z)>0$ and $\dim F_Z\le d$. Choose a
closed MRC fibre $V$ on the open where $G_\la(Z)$ has stabilized.
Then $\Phi_\alpha$ divides $R_\la(V)\ne0$.
For every prime $p\ge5$ we have
\[
      \alpha_p=\deg_{s_p}\Phi_\alpha
            \le \deg_{s_p}R_\la(V)
            \le \max_E\beta_p(E),
\]
where $E$ runs through the closed strata in \eqref{eq:snc}.
Each has dimension at most $d$. Applying
Proposition~\ref{prop:uniform} to their generic MRC fibres gives
$\alpha_p\le C(d)$ and $\alpha_p=0$ for $p>p_0(d)$. This leaves
only finitely many systems, independently of $\la$. The assertion
for $\cL_d$ follows by additivity.
\end{proof}

\Needspace{12\baselineskip}
For a single equation the conclusion is especially simple.
With $\la$ in the chosen basis, $v_{\epsilon_p,\la}$ takes
the value one on $X_{p,\la}$ and at least one on every
product $X_{p,\la}\times W$.

\begin{corollary}\label{cor:primegrowth}
For every nonnegative integer $d$ and all sufficiently large primes $p$, one has
\[
           \mu_\C(X_{p,\la}\times W)>r(W)+d
\]
for every $\la\in\C$ transcendental over $\Q$ and every integral
complex variety $W$. In particular $\mu_\C(X_{p,\la})$ tends
to infinity with $p$, uniformly in $\la$.
\end{corollary}
\begin{proof}
The set $\mathcal A_d$ in Corollary~\ref{cor:dimensionuniform}
depends only on $d$. Take $p$ with $\epsilon_p\notin\mathcal A_d$
and choose a basis containing $\la$. A smooth projective model
$Z$ of minimum dimension in the class of $X_{p,\la}\times W$
has $r(Z)=r(W)$ by Lemma~\ref{lem:mrc}. If $\dim Z\le r(W)+d$,
then $\dim F_Z\le d$ and the corollary gives
$v_{\epsilon_p,\la}(Z)=0$. On the other hand
\[
 v_{\epsilon_p,\la}(Z)=1+v_{\epsilon_p,\la}(W)\ge1
\]
by Theorem~\ref{thm:B}\textup{(ii)}, a contradiction.
\end{proof}

\subsubsection*{Cancellation modulo bounded dimension.}
Put $\I_d=(\mathcal A\setminus\mathcal A_d)\times\B$.
The projection of $v$ onto these coordinates vanishes on
$\cL_d$. Thus for $\va,\vb$ supported on $\I_d$ and
$[A],[B]\in\cL_d$ we still have
\[
 P_{\va}\times A\times W\sbir P_{\vb}\times B\times W
                  \quad\Longrightarrow\quad\va=\vb .
\]
On the group completion $\SB_\C^{\gp}$ this projection induces
a map $\SB_\C^{\gp}/\langle\im(\cL_d)\rangle\to\Z^{(\I_d)}$.
Sending $\ee_i$ to the image of $[X_i]$ gives a section, so
the quotient has a free abelian direct summand of rank
$2^{\aleph_0}$.

\subsubsection*{Passage to $R$-equivalence.}
Let $\mathcal R$ be the monoid of isomorphism classes of smooth
projective integral varieties in $\RE_\C$. Sending a variety
to the class of a smooth projective model defines a homomorphism
$\SB_\C\to\mathcal R$, since birational morphisms and projections
from products with projective spaces become isomorphisms in
$\RE_\C$. For fixed $W$ the products $P_{\va}\times W$ all
have the same image as $W$ in $\mathcal R$, yet $\va+v(W)$
distinguishes their stable birational classes.
These relations cannot all come from bounded dimension.

\Needspace{8\baselineskip}
\begin{corollary}\label{cor:kernel}
For every nonnegative integer $d$, the kernel $J$ of $\Z[\SB_\C]\to\Z[\mathcal R]$
is not generated as an ideal by $J\cap\Z[\cL_d]$.
\end{corollary}
\begin{proof}
Choose $i\in\I_d$. The ring map $[Z]\mapsto T^{v_i(Z)}$ to
$\Z[T]$ sends every class in $\cL_d$ to one, hence kills
$J\cap\Z[\cL_d]$ since every element of $J$ has coefficient
sum zero. But $[X_i]-1$ lies in $J$ by retract rationality and
maps to $T-1$.
\end{proof}

\Needspace{13\baselineskip}
\subsection{Uniform growth for products}\label{sec:growth}
Corollary~\ref{cor:primegrowth} treats a single equation of
increasing degree. For products we strengthen \eqref{eq:dimintro}
by showing that the constant three can be replaced by a quantity
that tends to infinity with the dimension of the product.

In the product $P_{\va}=\prod_i X_i^{a_i}$, the index
$i=(\alpha,\la)\in\mathcal A\times\B$ specifies a system on
one plane and its parameter. We write $m=\sum_i a_i$ for the
number of planes and $\ell$ for the number of distinct parameters.
As before, $r(W)$ denotes the dimension of the MRC base of $W$.

\Needspace{7\baselineskip}
\begin{corollary}\label{cor:uniformgrowth}
There is a nondecreasing function $h\colon\N\to\N$ with
$h(0)\ge3$ and $h(n)\to\infty$ as $n\to\infty$ such that for every nonempty
$P_{\va}$ and every integral complex variety $W$,
\[
 \mu_\C(P_{\va}\times W)\ge r(W)+m+\ell+h(\dim P_{\va}).
\]
\end{corollary}

In the example with two parameters in Section~\ref{sec:partner}, we
passed from $X_{5,\eta}\times I_5$ to a closed MRC fibre,
thereby losing the Picard weight of $I_5$. Suppose instead
we keep $I_5$ and specialize $\eta$. If $k'$ denotes the
residue field of this second specialization, the new volume is
\[
           [I_5]\bigl([Y_5](1+[D])-[I_5]\bigr)
                                \qquad\text{in }\Z[\SB_{k'}].
\]
The negative term now has weight $2\epsilon_5$. Repeating
this procedure on a product with distinct parameters would
accumulate one copy of $\epsilon_5$ at each step. Two issues
arise in general. An arbitrary extra factor may cause
cancellation, and for several planes at a single parameter
the term of largest weight can have positive sign.

To prove Corollary~\ref{cor:uniformgrowth} we show that an upper
bound $d$ on $\mu(P\times W)-r(W)-m-\ell$ forces a bound on
$\dim P$ depending only on $d$.
At each specialization we retain part of the Picard weight
of the double loci. The bound in Section~\ref{sec:uniform} will
then restrict both the number and the degrees of the norm
equations.

As in Section~\ref{sec:partner} we allow the algebraically closed
field $L$ of characteristic zero and its transcendence basis
to vary. Write $P=P_{\va}$, suppress the field in $\mu$ and put
\[
 w(\alpha)=\sum_p(p-1)\alpha_p,\qquad
 s(P)=\sum_{\alpha,\la}a_{\alpha,\la}\,w(\alpha).
\]
By Definition~\ref{def:beta}, the total Picard weight of $E$ is
$\omega(E)=w(\beta(E))$. Here $w(\alpha)$ is the dimension of the torus
over one plane and $s(P)$ is the sum of these dimensions. In particular
\[
             4m\le s(P),\qquad
             s(P)\le\dim P=2m+s(P)\le\tfrac32 s(P).
\]
It therefore suffices to bound $s(P)$. By rational connectedness
$\omega(P)=0$, but on specializing a plane we recover its
contribution $w(\alpha)$ as $\omega(I_\alpha)$ by \eqref{eq:multiple}.

By Proposition~\ref{prop:uniform} there is a nondecreasing
integer bound $B(d)$, independent of the field, such that
\begin{equation}\label{eq:wg-bound}
       \mu(E)-r(E)\le d\quad\Longrightarrow\quad\omega(E)\le B(d).
\end{equation}
Indeed, on a model of minimum dimension the generic MRC fibre
has dimension $\mu(E)-r(E)$. The proposition bounds both the
primes that occur and the individual weights.

\subsubsection*{Cancelling constant factors.}
Multiplication by the class of a double locus could identify
two distinct terms of a volume. To control cancellation we pass
to a quotient in which multiplication by such a class is
injective. We still estimate dimensions in the original monoid.

In this subsection we call a class in $\SB_L$ \emph{constant}
if it comes from $\kbar$, as do $[D]$, $[Y_\alpha]$ and
$[I_\alpha]$. These classes stay fixed at every step. A factor
defined over $k_\la$ stays fixed when we specialize $\la$,
but may vary at a later step.
Let $M_L$ be the quotient of $\SB_L$ by the relation
\[
 [E]\equiv[F]\quad\Longleftrightarrow\quad
 [T][E]=[T][F]\text{ in }\SB_L\text{ for some constant class }[T].
\]
This is a congruence since products of constant classes are
constant. Write $\langle E\rangle$ for the image of $[E]$.
Multiplication by a constant $\langle C\rangle$ is now
injective. Indeed, if $[T][C][E]=[T][C][F]$ in $\SB_L$ for
constant $T$, then $T\times C$ witnesses $[E]\equiv[F]$.
The same injectivity
holds on $\Z[M_L]$.

The invariants $r$ and $\omega$ descend to $M_L$ by additivity.
The polynomial $\hpol_E$ descends as well, since $\hpol_T$ has
constant term one and can be cancelled in $\Z[z]$. Evaluating at $z=-1$ shows that the coherent Euler characteristic
$\chi(E)=\hpol_E(-1)$ descends even when $\chi(T)=0$.

Fix $\la$ in the basis and put $k=k_\la$ as in Section~\ref{sec:partner}.
For every $k$-variety $T$ we have $\Psi_\la([T_L])=[T]$ in
$\Z[\SB_k]$. In particular specialization preserves constant classes.
Apply $\Psi_\la$ to the defining equality and cancel
$\langle T\rangle$ in the target. This gives a ring map
$\overline\Psi_\la:\Z[M_L]\to\Z[M_k]$ preserving $\chi$
by Lemma~\ref{lem:dual}, with $\chi$ extended linearly.

We shall use $M_k$ only to find terms of a given sign and
weight. A negative coefficient in $\Z[M_k]$ is a sum of
coefficients in $\Z[\SB_k]$, so at least one summand is
negative. For the volume of $Z$ the corresponding class $[E]$
has the prescribed $r$ and $\omega$. By Lemma~\ref{lem:survival},
$\mu_k(E)<\mu_L(Z)$, and if $[C_L]$ divides $[Z]$ in $\SB_L$
for a $k$-variety $C$, then $[C]$ divides $[E]$ in $\SB_k$.
For a positive coefficient the same argument gives
$\mu_k(E)\le\mu_L(Z)$. We can therefore read the sign and weight in the quotient
and apply the dimension and divisibility bounds in $\SB_k$.

\subsubsection*{One specialization.}
Write $P=P_0\times P'$ with $P_0=\prod_{j=1}^n X_{\alpha_j,\la}$
the product of all factors at $\la$, where $n\ge1$. The remaining
product $P'$ is defined over $k$. Put $s_0=s(P_0)$.

A negative coefficient lowers the upper bound on $\mu$ by
one. We must also retain enough weight to bound $s_0$.
For one plane the part of highest $r$ in the volume is
$[Y_\alpha\times D]-[I_\alpha]$ in $\Z[\SB_k]$. Recording $\omega$ by a
variable $y$ gives $1-y^{w(\alpha)}$. For two identical planes
we get
\[
             (1-y^{w(\alpha)})^2=1-2y^{w(\alpha)}+y^{2w(\alpha)}.
\]
The negative coefficient now carries only half of
$s_0=2w(\alpha)$. This explains the factor $1/2$ below.

The constant variety $C$ records the factors retained at
earlier steps. In \textup{(i)} a single term $E$ lowers the
minimum stable dimension and retains at least half the weight
of the planes just removed. We can then continue with the next
parameter. In \textup{(ii)} the MRC base gains $q$ extra
dimensions. Since $[P']$ divides $[E]$, this gain reduces the
bound $d$ to $d-q$ for the remaining product $P'$, so we can
apply induction. A second term $F$ bounds the weight of the
planes already removed.

\Needspace{13\baselineskip}
\begin{lemma}\label{lem:wg-step}
Suppose $[P_0][P']$ divides $[Z]$ in $\SB_L$ and
\[
 \langle Z\rangle=\langle C\rangle\langle P_0\rangle
                    \langle P'\rangle\langle U\rangle
                    \quad\text{in }M_L,
\]
where $C$ is constant and $U$ is rationally connected.
Put $c=r(C)=r(Z)$. At least one of the following holds over $k$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.1em]
\item There is an $E$ with $[P']\mid[E]$ in $\SB_k$,
$\mu(E)\le\mu(Z)-1$ and
$\langle E\rangle=\langle C'\rangle\langle P'\rangle\langle U'\rangle$
in $M_k$ for a constant $C'$ and a rationally connected $U'$ satisfying
\[
               r(C')=c+n,\qquad \omega(C')\ge\omega(C)+s_0/2 .
\]
\item For some positive integer $q$ there are $E,F$ with $[P']\mid[E]$
in $\SB_k$, $r(E)=r(F)=c+n+q$ and
\[
 \mu(E)\le\mu(Z)-1,\qquad \mu(F)\le\mu(Z),\qquad
                       \omega(F)\ge\omega(C)+s_0 .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Put $\Xi=\langle P'\rangle\overline\Psi_\la(\langle U\rangle)$ in
$\Z[M_k]$.
Since $P'$ and $U$ are rationally connected, $\chi(\Xi)=1$.
Grade $\Z[M_k]$ by $r$ and write $\Xi_q$ for the highest nonzero
homogeneous part of $\Xi$.

Put $Y_j=Y_{\alpha_j}$ and $I_j=I_{\alpha_j}$. Of the three
terms for the $j$-th plane in Table~\ref{tab:strata}, only
$[Y_j\times D]$ and $-[I_j]$ have $r=1$. The component of
$\overline\Psi_\la(\langle Z\rangle)$ of degree $c+n+q$ in
$\Z[M_k]$ is therefore
\[
 \Theta=\langle C\rangle \Xi_q
       \prod_{j=1}^n\bigl(\langle Y_j\times D\rangle-\langle I_j\rangle\bigr).
\]
To see that $\Theta\ne0$, take the largest weight $\nu$ in
$\Xi_q$. Since $\omega(Y_j\times D)=0$ and
$\omega(I_j)=w(\alpha_j)>0$, only the product of all the
$-\langle I_j\rangle$ can give weight $\omega(C)+s_0+\nu$.
It multiplies the weight-$\nu$ part of $\Xi_q$ by the signed
constant class $(-1)^n\langle C\rangle\prod_j\langle I_j\rangle$,
which acts injectively.

\emph{The case $q>0$.}
The coefficients of $\Theta$ sum to zero, since each
difference in the product has this property. As $\Theta\ne0$, we can
lift a negative term to a class $[E]$ with negative coefficient
in $\Psi_\la([Z])\in\Z[\SB_k]$. Independently lift a term of weight
$\omega(C)+s_0+\nu$ to $[F]$. Both have $r=c+n+q$, so the
bounds above give \textup{(ii)}.

\Needspace{5\baselineskip}
\emph{The case $q=0$.}
Every class in the support of $\Xi$ has the form
$\langle P'\rangle\langle U'\rangle$ for some $U'$ occurring
in the specialization of $U$. Since $q=0$ and $r(P')=0$,
additivity gives $r(U')=0$. Thus $U'$ is rationally connected.
Each class in the support has $\omega=0$ and $\chi=1$, so
the sum of the coefficients of $\Xi$ is $\chi(\Xi)=1$. Under the ring map
$\langle T\rangle\mapsto y^{\omega(T)}$, the image of $\Theta$ is
\[
                 y^{\omega(C)}\prod_j(1-y^{w(\alpha_j)}).
\]
For odd $n$ the leading coefficient is negative. For even $n$
put $w_*=\min_j w(\alpha_j)$. The coefficient in degree
$\omega(C)+s_0-w_*$ is minus the number of indices of weight
$w_*$, since we must omit exactly one such index from the
product of the nonconstant terms. In this case $s_0-w_*\ge s_0/2$.
Thus in both cases some term of $\Theta$ of weight at least
$\omega(C)+s_0/2$ has negative coefficient.

Lift such a negative term to $[E]$ and choose one contribution
to $\langle E\rangle$ in the expansion of $\Theta$. Its factor
from $\Xi$ is $\langle P'\rangle\langle U'\rangle$ as above.
The remaining factors form a constant $C'$ equal to $C$ times one copy of
$Y_j\times D$ or $I_j$ for each $j$. Thus $r(C')=c+n$ and
$\omega(C')=\omega(E)$. Lemma~\ref{lem:survival} gives
$[P']\mid[E]$ in $\SB_k$, proving \textup{(i)}.
\end{proof}

\Needspace{9\baselineskip}
\begin{proof}[Proof of Corollary~\ref{cor:uniformgrowth}]
We argue by induction on $d$. For each integer $d\ge2$ we seek a
constant $N_d$, independent of $L$, $P$ and $W$, such that
\begin{equation}\label{eq:wg-cost}
      \mu(P\times W)-r(W)\le m+\ell+d
                     \quad\Longrightarrow\quad s(P)\le N_d .
\end{equation}
Take $N_2=0$ by Proposition~\ref{prop:partner}. Fix $d\ge3$,
put $N=N_{d-1}$ and suppose a nonempty product satisfies
the inequality on the left.

\emph{Successive specializations.}
Each step of Lemma~\ref{lem:wg-step} removes $n$ planes
and one parameter. The decrease in $\mu-r$ is at least $n+1$
in \textup{(i)} and at least $n+1+q$ on $E$ in \textup{(ii)}.
The extra $q$ permits induction on $d$.

Start with $C$ a point and $Z=V$ as in \eqref{eq:partnerfibre},
so $V\sbir P\times U$ with $U$ rationally connected and
$\dim V=\mu(P\times W)-r(W)$. Specialize the parameters in any
order, removing $\la$ from the basis on passing to $k_\la$.
Whenever \textup{(i)} applies, replace $(Z,C)$ by $(E,C')$.
If $P'$ is nonempty, the divisibility $[P']\mid[E]$ in $\SB_k$
and the factorization of $\langle E\rangle$ in $M_k$ give the
two hypotheses for the next step. After $i$ steps removing
$c$ planes and leaving $P_{\rm rem}$ we have
\[
 \mu(Z)\le m+\ell+d-i,\qquad r(Z)=c,\qquad
 \omega(C)\ge\tfrac12\bigl(s(P)-s(P_{\rm rem})\bigr).
\]

If all $\ell$ steps are of this type, the last class satisfies
$\mu(Z)-r(Z)\le d$ and $\omega(Z)=\omega(C)\ge s(P)/2$.
Thus $s(P)\le 2B(d)$ by \eqref{eq:wg-bound}.

\emph{The first occurrence of \textup{(ii)}.}
If case \textup{(i)} cannot be continued, write
$P_{\rm rem}=P_0\times P'$ as in the lemma after $i$ steps.
The product $P'$ has $m'=m-c-n$ planes and $\ell'=\ell-i-1$
parameters. For the negative term $E$ we obtain
\[
 \begin{aligned}
 \mu(E)-r(E)&\le (m+\ell+d-i-1)-(c+n+q)\\
             &=m'+\ell'+d-q\le m'+\ell'+d-1 .
 \end{aligned}
\]
Since $[P']$ divides $[E]$ in $\SB_k$, there is a $W'$ with
$E\sbir P'\times W'$ and $r(W')=r(E)$. Induction gives
$s(P')\le N$, which also holds if $P'$ is empty.

The class $E$ bounds the remaining product. To account for all
planes specialized so far we use $F$, whose coefficient may be positive.
The extra $q$ dimensions of its MRC base suffice, since
\[
 \begin{aligned}
 \mu(F)-r(F)&\le m'+\ell'+d+1-q
                 \le d+\lfloor N/2\rfloor,\\
 \omega(F)&\ge\omega(C)+s(P_0)
                 \ge\tfrac12\bigl(s(P)-s(P')\bigr).
 \end{aligned}
\]
Here $\ell'\le m'$ and $4m'\le s(P')$. By \eqref{eq:wg-bound}
we obtain $s(P)-s(P')\le 2B(d+\lfloor N/2\rfloor)$.
Thus $N_d=N+2B(d+\lfloor N/2\rfloor)$ works in both cases.
This proves the induction.

\Needspace{5\baselineskip}
\emph{The function $h$.}
Let $h(n)$ be the minimum of $\mu_\C(P\times W)-r(W)-m-\ell$
as the transcendence basis of $\C$ over $\kbar$ varies, $P$
ranges over all nonempty products $P_{\va}$ of dimension at
least $n$ formed from that basis, and $W$ ranges over all
integral complex varieties. This minimum is at least three by
Proposition~\ref{prop:partner} and is nondecreasing in $n$. Since
$\dim P\le3s(P)/2$, \eqref{eq:wg-cost} gives $h(n)>d$ for
$n>3N_d/2$.
\end{proof}

\Needspace{7\baselineskip}
\begin{mainproof}{Corollary}{thm:D}
Choose a transcendence basis containing $\la$. For
$P=X_{p,\la}^m$ there is just one parameter. Thus
Corollary~\ref{cor:uniformgrowth} gives
\[
 \mu_\C(X_{p,\la}^m\times W)-m
       \ge r(W)+1+h\bigl(m(p+1)\bigr).
\]
Take $m=1$ and let $p$ increase, or fix $p$ and let $m$ increase.
The bound is uniform in $\la$ and $W$.
\end{mainproof}

\Needspace{11\baselineskip}
\subsection{Very general deformations}\label{sec:deformations}
Both independence and the dimension bounds persist under very
general deformation. The polynomials $G_\la$ may change, so
we specialize the deformed factors back to the original ones
and apply $v$ there. A single specialization will work for
every product and every auxiliary variety $W$.

Fix a nonempty finite subset $J\subset\I$ and write $X_i=X_{\alpha,\la}$
for $i=(\alpha,\la)\in J$. Let $\mathcal Z_i\to S$ be smooth
projective families with geometrically integral fibres over an
integral complex variety $S$. Write $Z_{i,s}$ for the fibre
of $\mathcal Z_i$ over $s\in S(\C)$. Suppose there is a point
$o\in S(\C)$ such that $Z_{i,o}\sbir X_i$ for every $i\in J$.
For $\va\in\N^J$ put
\[
 P_{\va,s}=\prod_{i\in J} Z_{i,s}^{a_i},\qquad
 P_{\va,o}\sbir P_{\va}=\prod_{i\in J} X_i^{a_i}.
\]
As before, $m=\sum_i a_i$ and $\ell$ counts the distinct
parameters $\la$ among the indices with $a_i>0$.

\begin{proposition}\label{prop:deform}
For very general $s\in S(\C)$ there is a monoid homomorphism
\[
 w_s\colon\SB_\C\longrightarrow\N^J,\qquad
 w_s([Z_{i,s}])=\ee_i,\qquad w_s(\cL_4)=0 .
\]
For the same $s$, every nonzero $\va\in\N^J$ and every integral
complex variety $W$ one has
\begin{equation}\label{eq:deform}
 \mu_\C(P_{\va,s}\times W)-r(W)
   \ \ge\ \min_U\mu_\C(P_{\va}\times U)
   \ \ge\ m+\ell+3 ,
\end{equation}
where $U$ runs through all integral complex varieties.
The constant three in \eqref{eq:deform} can be replaced by
$h(\dim P_{\va})$ for the function in Corollary~\ref{cor:uniformgrowth}.
\end{proposition}

Thus the classes $[Z_{i,s}]$ freely generate a retract and
\eqref{eq:diff} holds with $P_{\va,s}$ and $P_{\vb,s}$.
The map $w_s$ may vary with $s$. To obtain retract rational
examples we will also need to construct retractions on the
deformed fibres.

\begin{proof}
\emph{A common specialization.}
Choose a countable algebraically closed $k\subset\C$ over which
$S$, $o$ and the families are defined. Take $s$ generic over $k$.
This excludes only countably many proper closed subsets.
The $Z_{i,o}$ are rationally connected since the $X_i$ are retract
rational. So are the $Z_{i,s}$ by \cite[IV, Theorem~3.11]{Kollar}.

We choose one embedding $j\colon\C\hookrightarrow K=\pui{\C}{t}$
over $k$ giving good reduction from $Z_{i,s}$ to $Z_{i,o}$ for
every $i$. On a resolution of the $k$-model of $S$ choose a
$k$-point above $o$ with regular parameters $x_1,\ldots,x_d$.
For $c_1,\ldots,c_d\in\C$ algebraically independent over $k$,
the substitution $x_a=c_at$ embeds the completed local ring
$k[[x_1,\ldots,x_d]]$ into $\C[[t]]$, as the lowest nonzero
homogeneous term shows. The resulting arc through $o$ embeds
$k(s)$ in $\C((t))$. Since $k(s)$ is countable, we can send a
transcendence basis of $\C/k(s)$ to constants algebraically
independent over its image, then extend to $\C$ since $K$ is
algebraically closed.
Pullback along the arc gives the required models.

\emph{Counting the deformed factors.}
Let $\Psi$ denote scalar extension along $j$ followed by $\vol$.
Good reduction gives $\Psi([Z_{i,s}])=[Z_{i,o}]=[X_i]$ in
$\Z[\SB_\C]$. Write $v_J$ for the projection of $v$ to $\N^J$,
$\mathbf T=(T_i)_{i\in J}$ and $\chi(E)=\hpol_E(-1)$. For a
complex variety $V$ set
\[
 Q_V=\psi\bigl(\Psi([V])\bigr),\qquad
 \psi\colon\Z[\SB_\C]\longrightarrow\Z[\mathbf T],\qquad
 [E]\longmapsto\chi(E)\mathbf T^{v_J(E)} .
\]
Both maps are ring homomorphisms. For $V$ rationally connected,
$Q_V(\mathbf1)=1$ by Lemma~\ref{lem:dual}. Good reduction and
Theorem~\ref{thm:B}\textup{(ii)} give $Q_{Z_{i,s}}=T_i$.
For each $\la$ the total degree of $Q_V$
in the variables indexed by $(\alpha,\la)\in J$ is at most
$\max\{0,\dim V-4\}$ by \eqref{eq:snc} and
Corollary~\ref{cor:low} applied to the strata.

We apply Lemma~\ref{lem:gcd} to $f([V])=Q_V$ with
$A=\Z[\mathbf T]$. Indeed, if $V$ is rationally connected,
$Q_V(\mathbf1)=1$ excludes both zero and nonunit integer factors.
Thus the length is at most the total degree, which is bounded by
$|J|\max\{0,\dim V-4\}$. For an integral complex variety $Z$,
the lemma gives $g_f(Z)$ as the gcd of the polynomials $Q_{F_b}$
of the closed fibres over a sufficiently small nonempty open
of the MRC base $B_Z$. For $i\in J$ set
\[
                w_{s,i}(Z)=\ord_{T_i} g_f(Z).
\]
These orders are additive. Since $Z_{i,s}$ is rationally
connected and $Q_{Z_{i,s}}=T_i$, we get $w_s([Z_{i,s}])=\ee_i$.
On the chosen open, $\mathbf T^{w_s(Z)}$ divides every $Q_{F_b}$.
Comparing degrees for each $\la$ gives
\[
 \sum_{\alpha\,:\,(\alpha,\la)\in J} w_{s,(\alpha,\la)}(Z)
         \le \max\{0,\dim F_Z-4\}.
\]
Thus $w_s$ vanishes on varieties of dimension at most four,
hence on $\cL_4$ by additivity.

\Needspace{5\baselineskip}
\emph{Comparing dimensions.}
Let $Y$ be a smooth projective representative of
$[P_{\va,s}\times W]\in\SB_\C$ of minimum dimension. Since $P_{\va,s}$
is rationally connected, $Y$ and $W$ have birational MRC bases.
Take corresponding general closed MRC fibres $V$ of $Y$ and $G$
of a smooth projective model of $W$. As in \eqref{eq:partnerfibre},
\[
 V\sbir P_{\va,s}\times G,\qquad
 \dim V=\mu_\C(P_{\va,s}\times W)-r(W).
\]
Since $V$ is rationally connected, $\chi(V)=1$. Thus by
Lemma~\ref{lem:dual} and good reduction,
\[
 0\ne\Psi([V])=[P_{\va}]\,\Psi([G])\qquad\text{in }\Z[\SB_\C].
\]
Any class in the support is represented on the left by a stratum
of dimension at most $\dim V$ and on the right by
$P_{\va}\times U$ for some stratum $U$. This proves the first
inequality in \eqref{eq:deform}. The second inequality and uniform growth
follow from Proposition~\ref{prop:partner} and Corollary~\ref{cor:uniformgrowth}, since
$r(U)\ge0$.
\end{proof}

\Needspace{15\baselineskip}
\subsubsection*{Very general pairs of plane quartics.}
We apply the deformation result to the two quartics in
\eqref{eq:example}. We give the details for $p=5$ and then
let the degree of the norm equation vary. Write $[U_0:U_1]$
for the coordinates on the base of $\pi_5\colon Y_5\to\PP^1$ as in
Section~\ref{sec:compactification}.

\begin{corollary}\label{cor:quartics}
For a very general ordered pair $(f,g)$ of ternary quartic forms
over $\C$, the divisor
\[
       X_{f,g}=\{U_0 g=U_1 f\}\subset Y_5\times\PP^2
\]
is a smooth projective integral retract rational sixfold.
Its class freely generates a retract of $\SB_\C$. For every
positive integer $m$ and every integral complex variety $W$,
\[
     \mu_\C(X_{f,g}^{\,m}\times W)
          \ \ge\ r(W)+m+1+h(6m),
\]
where $h$ is as in Corollary~\ref{cor:uniformgrowth}. In particular $5\le\mu_\C(X_{f,g})\le6$
and $X_{f,g}$ has no rational partner.
\end{corollary}
\begin{proof}
The parameter space is the affine space of pairs of quartics.
Off the zero pair the equation cuts out a relative effective
Cartier divisor, flat over the base. Indeed, on each fibre of
the ambient product it is a nonzero section of a fixed line
bundle, since $\pi_5$ is dominant. The fibrewise criterion
for flatness applies.

\Needspace{7\baselineskip}
Choose $\la\in\B$. The pair
\[
       f=xb+2\la y^4,\quad g=yb-\la x^4,\qquad
       b=x^3+y^3+z^3
\]
gives a smooth geometrically integral member by
Lemma~\ref{lem:pencilmodel}, since $\la$ is transcendental over
$\kbar$. By Proposition~\ref{prop:volume} we have
$[X_{f,g}]=[X_{5,\la}]$ in $\SB_\C$. Smoothness and geometric integrality persist over
an open neighbourhood of this pair. We further require a common
zero at which the differentials of $f$ and $g$ are independent.
This is an open condition, since the incidence of such zeros
is \'etale over the parameter space. The distinguished pair
has this property at $[0:0:1]$, where the linear terms are $x,y$.

Every member of this open family is retract rational. Blowing
up a simple base point gives a section of the pencil $u=f/g$.
As in Lemma~\ref{lem:field}, the valuation of the exceptional
line has residue field $\C(u)$ and is trivial on $\C(u)$.
Thus $\C(u)$ is algebraically closed in $\C(\PP^2)$ and
$w^5-w-u$ retains Galois group $S_5$. Off the base locus the
equation is $\pi_5=[f:g]$, so the generic fibre over the plane
is birational to the norm-one torus. Lemmas~\ref{lem:endo}
and~\ref{lem:retract} give the retraction.

Apply Proposition~\ref{prop:deform} with the distinguished pair
as $o$ and $J=\{(\epsilon_5,\la)\}$. For very general $s=(f,g)$,
the resulting homomorphism $w_s\colon\SB_\C\to\N$ sends
$[X_{f,g}]$ to one. It is therefore a left inverse to
$n\mapsto[X_{f,g}]^n$.
For the $m$-th power there is one parameter and the original
product has dimension $6m$. The inequality follows from
\eqref{eq:deform}. Taking $m=1$ and using $h(6)\ge3$ gives
$\mu_\C(X_{f,g}\times W)\ge r(W)+5$ for every $W$.
\end{proof}

The same argument applies with $Y_p$ in place of $Y_5$ for
each prime $p\ge5$. Write $X^{(p)}_{f,g}$ for the resulting
$(p+1)$-fold. Since there are countably many primes, a very
general pair works for all of them. The first inequality in
\eqref{eq:deform} and Corollary~\ref{cor:primegrowth} give,
uniformly in $W$,
\[
       \mu_\C(X^{(p)}_{f,g}\times W)-r(W)
                     \longrightarrow\infty\qquad(p\to\infty).
\]

\Needspace{8\baselineskip}
\subsection{Two approaches in dimension five}\label{rem:five}
Question~\ref{q:five} asks for the least dimension of a smooth
projective retract rational complex variety that is stably
irrational. Does the minimum change if we also require that the
variety have no rational partner? In dimension five we can ask
whether $[X_{5,\la}]$ has a fivefold representative and whether
the fivefold $Y_5$ is stably irrational.

For $\la\in\C$ transcendental over $\Q$, Section~\ref{sec:partner}
gives $5\le\mu_\C(X_{5,\la})\le6$. If the lower bound is attained,
any smooth projective fivefold in this class is retract rational
and has no rational partner. Both minima would then be at most five.

Indeed, the classes of varieties with a rational partner are
precisely the units of $\SB_\C$. Retract rationality is also
a stable birational invariant. It is preserved under products
with projective spaces. Conversely, given a rational retraction of $\PP^N$
onto $V\times\PP^a$, restrict its section to a general slice
$V\times\{b\}$ and compose the retraction with the projection
to $V$.

Every retract rational torus of dimension at most three is
rational \cite[Theorems~1.1 and~1.2]{HY}. The norm-one torus $T$ of
$\kbar(w)/\kbar(u)$, where $u=w^5-w$, is retract rational and
stably irrational by Lemmas~\ref{lem:endo} and~\ref{lem:basicfield}.
Thus $T$ has dimension four, the minimum among such tori.
Could a threefold represent its stable birational class? For
the fivefold question it matters whether we work over the
function field of the cubic or of the line.

\emph{A necessary condition over the cubic.}
If $\mu_\C(X_{5,\la})=5$, the pullback of $T$ to $\kbar(D)$
must be stably birational to a threefold. Indeed, by
Lemma~\ref{lem:spread}(iii) we may compute the minimum over
$\overline{\kbar(t)}$ with $t\mapsto\la$, hence also over
$\pui{\kbar}{t}$. Only $I_5$ in \eqref{eq:cubicvolume} has
$\beta_5=1$, so its negative coefficient survives. If the
minimum is five, \eqref{eq:negative} gives $\mu_{\kbar}(I_5)\le4$.
The MRC base of a minimal representative is birational to $D$,
and its generic fibre is stably birational to the torus over
$\kbar(D)$ after identifying the bases by Lemma~\ref{lem:mrc}.
The fibre has dimension at most three, hence exactly three by
Proposition~\ref{prop:surface}.

\emph{A sufficient condition over the line.}
Suppose that $T_{\C(u)}$ is stably birational to a threefold
over $\C(u)$. Pulling back along $u_\la$ and taking a model
over the plane gives a fivefold representing $[X_{5,\la}]$
in $\SB_\C$.

The difference is a question of descent. After extending
constants to $\C$, the necessary condition gives a threefold
over $\C(D)$, a cubic extension of $\C(u)$. The torus descends
to $\C(u)$ by construction. Does the existence of a threefold
representative descend with it?

\Needspace{6\baselineskip}
\emph{The total space over the line.}
The retract rational fivefold $Y_5$ of Question~\ref{q:line}
cannot represent $[X_{5,\la}]$. Choose a transcendence basis
of $\C$ over $\kbar$ containing $\la$. Since $Y_5$ is defined
over $\kbar$, Proposition~\ref{prop:add} and \eqref{eq:vdelta}
give $v(Y_5)=0$ and $v(X_{5,\la})=\ee_{\epsilon_5,\la}$.
By additivity, for every integral complex variety $W$ we have
\[
      [Y_5\times W]\ne[X_{5,\la}\times W]\qquad\text{in }\SB_\C .
\]
\Needspace{5\baselineskip}
It remains open whether $[Y_5]=1$ in $\SB_\C$. Although the
generic fibre of $Y_5\to\PP^1_\C$ is stably irrational over
$\C(u)$, a parametrization of the total space after stabilization
need not respect the projection. For the double locus $I_5$,
the MRC fibration recovers the projection to the cubic. For
$Y_5$, the MRC base is a point.

\Needspace{7\baselineskip}
\subsubsection*{Acknowledgements.}
I used OpenAI's ChatGPT to develop mathematical arguments and
constructions, check proofs and references, and prepare the
manuscript. I used Anthropic's Claude to review proofs in earlier
drafts and to comment on the exposition.
I take full responsibility for the mathematical content and the final text.

\Needspace{12\baselineskip}
\phantomsection
\pdfbookmark[1]{References}{bibliography}

\medskip
\noindent\textsc{Nuno Filipe Cardoso}\\*[2pt]
\textit{Email address:} \href{mailto:nuno.caardoso@gmail.com}{\texttt{nuno.caardoso@gmail.com}}

\end{document}